\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm,footskip=13mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Two-Sided Almeida--Thouless Phase Boundary for the Positive-Field Quantum Sherrington--Kirkpatrick Model},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Replica symmetry and overlap fluctuations in quantum spin glasses},
  bookmarksnumbered=true
}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}{Proposition}

\newtheorem*{consistency}{Corollary}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\claim}[2]{\par\medskip\noindent\textbf{(#1) #2.}\enspace}
\allowdisplaybreaks[2]
\title{Two-Sided Almeida--Thouless Phase Boundary for the Positive-Field Quantum Sherrington--Kirkpatrick Model}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
In the transverse-field Sherrington--Kirkpatrick model, both the self-overlap and the overlap of two replicas are random kernels in imaginary time.
We study when a static susceptibility determines their behavior at positive longitudinal field.
Write \(a,b,h\) for the dimensionless transverse field, coupling and longitudinal field.
We minimize \(b^2\) times the mean squared one-site susceptibility over nonnegative stationary solutions of the one-site equations.
If the minimum exceeds one, the disorder-averaged thermal variance of the time-averaged overlap has strictly positive lower limit for every positive triple.
A cavity decomposition and a spatial resolvent give this implication.
Conversely, a solution with value at most one gives the replica-symmetric pressure and mean-square concentration of both kernels for \(b\le2.72\) or \(a\le0.32\), including equality in the susceptibility test.
For sufficiently large \(b\) the converse also holds uniformly for \(a\le1.65\) at every positive field, and for bounded \(a\) when \(b e^{-h^2/(2b^2)}/\sqrt{2\pi}\le1\).
One pressure comparison restores the time-dependent interaction with the original disorder.
A second compares diagonal kernels whose neighborhoods have zero exponential cost.
\end{abstract}

\section{The positive-field phase boundary}\label{sec:1}

In the classical Ising spin glass a spin has square one, so the self-overlap is fixed.
For quantum spins the product of a spin at two different times fluctuates.
Even if two replicas have a constant overlap in the limit, one must still determine the self-overlap as a function of time.
Can the response to a \emph{constant} field decide whether both kernels concentrate?
We pose this question for the Gibbs law of the original trace.

\subsection{The trace and its overlap kernels}

Let \(W_{ij}=W_{ji}=g_{ij}/\sqrt N\) for \(i<j\), with independent standard normals, and \(W_{ii}=0\). The exponent and pressure are
\[
 K=b\sum_{i<j} W_{ij}Z_iZ_j+h\sum_i Z_i+a\sum_i X_i,\qquad
 p_N=N^{-1}{\mathbb E}\log\operatorname{Tr} e^K.
\]
Here \(X_i,Z_i\) are the Pauli spin matrices, and \(a=\beta\Gamma,\ b=\beta J,\ h=\beta h_{\mathrm{ext}}\) are finite and strictly positive.
The pressure uses the ordinary trace on \((\mathbb C^2)^{\otimes N}\), so at zero coupling a single site contributes \(\log(2\cosh\sqrt{a^2+h^2})\).
For the interacting model it is useful to retain the full time dependence of the longitudinal spin.

On the unit circle use \(H=L^2(\mathbb T;\mathbb R)\), \(e=1\), \(P=e\otimes e\), and Hilbert--Schmidt inner products and norms on kernels.
A single path \(s\) takes values \(\pm1\).
Write \(Y=s\otimes s\), \(M=(s,e)\), \(y=s-Me\).
Use the finite measure \(\mu_a\) giving each initial sign weight one and density \(a^{2k}\) on the ordered \(2k\)-jump simplex, \(k\ge0\).
Its mass is \(2\cosh a\).
Expanding the trace in time-ordered insertions of the flip matrices gives exactly the product of these measures tilted by
\[
 b\sum_{i<j}W_{ij}(s_i,s_j)+h\sum_i M_i .
\]
In particular there is no diagonal counterterm in the model.
We write \(\mathbb E\), or \(E\) when unambiguous, for expectation.
Angular brackets refer to this normalized law or to its independent replicas at fixed disorder.
Put
\[
 D^\alpha=N^{-1}\sum_i Y_i^\alpha,\quad
 R_{\alpha\gamma}=N^{-1}\sum_i s_i^\alpha\otimes s_i^\gamma,\quad
 r_{\alpha\gamma}=(P,R_{\alpha\gamma}),\quad
 V_N=\mathbb E\langle (r_{12}-\langle r_{12}\rangle)^2\rangle .
\]
Thus \(r_{12}=N^{-1}\sum_i M_i^1 M_i^2\) pairs the time averages at each site.
The centering in \(V_N\) is performed at fixed disorder. In particular,
\[
 V_N=\mathbb E\langle r_{12}^2\rangle-\mathbb E\langle r_{12}\rangle^2
     =\mathbb E\langle r_{12}^2-r_{12}r_{34}\rangle .
\]
The last identity uses four independent replicas in the same sample.
The equal-time longitudinal overlap has the same limiting first and second moments, including the disorder average of the squared thermal mean, by Lemma~\ref{lem:2} below.

\subsection{The one-site susceptibility and the two phases}

For a kernel \(C\), let \(Z_C(x)\) be the integral against \(\mu_a\) of
\(\exp\{xM+(b^2/2)(C,Y)\}\). Write \(\nu_{C,x}\) for the normalized law and set
\[
 G_C(x)=\nu_{C,x}Y,\quad m_C(x)=\nu_{C,x}M,\quad
 \chi_C(x)=\operatorname{Var}_{\nu_{C,x}} M=m'_C(x).
\]
For translation-invariant \(C\) the mean path is \(m_C(x)e\) and \(T_C(x)=G_C(x)-m_C(x)^2P\).
With \(X=h+b\sqrt q\,Z\) for a standard normal \(Z\), our equations, pressure and test are
\[
 D_*=\mathbb E G_C(X),\qquad q=\mathbb E m_C(X)^2,\qquad C=D_*-qP, \tag{1}\label{eq:1}
\]
\[
 p_*=\mathbb E\log Z_C(X)-\frac{b^2}4(\|D_*\|^2-q^2),
 \qquad A=b^2\mathbb E\chi_C(X)^2. \tag{2}\label{eq:2}
\]
The pressure \(p_*\) in \eqref{eq:2} is the replica-symmetric specialization of the quantum Parisi functional of Manai and Warzel~\cite{MWformula} (\href{https://arxiv.org/abs/2403.06155}{arXiv:2403.06155}).
We give the substitution after Theorem~\ref{thm:main}.
The question is when this trial value equals the pressure of the original trace and both overlap kernels concentrate.

At a solution, \eqref{eq:1} gives \(C=\mathbb E T_C(X)\).
The scalar response measures the constant component of the conditional covariance,
\[
 (P,T_C(x))=\nu_{C,x}M^2-m_C(x)^2=\chi_C(x).
\]
Equation \eqref{eq:2} squares this quantity before averaging over the random field. All time modes of \(C\) still enter the one-site law.
A solution in the RS class has translation-invariant \(D_*\), positive semidefinite \(C\), and \(0\le q\le1\).
Pointwise nonnegative \(C\) may also be imposed below.

Write \(\mathcal F_+\) for the solutions with the additional pointwise nonnegativity condition on \(C\). We use the following two conclusions.
\[
\begin{split}
 \mathrm{RS}(D_*,q):\quad &p_N\to p_*,\qquad
 \mathbb E\langle\|D^1-D_*\|^2+\|R_{12}-qP\|^2\rangle\to0,\\
 \mathrm{glass}:\quad &\liminf_N V_N>0 .
\end{split} \tag{3}\label{eq:3}
\]

Call a member of \(\mathcal F_+\) \emph{passing} if \(A\le1\).
To distinguish the test on the whole class from the value at an individual solution, put
\[
 \mathrm{AT}(a,b,h)=\min_{\mathcal F_+}A,\qquad
 \Lambda=\frac{b}{\sqrt{2\pi}}\exp\!\left(-\frac{h^2}{2b^2}\right).
\]
The minimum is over solutions of the coupled equations at fixed parameters.
The two-sided criterion means that every passing member gives the replica-symmetric (RS) conclusion of \eqref{eq:3}, and absence of a passing member gives its glass conclusion.
In particular, two passing members must coincide wherever the criterion holds.
Indeed, the two limiting kernels in \eqref{eq:3} determine \(D_*\) and \(q\) uniquely.

\subsection{Main result}

\begin{theorem}[Positive-field Almeida--Thouless boundary]\label{thm:main}
For every \((a,b,h)\in(0,\infty)^3\), the class \(\mathcal F_+\) is nonempty and compact. On this entire domain,
\[
 \mathrm{AT}(a,b,h)>1\quad\Longrightarrow\quad
 \liminf_{N\to\infty}\mathbb E\left\langle
     (r_{12}-\langle r_{12}\rangle)^2\right\rangle>0 .
\]
Equivalently, if \(\liminf V_N=0\), some member has \(A\le1\).

In each of the following regimes the converse holds in the stronger form
\[
 (D_*,q)\in\mathcal F_+,\quad A\le1
       \quad\Longrightarrow\quad \mathrm{RS}(D_*,q).
\]
In particular the critical case \(A=1\) belongs to the RS side.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
 & Parameter range & Uniformity \\
\midrule
(i)   & \(0<b\le 2.72\) & All \(a,h>0\) \\
(ii)  & \(0<a\le 0.32\) & All \(b,h>0\) \\
(iii) & \(0<a\le 1.65,\ b\ge b_0\) & All \(h>0\) \\
(iv)  & \(0<a\le A_0,\ b\ge b_0(A_0)\) & All \(h>0\) with \(\Lambda\le1\) \\
\bottomrule
\end{tabular}
\end{center}
Here \(A_0\) is any finite positive bound. The thresholds in (iii) and (iv) are finite and existential.
In (i) the entire class \(\mathcal F_+\) is a singleton.
In (iv), for every fixed \(\delta>0\), the condition \(\Lambda\le3/4-\delta\) implies RS for sufficiently large \(b\) depending only on \(A_0,\delta\).
\end{theorem}

The instability test requires \(A>1\) at \emph{every} member of \(\mathcal F_+\).
The general converse remains open for \(b>2.72,\ a>0.32\) outside the large-\(b\) regimes and the further sufficient conditions below.
The theorem classifies points. Counting crossings as \(h\) varies requires additional estimates.

Sections~\ref{sec:2}--\ref{sec:4} show that vanishing thermal variance along a subsequence produces a passing solution.
For the converse the difficulty is the fluctuating self-overlap.
In regime (ii) we first fix its constant mode and then restore the other modes using the same disorder.
In (i), (iii) and (iv) we continue pressure equality by comparing all diagonals whose neighborhoods have zero pressure cost.
Both arguments end with the signed-overlap estimate of Section~\ref{sec:8}, which applies also at \(A=1\).

\subsection{Relation to earlier work}

Manai and Warzel~\cite{MWformula} include a constant longitudinal field in their quantum Parisi formula.
In the numbering of their preprint, Theorems~2.1 and~2.2 give the pressure limit and its variational representations.
For the quadratic model, Theorem~2.6 reduces the path infimum at stationary endpoint and dual data to the span of the endpoint and \(P\).
The restriction to a single replica-symmetric step is a further choice.

Here is the precise relation to \eqref{eq:2}.
Take the covariance function \(\zeta(R)=b^2\|R\|^2/2\).
Their covariance \(N\zeta(R)\) exceeds our edge covariance by \(b^2/2\).
An independent centered Gaussian common to all configurations supplies this difference and contributes zero to the expected log partition function.
Reversing all spins matches the field sign in their (1.5).
To pass from their normalized path measure to the ordinary trace, add \(\log(2\cosh\sqrt{a^2+h^2})\) per site.

At endpoint \(D_*\) take the dual variable \(x_{\mathrm{dual}}=b^2D_*/2\) and the path \(qP\) almost everywhere.
This choice is admissible in the limit since \(D_*-qP\) is positive semidefinite.
Move the initial jump from a positive mass down to zero and integrate the increment from \(qP\) to \(D_*\) at mass one.
The initial increment gives the field \(b\sqrt q\,Z\).
The terminal Gaussian integral contributes \(b^2(D_*-qP,Y)/2\) in the exponent.
The dual term cancels the terminal subtraction, leaving \(Z_{D_*-qP}(h+b\sqrt q\,Z)\) after restoration of the free trace.
The path term is \(+b^2q^2/4\) and the dual cost is \(-b^2\|D_*\|^2/4\).
Their sum gives exactly the correction in \(p_*\).
This evaluation alone determines neither optimality nor the sign of \(A-1\).
Theorem~\ref{thm:main} relates the test to the thermal variance of the original model and, in the four stated regimes, to pressure equality and both limits in \eqref{eq:3}.

The stability calculation of de Almeida and Thouless~\cite{AT} concerns the classical Ising model of Sherrington and Kirkpatrick~\cite{SK}.
For a uniform positive field, Toninelli~\cite{Toninelli} proved a strict pressure gap below the replica-symmetric value on the unstable side.
Lopatto~\cite[Theorem~1.1 and Proposition~1.2]{Lopatto} proved pressure equality up to and including the threshold and described the classical transition curve.
Jagannath and Tobasco~\cite{JT} gave a variational characterization of the Parisi minimizer, and Chen~\cite{Chen} proved the AT criterion for a centered Gaussian external field.
For classical analyticity questions see D'Ambrosio~\cite{DA}.
Section~\ref{sec:15} distinguishes the pressure result from the overlap laws of Aronow and Lopatto~\cite{AL} and the quantitative estimates of Kusuoka and Nakajima~\cite{KN}.

For the quantum model, Kope\'c, Usadel and B\"uttner~\cite{KUB} studied stability in transverse and longitudinal fields, and Young~\cite{Young} analyzed the replica-symmetric instability.
With Gaussian on-site disorder, Kiss, Zar\'and and Lovas~\cite{KZL} average the \emph{square} of the static susceptibility over the effective field, as seen in (13) and (26) of \href{https://arxiv.org/abs/2306.07337}{arXiv:2306.07337}.
Here the external field is uniform and the test ranges over all solutions in \(\mathcal F_+\).
Adhikari and Brennecke~\cite{AB} obtained a free-energy formula by approximation with vector spins.
Itoi, Fujiwara and Sakamoto~\cite[Theorem~5.1]{IFS} gave a sufficient instability test by comparing replica-symmetric and one-step variational bounds.

At zero longitudinal field, Leschke, Manai, Ruder and Warzel~\cite{LMRW} proved replica symmetry breaking at low temperature and weak transverse field.
Pei~\cite{Pei} extended the region of equality of quenched and annealed pressures beyond inverse temperature one for each positive transverse field.
Manai and Warzel~\cite[Theorem~2.3]{MWcorrected} determined the boundary for the model with the extensive correction \(-Nb^2\|D\|^2/4\) in the exponent.
Their use of constrained pressures and a conditional second moment is related to the comparison in Section~\ref{sec:7}.
Our trace has no such correction.
The strong-transverse-field estimates of Manai and Warzel~\cite{MWfield} are compared with \eqref{eq:49} in Section~\ref{sec:13}.

The zero-field companion~\cite{PW} uses analytic reconstruction of a diagonal, auxiliary replicas and a resolvent pole to study fluctuations of the squared overlap.
Here \(h>0\) fixes the sign of the limiting overlap under the vanishing-variance hypothesis.
The cancellation in Section~\ref{sec:3.2} removes the fresh Gaussian from the normalized label weights and permits a separate spectral test at almost every label.

We cite the preprints for comparison only.
Our proof of the pressure bounds is independent of the quantum variational formula.
The spin-glass inputs for the quantum result are the published constrained scalar bound in Section~\ref{sec:7.2} and the scalar overlap-array theorems in Section~\ref{sec:17}.
We remove all auxiliary sources and restrictions before drawing conclusions about the physical Gibbs law.

\subsection{Additional quantitative conclusions}\label{sec:quant}

The following refinements distinguish uniqueness of all solutions from uniqueness among passing solutions.
In each statement we first take \(N\to\infty\) at a fixed triple. Any limit \(b\to\infty\) follows the thermodynamic limit.

\claim{a}{Uniqueness in the RS class}
For \(0<b\le2.51\), all \(a,h>0\), the solution in the RS class is unique and the two-sided test holds.

\claim{b}{Weak transverse fields}
For \(B\ge2\), put \(w=\cosh a-1,\ \rho=e^{B^2}w,\ \delta=1/(10000 B^4)\). Uniqueness in the RS class and the two-sided criterion hold if
\[
   b\le B,\qquad
   \rho<\min\left\{10^{-7}B^{-4},\ \frac{e^{-B^2}}{10^5 B^5},\
                            \frac{e^{-2B^2}}{20B^2}\right\},
   \qquad 4w e^{3B+B^2/2}<\delta . \tag{4}\label{eq:4}
\]
   A larger explicit sufficient region for the two-sided test with uniqueness in \(\mathcal F_+\) is
\[
                              b^2(\cosh a-1)\le .20 .
\]
   In particular this covers \(0<a\le .20,\ b\le3\).

\claim{c}{Isolated crossings}
For \(0<a\le0.02001,\ 1.49\le b\le1.51\) there is exactly one positive crossing in \(h\), with the glass conclusion below and RS at and above it.
For \(a\le10^{-5},\ |b-1.5|\le10^{-8}\) its height lies in \((0.41728443,0.41728643)\).
For \(0.01999\le a\le0.02001,\ |b-1.5|\le10^{-7}\) it lies in \((0.41710943,0.41720943)\).
For \(0<a\le.01,\ 2.4999\le b\le2.5001\) the same single-crossing conclusion holds, with \(1.982<h_{\mathrm{AT}}<1.991\).

\claim{d}{A uniform large-coupling criterion}
There exists \(B_0<\infty\) such that the two-sided test holds for \emph{all} \(b\ge B_0,\ 0<a\le 4/5,\ h>0\).
If any member passes \(A\le1\), it is the only member of \(\mathcal F_+\).
Together with \eqref{eq:4}, this gives a fixed transverse interval for every \(b,h>0\).
Section~\ref{sec:12} gives the explicit choice \(0<a\le 10^{-10}\).
The threshold \(B_0\) for the wider strip is existential.
This argument alone leaves open part of the strip \(a\le 4/5\) at intermediate \(b\).

\claim{e}{The field scale at large coupling}
For any fixed finite \(a>0\) write
\[
\begin{aligned}
 k_a&=\tanh(a)/a, &
 \Lambda&=\frac b{\sqrt{2\pi}}e^{-h^2/(2b^2)},\\
 L_-(a)&=\min\{0.99,\,0.20/(\cosh a-1)\}, &
 L_+(a)&=\frac3{4 k_a^{3/2}} .
\end{aligned}
\]
   For all sufficiently large \(b\), \(\Lambda\le L_-(a)\) gives the two-sided test with a unique solution in \(\mathcal F_+\), and \(\Lambda\le\min\{0.49,L_-(a)\}\) gives RS outright.
For each \(\epsilon>0\), \(\Lambda\ge L_+(a)+\epsilon\) gives the glass conclusion for all sufficiently large \(b\).
In particular, uniformly in \(h\), for \(0<\epsilon<1\) and large \(b\),
\[
\begin{array}{ll}
    0<h\le(1-\epsilon)b\sqrt{2\log b} &\Longrightarrow\quad \mathrm{glass},\\
    h\ge(1+\epsilon)b\sqrt{2\log b} &\Longrightarrow\quad \mathrm{RS}.
\end{array}
\]
   The two scale statements hold uniformly on bounded ranges of \(a>0\).
Section~\ref{sec:11} gives an explicit large-field sufficient test at finite \(a,b\).

\claim{f}{Strong transverse fields}
For every \(h>0\) with \(4b\tanh(a)/a\le1\), there is exactly one member of \(\mathcal F_+\) with \(A\le1\).
It satisfies \(A\le1/9\) and the RS conclusion.
Section~\ref{sec:13} includes the equality case in the field condition.

We make no monotonicity or single-crossing assertion outside claim (c).
Sections~\ref{sec:13}--\ref{sec:14} give a separate high-transverse-field proof and two examples diagnosing the remaining estimates.

\subsection{Strategy of proof}

In Sections~\ref{sec:2}--\ref{sec:4}, an insertion of one site identifies the possible kernels, and a spatial resolvent rules out vanishing thermal variance above the susceptibility threshold.
The projection argument in Section~\ref{sec:2} also works with arbitrary overlap fluctuations.
The upper bound uses the fact that the \emph{individual} physical diagonal kernels are stationary in the limit.

Section~\ref{sec:5} estimates the covariance of the time-averaged outer product. Its contraction bound includes \(b=2.51\).
Section~\ref{sec:7} compares the quantum pressure from below with a scalar model on \(M\).
The scalar comparison uses two facts about posterior variance and a separate estimate for the nonconstant Fourier modes.
The latter keeps the dependence of the static and time-dependent interactions on the same Gaussian matrix.
Section~\ref{sec:8} gives the upper bound and proves concentration, also at equality.
Sections~\ref{sec:6} and \ref{sec:9} cover the small transverse parameters and the numerical enclosures.

Section~\ref{sec:10} localizes the high-field Gibbs law near the signs of a spatial Gaussian field.
This restricts the possible diagonal kernels much more than the bound on the number of jumps does on its own.
The restriction is what allows the test in claim (d) to be uniform for arbitrarily large \(b\).
Section~\ref{sec:12} tracks constants across two ranges that meet at \(b=e^{22}\).

A different comparison avoids imposing \eqref{eq:27} on the nonconstant modes.
Sections~\ref{sec:16}--\ref{sec:18} characterize diagonals of zero pressure cost and obtain a lower bound at a selected one by inserting a site.
Proposition~\ref{prop:19} propagates pressure equality using that bound and a separate trial overlap for each diagonal.
Sections~\ref{sec:20}, 21 and 22 prove regimes (i), (ii) and (iii)--(iv), respectively.
The argument for (ii) uses the diagonal estimate at the original endpoint together with the scalar lower comparison.
Section~\ref{sec:23} describes what remains open.

\subsection{Existence and order of solutions}

On translation-invariant positive kernels of trace at most one that are nonnegative a.e., and \(q\in[0,1]\), apply the map \((C,q)\mapsto(\mathbb E T_C(X),\mathbb E m_C(X)^2)\).
It preserves these conditions.
For the pointwise assertion, discretize the circle by intervals, replacing paths by their left samples in a refining grid.
The spin law at the grid points has positive nearest-neighbor Ising couplings from the entries of \(\exp(a X_{\mathrm{Pauli}}/n)\), and additional nonnegative pair couplings from the cell integrals of \(C\).
Positive association gives nonnegative covariances at any field.
Dominated convergence gives the assertion in the limit.
The domain is closed convex in Hilbert--Schmidt norm times the usual scalar norm (trace is lower semicontinuous on positive operators).
Continuity follows by domination.
The one-site laws averaged over \(X\) have uniformly bounded densities relative to \(\mu_a\), by the two constant paths and \(\|C\|\le1\).
Their kernel means are relatively compact by tightness and compactness of the closed convex hull of a compact set in Hilbert space.
Schauder's theorem applies.
The fixed point set is closed in the compact closure of the image.
Each solution has \(0<q<1\) since \(h>0\), both endpoint atoms have positive weight and \(m_C\) is odd and strictly increasing.

\paragraph{Order at a fixed kernel.}
At a \emph{fixed} nonnegative kernel \(C\), the scalar equation \(q=E m_C(h+b\sqrt q\,Z)^2\) has a unique solution \(q(C)\).
The fixed-kernel differentiation and concavity argument in Section~\ref{sec:5.1} gives the strictly negative derivative of the residual at every root, for any \(b\).
If \(0\le C_1\le C_2\) pointwise then \(q(C_1)\le q(C_2)\), by Griffiths correlation inequalities on the grid for the positive field and oddness for the negative field.
For any pointwise nonnegative coupled solution we therefore have
\[
 q(0)\le q\le q_{\mathrm{sign}},
\]
where the upper scalar equation uses \(\tanh x\), by \(|m_C(x)|\le\tanh |x|\) from sign pairing.
These comparisons use a common \(b,h\).
They do not order two kernels which cross each other.
Section~\ref{sec:5.1} treats the movement of the kernel itself.

\section{Finite-volume estimates and limiting kernels}\label{sec:2}

\begin{lemma}[Time dependence]\label{lem:2}
For the original Gibbs law,
\[
 \mathbb E\langle\|R_{12}-r_{12}P\|^2\rangle\le 8a/N . \tag{5}\label{eq:5}
\]
\end{lemma}
\begin{proof}
At fixed disorder put \(B_n=\langle\widehat s(n)\widehat s(n)^*\rangle\) on the spatial indices, with circle frequencies \(2\pi n\).
These matrices are real symmetric by reflection and translation.
For real \(c\) use \(U=\sum c_i Z_i\).
In a real eigenbasis of \(K\), Fourier transformation of \(\operatorname{Tr}(e^{(1-t)K}Ue^{tK}U)/\operatorname{Tr}e^K\) gives for \(n\ne0\) a sum of
\[
 \frac{|U_{ij}|^2(e^{k_i}-e^{k_j})(k_i-k_j)}
 {\operatorname{Tr}(e^K)((k_i-k_j)^2+4\pi^2 n^2)} .
\]
The numerator summed and normalized is \(\langle[U,[U,K]]\rangle=4a\sum c_i^2\langle X_i\rangle\le4a\|c\|^2\), using quantum expectations here.
Thus \(\sum_{n\ne0}\|B_n\|_{\mathrm{op}}\le a/3\), while \(\sum\operatorname{Tr} B_n=N\).
Parseval and independent replicas bound the left side by \(2N^{-2}\sum_{n\ne0,m}\|B_n\|_{\mathrm{op}}\operatorname{Tr} B_m\).
This also gives the equal-time comparison by independent time translations of the replicas.
The bound is unchanged on deleting a site.
\end{proof}

\begin{lemma}[Tightness and conditioning]\label{lem:3}
The expected jump count per site is at most \(a\).
The empirical kernels \(D^\alpha\) and their random conditional laws are tight, with Hilbert--Schmidt norm on kernels and weak convergence on probability laws.
\end{lemma}
\begin{proof}
The expected number of jumps per site is at most \(a\), by logarithmic differentiation of the trace in \(a\) and \(\|X_i\|_{\mathrm{op}}=1\).
Paths with a bounded number of jumps have compact closure in \(H\).
The empirical second moments \(D^\alpha\) are tight in Hilbert--Schmidt norm.
For example, truncate to paths with at most \(L\) jumps, giving a compact convex hull with the zero kernel adjoined and expected error at most \(a/L\).
Use a sequence of such approximations with summable error probabilities and errors tending to zero.
This proof also gives tightness of the random conditional laws of \(D\) by Markov's inequality.
\end{proof}

For a cavity, remove site 1, retaining the normalization \(1/\sqrt N\) on the remaining system.
Write \(\langle\cdot\rangle_-\) for this Gibbs law and \(g=(g_{1j})_{j>1}\).
For a root path \(\sigma\) the insertion weight is
\[
 L(\sigma,s)=\exp\{hM_\sigma+b\,g\cdot ((\sigma,s_j))_{j>1}/\sqrt N\},
 \qquad \Delta=\int\mu_a(d\sigma)\langle L\rangle_- .
\]
Both \(\int L\,d\mu_a\) and \(\Delta\) are at least \(2\) by the two constant paths.
All positive fixed moments of these variables and of any fixed product of insertion weights integrated over paths are uniformly bounded after Gaussian averaging, by the bound \(1\) on each inner product.
Thus convergence in probability of a bulk event transfers in both directions between full and cavity laws for any fixed number of replicas.
The forward statement follows by H\"older, the reverse by truncating \(\Delta\) and using the lower bound.
Root terms in normalized bounded sums cost \(O(1/N)\).

\subsection{Projection of the cavity row before overlap concentration}\label{sec:2.1}

\begin{lemma}[Stationarity and insertion]\label{lem:4}
In every subsequential physical limit, almost surely \(D(t,u)=D(t-u)\) is continuous and stationary.
There is a representation by labels \((D,v)\), \(v\in\ell^2,\ \|v\|\le1\), conditional iid across replicas in a random environment, with
\[
 R_{\alpha\gamma}=(v^\alpha,v^\gamma)P\quad(\alpha\ne\gamma),
 \qquad D(t,u)\ge\|v\|^2 .
\]
For the one-site marginal tested against \(D\) the representation uses this row insertion.
There is a random probability \(\eta\) on the labels before insertion.
Draw independent standard Gaussian coordinates \(z\), independent of \(\eta\).
Set
\[
\begin{gathered}
 r=\|v\|^2,\qquad x=h+b\,z(v),\qquad W(D,v,z)=Z_{D-rP}(x),\\
 \Delta_0(z)=\int W(E,w,z)\,\eta(dE,dw).
\end{gathered}
\]
The label law after insertion is \(W\eta/\Delta_0\), and the root conditional on its label has law \(\nu_{D-rP,x}\).
Here \(z(v)\) is the \(L^2\) sum of the Gaussian series.
Only tests measurable from the physical arrays, such as \(D\) and the pair overlaps, may be treated as permutation-invariant when replacing empirical means by a root.
\end{lemma}

\begin{proof}[Proof of the insertion assertion of Lemma~\ref{lem:4}]
On the cavity system let \(U=(M_j)_{j>1}/\sqrt N\).
Diagonalize \(\langle UU^T\rangle_-\) in decreasing order using a disorder-measurable basis.
Choose a slowly increasing deterministic \(k_N\le\sqrt N\) as below.
Let \(v_N\) consist of the first \(k_N\) coordinates of \(U\) padded by zeros, and write \(\Pi\) for this projection in the original coordinates.
Two independent cavity draws have omitted inner product of mean square at most \(1/(k_N+1)\), since the eigenvalues sum to at most one.
For strong tightness of the retained projection a trace-tail bound is also needed.

Along a subsequence take the limits of the expected eigenvalues at each fixed index, say \(\ell_j\), with \(\sum\ell_j\le1\).
Choose \(k_N\) on this subsequence tending to infinity slowly enough that the sum of the absolute errors in these first \(k_N\) expectations tends to zero.
The omitted inner-product estimate tends to zero.
Now the expected squared tail of \(v_N\) beyond \(k\) has limsup at most \(\sum_{j>k}\ell_j\).
This proves strong tightness for the retained projections, allowing a possible diffuse residual in \(U\).
Take a further subsequence so the random cavity laws of \((D,v_N)\) converge in distribution to \(\eta\), by Lemma~\ref{lem:3} and tightness of the mean laws.

For \(A^\sigma=((\sigma,s_j))_{j>1}/\sqrt N\), the projection \(\Pi A^\sigma\) differs from \(M_\sigma\Pi U\) in mean square by at most \(k_N a/(3N)\), uniformly even after taking the supremum over unit \(\sigma\) inside the expectation.
This follows by bounding the squared operator norm by the squared Hilbert--Schmidt norm and summing the nonzero-frequency bounds of Lemma~\ref{lem:2} over the projected spatial directions.
Project the Gaussian row onto this same subspace.
Its coordinates have the law of the initial segment of \(z\).
After the orthogonal Gaussian integral, the linear exponent for each replica can therefore use \(b M_\sigma z(v_N)\), the diagonal covariance can use
\[
 b^2(D-\|v_N\|^2P,Y_\sigma),
\]
and the residual cross covariances converge to zero in \(L^1\).
For the latter use \eqref{eq:5}, the omitted inner-product estimate and the projection bound.
Here \(D\) denotes the old sum with denominator \(N\).

For clarity, these substitutions work inside normalized expectations.
With \(\eta_N\) the cavity law, form \(\Delta_{0,N}\) by the displayed formula with \(\eta_N\).
Conditional first and second moments of \(\Delta\) over the orthogonal Gaussian coordinates are \(\Delta_{0,N}\) and \(\Delta_{0,N}^2\) up to integrated \(o(1)\), respectively.
This follows from the preceding covariance calculation on one and two replicas.
The exponents have uniform exponential moments of every fixed order by the bounds on the path norms.
Truncation of the mixed term gives \(\mathbb E|\Delta-\Delta_{0,N}|^2=o(1)\).
All denominators are bounded below by a fixed positive constant from the two constant paths and \(\|D\|,\|v_N\|\le1\).
Replace the denominators first by H\"older, then integrate the orthogonal Gaussian coordinates in the numerator.
For passage in the remaining Gaussians, truncate \(z(v_N)\) to the first \(k\) coordinates.
The mean square error is controlled by the expected trace tail just proved.
Bounded truncation, convergence for the finite projection and then \(k\to\infty\) give the stated rule.
The fixed product argument works for every finite number of replicas, and the overlap identifications transfer by Lemma~\ref{lem:3}.
This yields the asserted independent, identically distributed labels conditional on \((\eta,z)\).
The pointwise inequality and stationarity will follow in Section~\ref{sec:3.3}.
\end{proof}

\paragraph{A single-label identity.}
By site symmetry, test the empirical kernel against any bounded continuous function of that kernel and then replace one summand by the root.
Disintegrating the resulting identity only over \(D\) gives, almost surely,
\[
     D=\int G_{D-rP}(x)\,\beta_D(dr,dx),\qquad 0\le r\le1, \tag{5a}\label{eq:5a}
\]
for a probability measure \(\beta_D\).
The mixing law need have no field symmetry.
Conditioning on the physical kernel \(D\) alone gives no reason for \(x\) to be Gaussian.
The reconstruction in Section~\ref{sec:3.3} uses only \eqref{eq:5a} and therefore applies even when \(V_N\) stays positive.

\section{Consequences of vanishing thermal variance}\label{sec:3}

For Sections~\ref{sec:3.1} and~\ref{sec:3.2} take a subsequence with \(V_N\to0\).
In the full law let \(m_i=\langle M_i\rangle,\ q_N=N^{-1}\sum m_i^2\), and use superscript minus for cavity versions, with denominator \(N\) throughout.
From Lemmas~\ref{lem:2}--\ref{lem:3},
\[
 R_{\alpha\gamma}=q_N P+o_{L^2}(1)\quad(\alpha\ne\gamma),
 \qquad q_N-q_N^-\longrightarrow0\quad\text{in }L^2 .
\]
For the latter claim transfer the overlap statement to the cavity, then average out the cavity replicas.
In particular the cavity overlap has vanishing conditional variance in expectation, so \eqref{eq:6} below also holds in the cavity with the same normalization.
The same argument and Jensen give in the cavity
\(N^{-1}\sum_{j>1}m_j^-s_j^\alpha=q_N^- e+o_{L^2}(1)\).
If \(\Sigma\) is the thermal covariance matrix of \((M_i)\), then
\[
 V_N=N^{-2}\mathbb E\{\operatorname{Tr}\Sigma^2+2m^T\Sigma m\},\qquad
 \mathbb E\|\Sigma\|_{\mathrm{op}}/N=o(1). \tag{6}\label{eq:6}
\]
These statements require no orientation or absolute value of the overlap.

\subsection{Inserting a row}\label{sec:3.1}

Here and below take subsequential limits of the tight variables as needed.
Denote the limiting cavity pair \((q_N^-,\mathcal L_-(D))\) by \((q,\eta)\), possibly random.
The following rule describes the inserted site.

\begin{itemize}
\item Draw a standard normal \(z\) independent of this pair, set \(x=h+b\sqrt q\,z\), and write \(C_D=D-qP,\ W_D(x)=Z_{C_D}(x)\).
\item Conditional on these variables the full replica labels have the product law with common marginal
\[
  \eta_x(dD)=W_D(x)\eta(dD)/\int W_E(x)\eta(dE).
\]
  Given the labels, the root paths are independent with laws \(\nu_{C_D,x}\).
\end{itemize}

The rule holds for bounded continuous tests of these observables.
Throughout these computations one may carry bounded functions of the old paths and old disorder as coefficients before the new row integral.
When only tight scalar statistics of these coefficients are required, include them in the joint subsequence.
We never assert that arbitrary such coefficients are functions of the labels.
To verify it, first restrict to \(q_N^-\) bounded away from zero.
Project \(g\) along \(m^-/\sqrt{Nq_N^-}\), writing the coordinate \(z\), and integrate its orthogonal complement.
For a fixed number of replicas the Gaussian means tend to \(b\sqrt q\,z M_\sigma\), the residual diagonal covariances to \(b^2(C_D,Y_\sigma)\) and all residual cross covariances to zero by \eqref{eq:5} and the preceding overlap identities.
The errors from replacing these means and covariances by their finite-\(N\) label expressions tend to zero in integrated \(L^1\) by the moment bounds.
In particular \(\Delta-\int Z_{D-q_N^-P}(h+b\sqrt{q_N^-}z)\,\mathcal L_-(D)(dD)\to0\) in \(L^2\), by the one- and two-copy computations.
More explicitly, conditional on the old disorder and \(z\), the first moment over the orthogonal row equals the displayed approximant up to an integrated \(o(1)\), and the second moment equals its square up to an integrated \(o(1)\).
The approximant is bounded by a fixed multiple of \(e^{b|z|}\), so truncation also controls the mixed product in the square error.
Both denominators have a uniform strictly positive lower bound.
Substitution in products divided by \(\Delta^k\) follows by truncation and H\"older.
On a limiting event \(q=0\) one may integrate the entire row with no projection, obtaining \(x=h\).
More precisely on \(q_N^-\le\epsilon\) the cross terms cost \(O(\epsilon)+o(1)\) in the unprojected computation, and then \(\epsilon\downarrow0\).
All statements can be localized by continuous cutoffs in the cavity pair.

\subsection{Cancellation at positive field}\label{sec:3.2}

At zero field the sign of a replica requires a separate choice of orientation~\cite[Section~8]{PW}.
Here we can work with \(r_{12}\) itself.
Exchangeability at a site and the row rule give, conditionally on the limiting \(q\),
\[
 q=\mathbb E\left[\left(\int m_{C_D}(x)\,\eta_x(dD)\right)^2\,\middle|\,q\right].
\]
In particular \(q=0\) is impossible since \(m_{C_D}(h)>0\). For any bounded continuous function \(f(D)\),
\[
 \frac1N\sum_i\langle (M_i-m_i)f(D)\rangle^2
 \le\|f\|_\infty^2\|\Sigma\|_{\mathrm{op}}/N .
\]
Use replicas to expand the left side in expectation and apply the row rule.
It gives zero for the mean square of \(\operatorname{Cov}_{\eta_x}(m_{C_D}(x),f(D))\).
A countable determining family, equivalence of \(\eta_x,\eta\), Fubini and continuity now give, for almost every cavity environment, the \emph{same function} \(m_{C_D}(x)\) for \(\eta\)-almost all labels, at every real \(x\).
Here \(b\sqrt q>0\) supplies full support.
Integrating in \(x\) shows \(W_D(x)/W_D(0)\) is common.
Thus the new label law is
\[
 \eta_*(dD)=W_D(0)\eta(dD)/\int W_E(0)\eta(dE)
\]
independently of \(z\).
Uniqueness of the Laplace transform on \([-1,1]\) gives the same conditional law of \(M\) for all these labels at each \(x\).

The identities \eqref{eq:1} now hold \emph{label by label}.
For instance, test \(D^1\) against a fixed linear functional and a bounded continuous function of \((q_N,D^1)\), replace the empirical kernel by the root kernel in expectation by site symmetry, and use the rule.
The right side is the Gaussian average of \(G_{D^1-qP}(x)\) at this very label.
Similarly test \(r_{12}\) with the same functions to obtain the equation for \(q\).
Thus in the full limit \((q,D^1)\) satisfies the first two equalities of \eqref{eq:1}, with \(C=D^1-qP\), almost surely.
The same testing argument applies to an empirical mean of any bounded continuous function of finitely many \(M_i^\alpha\).
For precision, call the empirical mean \(H_N\), and include it as an argument in a bounded continuous test of \((q_N,D^1,H_N)\).
It is unchanged up to \(O(1/N)\) on removing the root and the integrated row weights are independent of \(z\) after normalization.
Its limit is the Gaussian mixture of the corresponding product of the common conditional laws, given \((q,D^1)\).
This last argument uses just multiplication of the bulk integrand by a bounded test before integrating the row.
In particular if \(H_\infty\) is the limiting empirical mean and \(g(q,D^1)\) is the indicated Gaussian mixture, the limiting identity tests \(H_\infty-g(q,D^1)\) against all functions of the three variables.
Hence that difference vanishes almost surely.
No independence of the test from the old paths is required.

\subsection{Time symmetry of a label}\label{sec:3.3}

\begin{proof}[Completion of the proof of Lemma~\ref{lem:4}]
Return to an arbitrary physical subsequence.
Stationarity in distribution allows a randomly translated nonstationary kernel.
To prove stationarity of each realization we reconstruct the full kernel from its restriction to a half-square, as in the zero-field argument~\cite[Section~6]{PW}.
The mixture \eqref{eq:5a} supplies the regularity needed for this reconstruction without any assumption on \(V_N\).

First, every \(D\) in \eqref{eq:5a} is continuous and real analytic off the diagonal.
Continuity follows directly from \eqref{eq:5a} and the absence of jumps at prescribed times.
Here is a local implicit-function argument for analyticity.
Fix the mixing measure of this particular solution.
For a small real parameter vector \(u\) let \(\phi(t)=t+\sum u_j v_j(t)\) for real trigonometric polynomials \(v_j\), with \(J=\phi'\).
The pulled-back kernel \(E=D\circ(\phi,\phi)\) satisfies \(E=\mathcal F(u,E)\), where \(\mathcal F\) is the right side of \eqref{eq:5a} with the following changes.
Each jump contributes a Jacobian \(J\), \(M\) is replaced in the exponent by \(\int Js\), and the interaction uses \((E-rP)J\otimes J\) (pointwise multiplication).
The reported kernel remains \(s\otimes s\).
This change of variables holds also when a jump crosses the origin, since the two initial signs are summed and one can use unordered points on the circle.

This map into \(L^2\) is analytic near \((0,D)\).
In its complex extension divide numerator and denominator by \(e^{|x|}\).
The real part of \(J\) is positive and integrates to one, the Jacobian product is bounded by \(2^{\#\mathrm{jumps}}\) and the quadratic tilt is uniformly bounded in a small ball.
The normalized real denominator at the base point is bounded below uniformly in \(x\) by a constant path.
Cauchy estimates on a neighborhood give a common smaller ball on which no denominator vanishes.
The same uniform bounds give analytic dependence for the output evaluated at any fixed pair of times.
The derivative in \(E\) is compact, being an integral of bounded rank-one operators (a one-site covariance).
Let \(L=I-\mathcal F_E\) at the base point.
It is Fredholm of index zero.
Choose as many trigonometric moment functionals as \(\dim\ker L\) whose restriction to that kernel is invertible, and project the equation onto \({\mathrm{ran}}\, L\).
Adjoin the chosen moment equations, prescribing the moments of \(D\circ(\phi,\phi)\).
These prescribed scalars are analytic by changing variables onto the fixed \(D\) and using the analytic inverse diffeomorphism and its Jacobian.
The augmented derivative in \(E\) is an isomorphism.
The analytic implicit function theorem and continuity of pullback in \(L^2\) give analytic dependence of this particular \(E\), even for a nonisolated solution.
Evaluating the original equation at two distinct times and choosing two vector fields moving them independently proves the claim.

Consequently restriction of such a kernel to an open half-square determines the entire kernel.
For the inverse on the range of the physical law, take a Borel full-measure set on which \eqref{eq:5a} holds with its regular conditional probability kernel, with the symmetry, positivity and trace bounds.
Equality in \eqref{eq:5a} is Borel by the integral formula.
The half-square restriction is injective on that set by analyticity and connectedness of the torus off its diagonal, even though the measures in \eqref{eq:5a} may differ.
Lusin--Suslin gives the measurable inverse.
The same argument permits the extra coordinate \(q\) in Section~\ref{sec:3.2}.

At fixed disorder path reflection about the ends of any half-circle is positive on functionals of that half.
Given the two endpoint configurations the halves have independent, mutually reflected bridge laws, by the time-local real symmetric transfer matrices.
This applies to products of replicas.
In a limit the law of \(D\) is reflection invariant.
Reflection acts on \(L^2\) of this law as a self-adjoint unitary.
Its quadratic form is nonnegative on functions of the half restriction by passage first on bounded continuous tests.
The inverse and density give nonnegativity on the full space, hence reflection is the identity there.
A countable dense set of axes and continuity give all reflections and translations pathwise.

For two replicas multiply a bounded half test by the integral against a real function on the half of \(s_i^1-s_i^2\), reflect, and average over \(i\).
Use \eqref{eq:5} to pass to the limit.
In addition to both half-diagonals the limiting test may use the scalar \(r_{12}\), recovered by integrating the half restriction of the cross kernel.
All these coordinates are now invariant under reflection, so squared tests localize the inequality at their joint values.
Taking bump functions tending to a point mass gives
\[
 D^1(t,\theta t)+D^2(t,\theta t)\ge 2r_{12}
\]
for reflection \(\theta\), almost surely.
Countable dense tests and axes suffice, using continuity.
For the labels in Lemma~\ref{lem:4} this holds for almost all pairs of independent draws conditional on the environment.
Take pairs of points tending to the same point of the conditional support in the product of Hilbert--Schmidt and strong \(\ell^2\) topologies.
Use the closed \(L^2\) cone inequality \(D^1+D^2\ge2(v^1,v^2)P\) before taking the limit, then continuity of the individual kernels.
This proves \(D\ge\|v\|^2P\) pointwise for almost all labels.
The inserted and cavity laws are equivalent.
\end{proof}

We now return to the subsequence with \(V_N\to0\).
The further extraction in Lemma~\ref{lem:4} preserves the physical marginal in any joint limit used here or in Section~\ref{sec:4}.
For the iid law \(\eta_*\) of Section~\ref{sec:3.2}, the same two-replica inequality gives \(D\ge qP\) pointwise.
Also \(D-qP=\mathbb E T_{D-qP}(X)\) is positive semidefinite by stationarity and \eqref{eq:1}.
Thus these labels belong to \(\mathcal F_+\).

\section{A spatial resolvent test for the squared susceptibility}\label{sec:4}

We prove \(A\le1\) at almost every label obtained in Section~\ref{sec:3}.
We use the auxiliary-replica diagonal and the resolvent pole of the zero-field argument~\cite[Sections~7--8]{PW}.
The response now depends on the random field at a given label.
We need a diagonal that approximates a function of this response while leaving the two replicas in the test vector thermally centered.
We therefore construct the diagonal from other replicas.
The spectral estimate first conditions on those paths and removes the mass of the exceptional eigenspaces.
Only then do we condition the limiting identities on the physical label.

Fix \(k\) and a continuous \(l:[-1,1]^k\to(0,\infty)\). Define
\[
 L_i=l(M_i^3,\ldots,M_i^{k+2}),\quad
 x_i=(M_i^1-M_i^2)/\sqrt2,\qquad H_L=\operatorname{diag}(L_i)-bW.
\]
In this section \(x\) denotes the difference vector, and \(X\) the effective field. For \(\operatorname{Im}\zeta>0\) put
\[
 B_\zeta=(H_L-\zeta I)^{-1},\quad s_N=\operatorname{Tr}B_\zeta/N,\qquad
 t_N=x^T B_\zeta x/N .
\]
Condition in a subsequential limit on \(\theta=(q,D^1)\).
Use \(E_\theta\) for the following one-site experiment.
Draw \(X=h+b\sqrt q\, Z\), then draw the \(k\) auxiliaries independently from the law of \(M\) at that field and label.
Let \(L\) be their image under \(l\) and \(c=\chi_{D^1-qP}(X)\).
The trace and the conditional mean \(t\) of the limiting vector resolvent obey
\[
 s=E_\theta\frac{1}{L-\zeta-b^2s},\qquad
 t=\alpha(1+b^2t),\quad
 \alpha=E_\theta\frac{c}{L-\zeta-b^2s}. \tag{7}\label{eq:7}
\]
Here \(s_N\) has a deterministic limit given \(\theta\).
The trace equation has at most one upper half-plane solution, since taking imaginary parts gives \(b^2E_\theta |L-\zeta-b^2s|^{-2}<1\), and subtraction and Cauchy--Schwarz give uniqueness.
A limit with nonnegative imaginary part automatically has positive imaginary part.

\subsection{The row calculation}\label{sec:4.1}

Delete the root from the matrix, retaining the auxiliary spins on the other sites.
Denote the minor resolvent by \(B^-\) and the restricted difference by \(x^-\).
Schur complementation gives
\[
 B_{11}=(L_1-\zeta-b^2 g^T B^- g/N)^{-1},\qquad
 (B_\zeta x)_1=B_{11}(x_1+b\,g^TB^-x^-/\sqrt N).
\]
Under the cavity measure \(g\) is independent of the minor and the old paths.
Its normalized quadratic form differs from \({\mathrm{Tr}}B^-/N\) by \(o_{L^p}(1)\) for each fixed finite \(p\), by the Gaussian moment bounds and \(\|B^-\|\le1/\operatorname{Im}\zeta\) in operator norm.
The linear form divided by \(\sqrt N\) has all fixed moments bounded.
The insertion bounds transfer these estimates to full expectations.
The trace changes by \(O_\zeta(1/N)\) by interlacing, and \(t_N-(x^-)^TB^-x^-/N\) equals \(B_{11}(x_1+b g^TB^-x^-/\sqrt N)^2/N\), negligible in \(L^1\).
Thus one can test the root trace identity against bounded continuous functions of \((\theta,s_N)\), replacing them by their old-path versions.
Integrating the row as in Section~\ref{sec:3}, the label reweighting is independent of \(Z\) and all auxiliary \(M\) laws agree at fixed field.
Averaging the root identity by spatial symmetry gives the first equation in \eqref{eq:7} conditionally on \((\theta,s)\).

For the second equation test the root term \(x_1(B_\zeta x)_1\) against bounded continuous functions of \(\theta\).
Replace \(B_{11}\) by \(u=(L_1-\zeta-b^2 s^-)^{-1}\) as above.
To make explicit the only linear Gaussian integration involved, put \(p=m^-/\|m^-\|\), \(v=B^-x^-\), and \(A_j^\gamma=(\sigma^\gamma,s_j^\gamma)\) with \(\sigma^\gamma\) the newly inserted paths.
In the integrand tilted by the \(k+2\) insertions, after denominator replacement, \(g^Tv/\sqrt N\) integrates to the ordinary exponential factor times
\[
 z\,p^Tv/\sqrt N+\frac bN\sum_{\gamma=1}^{k+2}(A^\gamma)^T(I-pp^T)v . \tag{8}\label{eq:8}
\]
This follows by completing the square perpendicular to \(p\).
Restrict first to \(q_N^->\epsilon\) and then remove the cutoff using \(q>0\) and the uniform moment bounds.
The estimates for the denominator replacement also apply with the linear form by H\"older.
The coefficients of the path-linear terms are bounded at fixed \(\zeta\) since \(\|v\|_2\le\sqrt{2N}/\operatorname{Im}\zeta\).

In the limiting root integrals \(E[x_1\mid X,\text{labels}]=0,\ E[x_1^2\mid X,\text{labels}]=c\).
This cancels the first term in \eqref{eq:8} and every auxiliary term even with the factor \(u\).
Time symmetry gives
\[
 E[x_1\sigma^1\mid X,\text{labels}]=ce/\sqrt2,\qquad
 E[x_1\sigma^2\mid X,\text{labels}]=-ce/\sqrt2 .
\]
Hence the second term of \eqref{eq:8} paired with \(x_1\) contributes \(bc(x^-)^T(I-pp^T)v/N\).
The projection is negligible since \(p^Tx^-/\sqrt N\to0\) by the cavity version of \eqref{eq:6}.
All of these replacements hold also inside the bounded old-path coefficients.
In detail the one-site path means and mixed means converge in \(H\) under convergence of the labels and field, by bounded convergence of the densities, so the errors pair to zero against uniformly norm-bounded coefficient vectors or functions.
The joint old-path weights left over after the root integral are exactly the limiting full weights, since \(\prod W_{D^\gamma}(X)/(\int W_E(X)\eta(dE))^{k+2}\) is independent of \(Z\).
The factors \(s^-,(x^-)^Tv/N\) can be carried along as bounded old observables, then replaced back by \(s_N,t_N\).
In particular for each bounded continuous test \(F(\theta)\) the resulting limiting equality reads
\[
 E[F(\theta)t_\infty]
   =E[F(\theta)\alpha(\theta)(1+b^2t_\infty)],
 \qquad t_N\Rightarrow t_\infty\ \text{along the chosen joint subsequence}.
\]
The conditional equation for \(t=E[t_\infty\mid\theta]\) follows. This explains why no random sign for either replica occurs in \eqref{eq:7}.

\subsection{Spectral support needed for the test}\label{sec:4.2}

The diagonal depends on \(W\), so a statement for deterministic deformations alone would not suffice.
Given just the \(k\) auxiliary paths, the conditional density of the Gaussian coordinates \(g_{ij}\) is a standard Gaussian times a log-concave factor.
Its log factor is a linear function minus \(k\) times the log partition function.
The conditional mean of \(bW\) is
\[
 \frac{b^2}{N}\left[\sum_{\gamma=3}^{k+2}((s_i^\gamma,s_j^\gamma))_{ij}
   -k\,\mathbb E\{(\langle(s_i,s_j)\rangle)_{ij}\mid\text{auxiliaries}\}\right].
\]
This follows by integration by parts, and the displayed diagonal cancels. Its positive part has trace at most \(k b^2\).

We use Harg\'e's centered Gaussian convex domination theorem~\cite{Harge} for a Gaussian times a log-concave density.
Translating the conditional law by its mean leaves a log-concave factor relative to the standard Gaussian (translation contributes a linear log factor).
Apply the theorem to the exponential of a positive multiple of the maximum eigenvalue of the centered \(bW\) minus the fixed diagonal.
For the comparison Gaussian, Sudakov--Fernique bounds the mean maximum by
\[
 \mathbb E\sup_{\|v\|_2=1}
 \{2b\,g'\cdot v/\sqrt N-\sum L_i v_i^2\}
 \le -\tau+\frac{b^2}{N}\sum_i(L_i-\tau)^{-1},\quad \tau<\min_i L_i .
\]
Here \(g'\) is a standard spatial Gaussian.
Indeed the increment variance of \(bv^TWv\) is at most \(4b^2(1-(v\cdot w)^2)/N\le 4b^2\|v-w\|^2/N\), and completing squares proves the final bound.
Gaussian Lipschitz concentration (constant at most \(2b/\sqrt N\)) applied to the exponential moment gives, with probability tending to one, this same upper bound plus any fixed positive error for the \emph{centered conditional} matrix.

The empirical average in this bound converges in the joint limit with \(\theta\) to \(E_\theta (L-\tau)^{-1}\) by Section~\ref{sec:3.2}.
Adding back the mean can produce at most \(k b^2/\epsilon\) eigenvalues more than \(\epsilon\) past the bound, by the trace estimate and the min-max principle.
Conditional on the disorder and auxiliaries, the expected mass of \(x/\sqrt N\) in a subspace of rank \(r\) determined by these data is at most \(r\|\Sigma\|_{\mathrm{op}}/N\).
Thus \eqref{eq:6} removes that exceptional spectral mass.
In particular the limiting conditional vector spectral measure giving \(t\), as well as the normalized trace measure, is supported on
\[
 [\,\tau-b^2 E_\theta (L-\tau)^{-1},\,\infty) \qquad (\tau<\min l). \tag{9}\label{eq:9}
\]
One formal way to take the limits is to include the two positive spectral measures in the subsequence, of masses at most 2 and 1.
They are tight by the usual Gaussian net bound on \(\|W\|_{\mathrm{op}}\) and boundedness of \(l\).
Use countable dense \(\zeta,\tau\), fixed positive rational errors in the eigenvalue bound, and then continuity.
The vector measure in \eqref{eq:9} can be averaged conditionally on \(\theta\).
The equations hold for all upper half-plane arguments by continuity.
The conditioning on \(\theta\) here is in the limiting identities.
The bound on the exceptional vector mass uses only the disorder and auxiliaries before taking that limit.

\subsection{Exclusion of a pole}\label{sec:4.3}

Suppose at a limiting label there is a choice \(u_0=1/l>0\) with
\[
 b^2 E_\theta u_0^2<1,\qquad b^2 E_\theta u_0 c>1 . \tag{10}\label{eq:10}
\]
At \(\zeta_0=-b^2E_\theta u_0\), \eqref{eq:9} with a sufficiently small positive \(\tau\) puts both spectra strictly to the right, by the first inequality.
For real \(w\le0\) the parametrization
\[
 \zeta=w-b^2 E_\theta (L-w)^{-1},\qquad s=E_\theta(L-w)^{-1}
\]
has positive derivative in \(w\), and is the branch of \eqref{eq:7} from \(-\infty\) to \(\zeta_0\).
This follows by local inversion and the upper half-plane uniqueness, or by continuation from \(-\infty\).
Along it \(b^2\alpha\) increases continuously from zero to a value greater than one.
At its first value one, \(t\) is finite by \eqref{eq:9}, contradicting the second equation of \eqref{eq:7}.

Write \(A=b^2 E_\theta c^2\).
If \(A>1\), choose \(1/A<\lambda<1/\sqrt A\).
For the target \(u_0=\lambda c\) the two expressions on the left of \eqref{eq:10} are \(\lambda^2 A\) and \(\lambda A\), respectively.
At \(A=1\), Cauchy--Schwarz rules out any such pair of strict inequalities.

For \(A>1\) the strict margins allow approximation by finitely many auxiliary replicas.
At a fixed label \(c\) is a bounded continuous function of the strictly increasing \(m_C(X)\), extended by zero at the two endpoints (the endpoint atoms give saturation).
The empirical mean of \(k\) auxiliaries converges to \(m_C(X)\) in mean square.
Add a small positive constant to the target function, then approximate it uniformly on \([-1,1]\) by a strictly positive polynomial with rational coefficients.
This gives \eqref{eq:10} for some finite \(k\) with \(l\) the reciprocal of such a polynomial of the auxiliary mean.
Use this countable family simultaneously by diagonal subselection, so the exceptional null set is independent of the choice.
This contradiction proves the unrestricted implication of Theorem~\ref{thm:main}.

\section{Diagonal response in the stationary subspace}\label{sec:5}

\subsection{A covariance bound up to coupling 2.51}\label{sec:5.1}

Let \(\overline Y\) be \(Y\) averaged over simultaneous time translations.
The orthogonal projection taking \(Y\) to \(\overline Y\) will also be used for empirical kernels.
In Fourier coordinates \(\overline Y\) has entries \(p_n=|\widehat s(n)|^2\), with \(p_0=z=M^2,\ p_{-n}=p_n\) and \(\sum p_n=1\).
Norms of stationary kernels are ordinary \(\ell^2\) norms of the entries.

\begin{lemma}[Projected covariance]\label{lem:5}
Suppose \(b\le2.51,\ 0\le q\le1\), and \(D\) is stationary positive semidefinite of trace at most one.
Uniformly in \(a>0\) and the real field \(x\), the covariance of \(\overline Y\) under \(\nu_{D-qP,x}\) has operator norm at most \(L=.31731\).
\end{lemma}

\begin{proof}
For \(n\ne0\),
\[
 p_n\le (4/\pi^2)\cos^2(\pi |M|/2)\le .4053(1-z).
\]
For the first inequality align the phase and take the positive occupation set on the largest values of the cosine with its given length.
For the second use \(\sin(\pi t/2)\ge t\) on \([0,1]\).
By concentrating the positive-frequency mass in as few entries as allowed,
\[
 \|\overline Y-zP\|^2\le S(1-z)^2,\qquad
 S=.347>2\big(.4053^2+(.5-.4053)^2\big). \tag{11}\label{eq:11}
\]

We first prove that with \(d_x=E_\nu z,\ j_x=E_\nu z(1-z)\), at least one of
\[
          j_x\ge .04(1-d_x),\qquad j_x\ge .15 d_x \tag{12}\label{eq:12}
\]
holds. This small improvement over a two-endpoint distribution is useful at the upper end of the window.

Use \(u=|M|,\ z=u^2\) and write \(D_0=(P,D)\). Before the nonconstant Fourier tilt the density on \(0<u<1\), up to a common multiplier, is
\[
 B(z)=\cosh(x\sqrt z)\exp\{b^2(D_0-q)z/2\}
        \sum_{j\ge0}\frac{[a^2(1-z)/4]^j}{j!(j+1)!},
\]
with an atom \(2B(1)/a^2\) at \(u=1\).
This follows from the uniform jump spacings.
In the sector of \(2l\) jumps the positive fraction has, after averaging the initial sign, the \(\mathrm{Beta}(l,l)\) density, since the two initial choices give parameters \((l+1,l)\) and \((l,l+1)\).
The nonzero modes multiply the continuous density by a function \(H(u)\) between 1 and \(\exp(2.51^2\cdot .4053/2)<3.6\), leaving the atom unchanged.

The function \(B\) is log concave in \(z\).
For the hyperbolic term use monotonicity of \(\tanh t/t\).
For the series \(F(y)=\sum y^j/(j!(j+1)!)\), the logarithmic derivative is the weighted average of \(1/(j+2)\) with the series weights.
This decreases with \(y\) by monotone likelihood ratio and is at most \(1/2\).
Thus if \(a\le1\) then \((\log B)'\ge-2.51^2/2-1/8>-4\).

For \(a>1\), keep \(H\) and the atomic coefficient \(2/a^2\) and replace \(B(z)\) by \(e^{t z}\) choosing the same mean \(d_x\).
Such a parameter exists by strict increase from 0 to 1.
The replacement can only \emph{decrease} \(j_x\).
In fact the normalized old density divided by the new one is log concave in \(z\), including the atom.
The old minus new signed measure has nonnegative sign on an interval and nonpositive sign outside.
Integrate the concave quadratic \(z(1-z)\) after subtracting the affine function joining its values at the two cuts.
The affine part integrates to zero by matching the mean and mass.
Endpoint or equality cases follow by the same sign argument.

Two univariate inequalities suffice.
For lower bounds on the integrals take \(H=3.6\) on the negative part and \(H=1\) on the positive part.
Lower Riemann sums on 2048 equal subintervals, with the atom retained in the second inequality, give
\[
\begin{split}
 &\int_0^1 (u^2-.04)(1-u^2)e^{-4u^2} H(u)\,du>0,\\
 &\int_0^1 (.85-u^2)u^2 e^{-4u^2} H(u)\,du-.30 e^{-4}>0.
\end{split} \tag{13}\label{eq:13}
\]
For \(a\le1\) the monotone factor \(B(z)e^{4z}\) preserves the first sign by comparison with its value at the sign change.
The atom contributes zero.
For \(a>1\) the first bound applies when \(t\ge-4\).
When \(t\le-4\) use the second, with atomic coefficient at most 2 and decreasing factor \(e^{(t+4)z}\).
This proves \eqref{eq:12}.

For a unit test kernel change its sign to have coefficient \(\alpha\ge0\) at zero.
Write \(u,v\) now for \(\sqrt S\) times the norms of the negative and positive parts of its other coefficients.
The projection \(T\) of \(\overline Y\) satisfies
\[
 \alpha z-u(1-z)\le T\le \alpha z+v(1-z),\qquad
 \alpha^2+(u^2+v^2)/S\le1.
\]
If \(\alpha\le v\) the range length is at most \(\sqrt{2S}\). Otherwise put \(l=\alpha+u,\ k=\alpha-v,\ m=E_\nu T\). Then
\[
 \operatorname{Var}T
 \le l^2/4-\big(m-(\alpha-u)/2\big)^2-lk j_x
\]
by expanding \(E(T+u)(\alpha-T)\ge lk j_x\).
With the first alternative of \eqref{eq:12} use \(1-d_x\ge(\alpha-m)/l\) and maximize the quadratic in \(m\).
The answer is at most
\[
 (l-.04k)^2/4\le ((1-.04)^2+S(1+.04^2))/4<.31731 .
\]
With the second alternative use \(d_x\ge(m-v)/k\). The bound becomes
\[
 (1+\eta)^2l^2/4-\eta l k,\quad\eta=.15.
\]
As a quadratic form on the unit ball this has largest eigenvalue given by the positive root of
\[
 t^2-\big((1+\eta)^2(1+S)/4-\eta\big)t
       -\eta^2((1+S)^2-1)/4=0.
\]
Indeed the coefficient vectors of \(l,k\) in the rescaled coordinates have squared norm \(1+S\) and inner product 1.
This root is below \(.31731\).
All bounds have strict numerical slack.
\end{proof}

\paragraph{Solving the diagonal equation.}
Work in the closed stationary positive trace-at-most-one set.
At fixed \(q\) the map \(\mathcal G(D,q)=\mathbb E G_{D-qP}(X)\) has derivative on stationary kernels equal to \(b^2/2\) times the averaged covariance of \(\overline Y\).
Indeed the output is stationary and the direction pairs only with \(\overline Y\).
The derivative is positive self-adjoint of norm at most \(2.51^2 L/2<1\).
The map takes the set into itself, hence has a unique fixed point \(D(q)\).
It depends continuously on \(q\) and is differentiable in the interior by the implicit function theorem.

At any coupled root write \(m=m_C(X)\).
To prove pointwise nonnegativity keep this random number fixed and at any stationary positive kernel \(E\) of trace at most one use the unique field \(x_E(m)\) giving this same mean.
The endpoints ensure existence.
The map
\[
 E\longmapsto \mathbb E\{G_E(x_E(m))-m^2P\}
\]
takes that set into itself by the covariance identity. Its derivative along segments is \(b^2/2\) times the expectation of
\[
 \operatorname{Cov}(\overline Y,\overline Y)
 -\frac{\operatorname{Cov}(\overline Y,M)\otimes
         \operatorname{Cov}(\overline Y,M)}{\operatorname{Var} M}.
\]
This follows by scalar implicit differentiation.
The bracket is positive and dominated by the uncorrected covariance.
Lemma~\ref{lem:5} at \(q=0\) bounds it uniformly, justifying integration.
Thus this is another contraction.
Starting at zero it preserves pointwise nonnegativity by positive association at the adjusted field.
Its fixed point is \(C\), proving the claim.
This avoids truncating a kernel pointwise in a bound requiring a positive operator.

Put \(Q(D,q)=\mathbb E m_{D-qP}(X)^2\).
At fixed \(D\), differentiation includes both the change of field variance and the shift \(-qP\).
With \(m=m_C(X),\ \chi=\chi_C(X)\) the exact identities are
\[
 \partial_q\mathcal G=-b^2\mathbb E[m\,\operatorname{Cov}(Y,M)]
       =-\nabla_D Q,\qquad
 \partial_q Q=b^2\mathbb E[\chi^2-2m^2\chi].
\]
Indeed \(\partial_x^2 G=\operatorname{Cov}(Y,M^2)-2m\operatorname{Cov}(Y,M)\).
The corresponding formula for \(m''\) gives the second identity.
Therefore
\[
 \frac{d}{dq}Q(D(q),q)=\partial_q Q-
 (\nabla_D Q,(I-\partial_D\mathcal G)^{-1}\nabla_D Q)
 \le b^2\mathbb E[\chi^2+m m''] .
\]
For the last inequality \(m\operatorname{Cov}(M,M^2)\ge0\), since given \(|M|\) the mean is \(|M|\tanh(X|M|)\) by sign symmetry of the untilted law.
The right side is precisely the derivative of \(\mathbb E m_C(X)^2\) with \(C\) held fixed.

At a root, the Griffiths--Hurst--Sherman concavity theorem gives \(m_C(x)\ge x\chi_C(x)\) for \(x>0\).
Apply the finite ferromagnetic theorem on the grids of Section~\ref{sec:1} and pass to the limit.
Oddness and Gaussian differentiation now give, at this root,
\[
 q-q\,\frac{d}{dq}Q(D(q),q)
 \ge\mathbb E[m(m-X\chi)]+h\mathbb E[m\chi]>0 .
\]
The final strict sign follows from \(h>0\) by pairing opposite fields.
Every root crosses strictly downwards, and the endpoint signs are opposite.
This proves uniqueness for \(b\le2.51\) and, by Theorem~\ref{thm:main}, the glass conclusion when \(A>1\).
In particular the dependence of the diagonal kernel on \(q\) has a definite sign in the derivative after eliminating \(D\).

\subsection{Interpolation identities}\label{sec:5.2}

Fix a solution and write \(\kappa=b^2/4,\ K_0=\kappa(\|D_*\|^2-q^2)\).
In the one-copy exponent scale the random interaction by \(\sqrt t\), add independent site fields \(b\sqrt{1-t}\,z_i M_i\) with \(z_i\sim N(0,q)\), and add \((1-t)b^2(C,Y_i)/2\) at each site.
Keep \(h\) fixed.
If the interpolated pressure is \(p(t)\),
\[
 p'(t)=-K_0+\kappa\,\mathbb E\langle\|D-D_*\|^2-\|R_{12}-qP\|^2\rangle_t . \tag{14}\label{eq:14}
\]
Indeed the interaction covariance on two paths is \(Nb^2\|R\|^2/2-b^2/2\), the field covariance is \(Nb^2 q(P,R)\), and completing squares gives \eqref{eq:14}.
The omitted diagonal constants cancel.
These formulas integrate to the endpoints by continuity.

For two systems sharing the same interaction use a pair of fields at each site with variance \(q\) and covariance \(p\in[-q,q]\). Define
\[
 S_p=\|D^1-D_*\|^2+\|D^2-D_*\|^2+2\|R_{12}-pP\|^2.
\]
Under any fixed restriction on the pair, or an additional deterministic tilt, its joint pressure (divided by \(N\)) has derivative at most
\[
 -2K_0+\kappa\,\mathbb E\langle S_p\rangle_t \tag{15}\label{eq:15}
\]
plus the explicit derivative of the tilt divided by \(N\).
Indeed the subtracted terms are the four cross squares between two independent pairs, with centers \(qP\) on matching indices and \(pP\) on different indices.
The one-copy version of \eqref{eq:15} retains just the diagonal square.
The use of distinct centers for the pair will matter at the end of Section~\ref{sec:8}.

\section{Uniqueness at small transverse field}\label{sec:6}

Assume \eqref{eq:4} until Section~\ref{sec:6.1}.
At any \(q\in[0,1]\), work on the closed convex set \(D\ge0,\ \operatorname{Tr}D\le1\), with \(C=D-qP\).
The probability under \(\nu_{C,x}\) of a nonconstant path is at most \(\rho\), uniformly in \(x\).
Indeed \((C,Y)\in[-1,1]\) and pairing the signs bounds the field factor of each pair by \(2\cosh x\).
Conditional on constant paths the mean is \(\tanh x\).
This comparison concerns the one-site integral only.
The rest of the proof keeps every positive-jump term.

For a unit direction in \(C\), differentiate expectations by a covariance with \((b^2/2)(Y,\cdot)\).
Subtraction of \(P\) inside this covariance gives the bounds
\[
 \|\partial_C G\|\le2B^2\rho,\quad
 |\partial_C m|\le 2B^2\rho,\quad
 |\partial_C\chi|\le8B^2\rho . \tag{16}\label{eq:16}
\]
For the last bound use the covariance with \((M-m)^2\).
Also \(\|\partial_x G\|\le2,\ \|\partial_x^2 G\|\le 8\), directly by differentiation.
The map \(D\mapsto\mathbb E G_{D-qP}(X)\) is a contraction.
Its fixed point \(D(q,h)\) is translation invariant by uniqueness.
By Gaussian differentiation \(\partial_q\mathbb E f(X)=(b^2/2)\mathbb E f''(X)\) for fixed smooth \(f\) here.
Implicit differentiation of the contraction gives
\[
 \|\partial_q C\|\le10B^2,\qquad \|\partial_h C\|\le4 . \tag{17}\label{eq:17}
\]
The map extends smoothly in the kernel on an open neighborhood, or the same bounds follow by taking differences in the fixed equation.
Derivatives at \(q=0\) are one-sided.

Write \(F(q,h)=\mathbb E m_C(X)^2\) with this \(C=C(q,h)\).
The fixed-mean argument of Section~\ref{sec:5.1} works with \eqref{eq:16} applied at \(q=0\) on the positive trace ball, hence every root in this class has a nonnegative kernel.
The derivative calculation of Section~\ref{sec:5.1} gives uniqueness, and \eqref{eq:16} bounds the diagonal covariance for the later pressure estimate.
Thus the glass implication applies to this unique solution.
Condition \eqref{eq:4} implies \eqref{eq:18}, since \(b^2w\le B^2\rho\).
Its last, stronger smallness condition is not needed for the argument.

\subsection{An explicit range above the uniform cutoff}\label{sec:6.1}

We next relax the smallness requirement on the nonconstant paths in \eqref{eq:4}.
\[
                         b^2 w\le .20 . \tag{18}\label{eq:18}
\]
For a candidate \(D_*\) write \(d=(P,D_*)\) for its constant Fourier coefficient.
Under \eqref{eq:18} with \(b^2\ge2\pi\), every member of \(\mathcal F_+\) satisfies \(1-d\le w\).
For every physical limiting diagonal \(D\) we likewise have \(1-(P,D)\le w\), without a hypothesis on the thermal variance.
Indeed the quadratic tilt at a pointwise nonnegative kernel is maximal on the constants.
Sign pairing bounds the nonconstant-to-constant ratio by \(w\), uniformly in field.
Apply this either to \eqref{eq:1} or to \eqref{eq:5a} using the pointwise bound in Lemma~\ref{lem:4}.

At fixed trial \(q\) use the closed stationary positive trace-at-most-one ball with \(1-D_0\le2w,\ D_0=(P,D)\).
For any such \(D\), after division by the constant-path tilt the quadratic log weight at \(D-qP\) is at most
\[
 \frac{b^2}2\{q-D_0+(1-D_0)/2\}(1-M^2)
 \le 1.5 b^2 w,
\]
because each nonzero mode has its opposite partner.
Thus nonconstant probability is at most \(we^{.30}<2w\), preserving the ball.
The derivative norm on stationary directions is at most \(b^2 we^{.30}<1\) by \(\|\overline Y-P\|^2\le 2\mathbf{1}_{\{s\ {\mathrm{nonconstant}}\}}\).
This proves contraction, as well as \eqref{eq:32} on the whole ball.

At a root in this ball \(C=D-qP\) is positive semidefinite by \eqref{eq:1}.
In the fixed-mean comparison use positive stationary \(E\) of trace at most one with nonzero-mode trace at most \(2w\).
The relative quadratic log weight at \(E\) is at most \(b^2w/2\).
Thus the map of Section~\ref{sec:5.1} preserves this set and contracts there, by the same bound on its projected derivative.
Starting at zero proves positivity of the root kernel pointwise.
The downward crossing argument of Section~\ref{sec:5.1} now yields a unique root in the ball, hence uniqueness in \(\mathcal F_+\).
Condition \eqref{eq:27} follows directly from \(b^2(1-d)/2\le .10\).

\section{A pressure lower bound through time averages}\label{sec:7}

Assume \(A\le1\) at a nonnegative solution.
By \eqref{eq:1}, \(d=(P,D_*)=\mathbb E\nu_{C,X}M^2\). Put \(D_\perp=D_*-dP\).
Translation invariance gives \(D_\perp e=0\), \(\|D_\perp\|\le1\).
In particular \(q<d<1\), because the conditional variance is positive and \(a>0\).

\subsection{Outline of the lower comparison}\label{sec:7.1}

The scalar spin \(M\) retains the field but loses all nonconstant Fourier modes.
We first constrain its empirical second moment to be near \(d\), allowing both the order parameter and the endpoint multiplier to vary.
To restore the discarded interaction we condition on the scalar spins.
Under \eqref{eq:27} we can choose \(\|D_\perp\|_{\mathrm{op}}<\lambda<b^{-2}\), so the Gaussian integrals controlling the moments in \eqref{eq:29}--\eqref{eq:30} are finite at each fixed projection rank.
The matrix driving the discarded modes also drives the scalar model.
This dependence accounts for the ratio of partition functions in \eqref{eq:31}.

\subsection{A scalar fixed-self-overlap lower bound}\label{sec:7.2}

Put \(\kappa=b^2/4\) as before.
The comparison pressure \(f_N(0)\) is ordinary scalar SK on \(u=M\in[-1,1]\) with finite base measure \(\lambda_0\), the pushforward of
\[
 \exp\{h M+(b^2/2)(D_\perp,Y)\}\,\mu_a(ds).
\]
We use the scalar case of Panchenko's constrained bound~\cite[Theorem~2]{PV}, given as (36) in \href{https://arxiv.org/abs/1512.04441}{arXiv:1512.04441}.
At our interior point \(d\) of the convex hull of the squared support, its constrained lower bound reads
\[
 \lim_{\epsilon\downarrow0}\liminf_{N\to\infty} f_{N,\epsilon}(0)\ge
 \inf_{\lambda,\alpha}\left[
      F_{\lambda,\alpha}(0,0)-\lambda d
      -\frac{b^2}{2}\int_0^d t\alpha(t)\,dt\right], \tag{19}\label{eq:19}
\]
where \(\lambda\) is real, \(\alpha\) is a cumulative probability function on \([0,d]\), and
\[
 F_t=-\tfrac{b^2}{2}(F_{xx}+\alpha F_x^2),\qquad
 F(d,x)=\log\int e^{xu+\lambda u^2}\lambda_0(du).
\]
Here \(f_{N,\epsilon}(0)\) restricts each scalar configuration to \(|N^{-1}\sum_i M_i^2-d|\le\epsilon\).
The endpoint \(d\) is prescribed and the multiplier in \eqref{eq:19} is free.
Taking the supremum over endpoints before applying the bound would lose the information about this shell.
In scalar notation the covariance function is \(b^2 r^2/2\), the Gaussian step variance is \(b^2\Delta t\), and the penalty uses \(d(t\xi'(t)-\xi(t))=b^2 t\,dt\) as a differential.
Independent Gaussian diagonal terms for this covariance cost \(O(1/N)\) in pressure by interpolation.
A finite measure contributes its log mass.
The support here contains the full interval through the two-jump sector.
These observations check the normalization and hypotheses of the scalar theorem.

We give the minimization argument, including the terminal multiplier. For \(\lambda=0,\ \alpha_*=\mathbf{1}_{[q,d]}\) the value in brackets is
\[
 \mathbb E\log Z_C(X)-\kappa(d^2-q^2). \tag{20}\label{eq:20}
\]
Indeed on \([q,d]\) the solution is the logarithm of a heat convolution of the terminal exponential.
Below \(q\) it is the heat convolution of the value at \(q\).

For an adapted control \(|u_t|\le1\), this PDE at the origin dominates
\[
 \mathbb E\left[F\left(d,bB_d+b^2\int_0^d\alpha(t)u_t\,dt\right)
        -\frac{b^2}2\int_0^d\alpha(t)u_t^2\,dt\right]
\]
with \(B_t\) standard Brownian motion.
This follows by It\^o's formula and completing a square, with equality at the feedback \(u_t=F_x(t,X_t^{\mathrm{ctl}})\) on the corresponding controlled trajectory.
Step cumulative functions suffice in \eqref{eq:19}, with extension by \(L^1\) continuity from this representation.
Use the optimizing control for the candidate in every competitor.
The candidate \(u_t\) is a martingale by the differentiated PDE. The joint terminal log integral is convex in the spatial variable and \(\lambda\), and its expected \(\lambda\)-derivative at the candidate is \(d\) by \eqref{eq:1} and the terminal conditional law described below.
Taking its tangent and using the martingale property, the difference from \eqref{eq:20} is at least
\[
 \frac{b^2}2\int_0^d(\alpha-\alpha_*)(t)\,[\varphi(t)-t]\,dt,\qquad
 \varphi(t)=\mathbb E u_t^2 . \tag{21}\label{eq:21}
\]
Thus the terminal constraint is included in the comparison.

At \(q\), \(\varphi(q)=q\), and \(\varphi'(t)=b^2\mathbb E F_{xx}^2\).
Up to \(q\), \(F_{xx}\) on the trajectory is a martingale, so \(\varphi'(t)\le A\).
For \(t\ge q\) put \(s=b^2(t-q)\) and include \(h\) in the spatial coordinate.
At the start this coordinate is \(X\).
Draw \(U\) from the \(M\)-law at \(X\) in \eqref{eq:1}.
At time \(s\) the coordinate has law
\[
 X_s=X+sU+\sqrt s\,Z',\qquad
 f_s(x)=\int \exp\{xM+(b^2/2)(C,Y)-s M^2/2\}\,\mu_a(d\sigma).
\]
Here \(Z'\) is independent.
Conditional on \(X\), the transition density is the centered variance-\(s\) Gaussian increment density multiplied by \(f_s(X_s)/f_0(X)\), as follows by integrating \(U\) or by the heat transform.
This is the candidate controlled diffusion.
The posterior of \(U\) has the integrand of \(f_s\) as weight at \(X_s\), so the terminal expected second moment is \(d\).
Write \(c_s=(\log f_s)''\).
Then
\[
 \varphi'(t)=b^2 E c_s(X_s)^2,\qquad
 \frac{d}{ds}E c_s(X_s)^2=E[(c'_s)^2-2c_s^3](X_s). \tag{22}\label{eq:22}
\]
Indeed the drift of \(c_s\) along the diffusion is \(-c_s^2\) and its diffusion coefficient is \(c'_s\).
This follows by twice differentiating the logarithmic backward heat equation.
All derivatives in use are bounded by bounded-spin cumulants.

\subsection{The posterior variance test}\label{sec:7.3}

Write \(k=\chi_C(0),\ v=b^2 q,\ V=kv,\ J(s)=E c_s(X_s)^2,\ R=E\chi_C(X)=d-q\).
For \(A\le1\) we will prove \(b^2 J(s)\le1\) on \(0\le s\le b^2 R\) under any one of the following conditions.
\[
 h^2\le v\quad\text{or}\quad h\ge\sqrt{k}\,v
 \quad\text{or}\quad b^2R\le2\quad\text{or}\quad b\le2\sqrt2
 \quad\text{or (18).} \tag{23}\label{eq:23}
\]
Here and below the nonnegative solution gives the Griffiths--Hurst--Sherman (GHS) inequality at time zero.
No GHS inequality is assumed for the posterior after the negative quadratic tilt.

Two elementary comparisons will be useful.
Sign pairing implies \(E_{\nu_{C,x}}M^2\ge k\) since the absolute value is reweighted by \(\cosh(x|M|)\).
Differential comparison with \(m'\ge k-m^2\) gives
\[
 m_C(x)\ge\sqrt k\tanh(\sqrt k\,x)\quad(x\ge0).
\]
Let \(g(m_C(x))=\chi_C(x)\), extended by zero at \(\pm1\).
Then \(g\) is even and decreases on the positive side by GHS. Denote the posterior mean at time \(s\) by \(m_s(x)=(\log f_s)'(x)\).
One has
\[
 c_s(x)\le g(m_s(x))\le k. \tag{24}\label{eq:24}
\]
Indeed increase the coefficient of \(M^2\) from \(-s/2\) to zero varying the field so as to hold the mean fixed.
The derivative of the variance is
\(\operatorname{Var}(M^2)-\operatorname{Cov}(M^2,M)^2/\operatorname{Var}(M)\ge0\).
The two endpoint atoms guarantee the intermediate fields exist.

\paragraph{Decreasing symmetrized field density.}
Symmetrize the initial normal to the even density \(p\) of the equal mixture of \(N(\pm h,v)\).
All tests in \eqref{eq:22} are even under simultaneous sign reversal.
For \(h^2\le v\), \(p\) is decreasing on \(x>0\), since
\[
 p'/p=-x/v+(h/v)\tanh(hx/v).
\]
Set \(H(m)=\int_0^m g(u)\,du\), odd, increasing and concave on \([0,1]\).
Put \(W=m_s(X_s)\), \(W_0=m_C(X)\).
Then \(E(W\mid X)=W_0\) by the observation representation.
Moreover for \(x>0\),
\[
 E[H(W)\mid X=x]\le H(m_C(x)).
\]
Indeed at \(s>0\) the conditional densities at \(y,-y\) for \(y>0\) have ratio \(e^{2xy/s}\).
Cancel their common part in the two odd expectations and put the cancelled mass at zero.
Jensen now applies on \([0,1]\).
The inequality reverses for \(x<0\).

The density of \(X_s\) is \(p_s=f_s\,(\gamma_s*(p/f_0))\), with \(\gamma_s\) the variance-\(s\) heat kernel.
Differentiating the convolution on its second factor yields
\[
 (\log p_s)'(X_s)=W+E[p'(X)/p(X)-W_0\mid X_s].
\]
Integrating by parts, using \eqref{eq:24}, gives
\[
\begin{split}
 J(s)&\le E[c_s(X_s)g(W)]\\
 &= E[-(p'/p)(X)H(W)]-E[(W-W_0)H(W)]\\
 &\le E[-(p'/p)(X)H(W_0)]=J(0).
\end{split}
\]
The second subtracted expectation is a conditional covariance of increasing functions, and the preceding Jensen estimate has the correct sign because \(p\) decreases.
The last identity is integration by parts at \(s=0\).
All boundary terms vanish by the Gaussian tails.
This proves the first case at arbitrary \(b\).

\paragraph{Larger field.}
When \(h\ge\sqrt k\,v\), comparison with the two-point problem gives
\[
 q\ge k E\tanh^2(\sqrt k\,h+\sqrt V Z)
 \ge k E\tanh^2(V+\sqrt V Z)\ge kV/(1+V).
\]
For the middle step use folded-normal ordering.
For the last, predict a uniform sign \(S\) from \(VS+\sqrt V Z\).
The posterior mean is the hyperbolic tangent and its mean square dominates that of the linear projection.
Thus \(b^2 k^2\le 1+V\).
Independently of this case, the Gaussian convolution of the even decreasing \(\chi_C\) is even decreasing on the positive half-line.
Integration from zero gives \(E m_C(X)\ge hR\).
By Gaussian integration by parts,
\[
 (v+h^2)R\le E[Xm_C(X)]\le\sqrt{(v+h^2)q},\qquad
 b^2 R\le b/\sqrt{1+h^2/v}.
\]
Consequently here \(b^2 k R\le1\). Since \(E c_s(X_s)\) is decreasing by its drift, \eqref{eq:24} suffices.

\paragraph{The remaining case.}
If \(h<\sqrt k\,v\), the ratio \(p/f_0\) is decreasing on \(x>0\) by the tanh comparison.
Its Gaussian convolution \(r_s\) is also even and decreasing there by layer integration.
At field \(x\) abbreviate \(m=m_s(x),\ c=c_s(x),\ \gamma=c_s'(x)\).
Bessel's inequality for \(U(U-m)/\sqrt c\) against \(1,(U-m)/\sqrt c\) under the posterior gives
\[
 c+(m+\gamma/c)^2\le1,\qquad
 \gamma^2-2c^3\le (1-m^2-3c)c^2-m(c^2)' .
\]
In the expectation against \(f_s r_s\) integrate the last derivative by parts.
Its contribution is \(E[(c+m^2+m r_s'/r_s)c^2]\), with \(m r_s'\le0\).
Thus
\[
 J'\le J-2E c_s(X_s)^3\le J-2J^2/R . \tag{25}\label{eq:25}
\]
The last step uses Cauchy--Schwarz and the decreasing first moment.
Therefore \(b^2R\le2\) makes \(1/b^2\) a supersolution.
When \(h^2>v\), the preceding bound on \(R\) gives \(b^2R\le b/\sqrt2\), proving \eqref{eq:23} through \(2\sqrt2\).

\paragraph{A comparison valid under \eqref{eq:18} for \(b^2\ge2\pi\).}
The remaining case has \(h<\sqrt{k}\,v\).
For \(0\le s\le b^2R\) the posterior tilt is by \(C-(s/b^2)P\), whose constant Fourier coefficient is nonnegative.
Its other coefficients are bounded by \((1-d)/2\le w/2\).
The nonconstant-to-constant weight ratio is at most
\[
                       \eta=w e^{b^2 w/4}.
\]
Put \(S(x)=\sech^2 x\).
The posterior variance is at least \(S/(1+\eta)\) by conditional variance on the two atoms.
It is at most \(S+2\eta\), since sign pairing gives \(|m_s(x)|\ge |\tanh x|/(1+\eta)\) and the second moment is at most 1.
The density \(f_s r_s\) lies between a common positive multiple of \(\cosh x\, r_s(x)\) and \(1+\eta\) times that multiple.
Since \(r_s\) decreases on the positive half-axis, weighting the integrals of \(\sech^j\), \(j=1,3,5\), gives
\[
 E S\le 2(1+\eta) E S^2,\qquad
 E S^3\ge \frac{3}{4(1+\eta)} E S^2 .
\]
Here all functions are evaluated at \(X_s\).
Use \(\int\sech^3/\int\sech=1/2\) and \(\int\sech^5/\int\sech^3=3/4\) on the line.
Consequently at any point where \(J=1/b^2\),
\[
 \frac{2 E c_s^3}{J}
 \ge \frac{3(1-4b^2\eta^2)}{2(1+\eta)^4(1+8\eta(1+\eta))}>1. \tag{26}\label{eq:26}
\]
Indeed \(J\le(1+8\eta(1+\eta)) E S^2+4\eta^2\).
For the last strict inequality substitute \(\eta\le .20 e^{.05}/(2\pi)\), \(b^2\eta^2\le .04e^{.10}/(2\pi)\).
Thus \(J'<0\) at this level by \eqref{eq:25}.
This excludes an upward crossing even when the initial value is exactly the level.

In all these cases \(\varphi(t)-t\) in \eqref{eq:21} is nonnegative below \(q\) and nonpositive above it.
The comparison proves the lower bound \eqref{eq:20} for the restricted scalar system in the iterated limit of \eqref{eq:19}.

\subsection{Reflection positivity and the size of the nonconstant modes}\label{sec:7.4}

A solution can always be chosen in \(\mathcal F_+\) with \(C\) reflection positive on the circle.
In the existence argument impose the extra closed convex conditions
\[
  \int_{(0,1/2)^2} g(t)g(u) C(t+u)\,dt\,du\ge0
\]
for all real \(g\), with \(C\) in difference coordinates.
The untilted path law with constant field is reflection positive by the bridge argument.
A quadratic tilt by such a kernel preserves this.
The two within-half factors are reflected copies, and the exponential of the cross term is a positive kernel between halves, by expanding in powers of the positive quadratic pairing.
For rigor use finite-rank positive approximations of the half pairing in Hilbert--Schmidt norm.
Their exponents converge uniformly on the spin paths by the norm bound.
Applying reflection positivity to a centered half-linear statistic gives this condition for \(T_C(x)\), hence also for its average.
Schauder applies as before.

For this solution \(D_*=C+qP\) is continuous, stationary and reflection positive, with \(D_*(0)=1\) in difference coordinates.
The classical Bernstein--Widder representation for exponentially convex functions on an interval applied to \(D_*(u+v)\), \(u,v\in(0,1/2)\), expresses it as a positive mixture of real exponentials.
Symmetrize at \(1/2\) using \(D_*(t)=D_*(1-t)\) and normalize at zero by monotone convergence.
Thus for a probability \(\varrho\)
\[
 D_*(t)=\int_{[0,\infty)}\frac{\cosh(\omega(1/2-t))}{\cosh(\omega/2)}
              \,\varrho(d\omega).
\]
For each nonzero Fourier mode the integrand has coefficient \(2\omega\tanh(\omega/2)/(\omega^2+4\pi^2 n^2)<1/(2\pi|n|)\). Consequently
\[
              \|D_\perp\|_{\mathrm{op}}< 1/(2\pi).
\]
For the explicit uniform range we keep the hyperbolic tangent in the first mode.
On the three intervals cut at \(6.58,6.90\), the mode-one coefficient is at most, respectively,
\[
 \frac{\tanh(3.29)}{2\pi},\quad
 \frac{2(6.58)\tanh(3.45)}{6.58^2+4\pi^2},\quad
 \frac{2(6.90)}{6.90^2+4\pi^2}.
\]
Indeed \(2\omega/(\omega^2+4\pi^2)\) decreases past \(2\pi\).
Each bound is strictly below \(1/2.51^2\) by directed arithmetic.
All higher modes are smaller.

Where there is uniqueness this estimate applies to the unique solution.
The next comparison uses the following condition, which can also be checked directly.
\[
                      b^2\|D_\perp\|_{\mathrm{op}}<1 . \tag{27}\label{eq:27}
\]

\subsection{Restoring the interaction with the original disorder}\label{sec:7.5}

We prove, under \eqref{eq:23}, \eqref{eq:27} and \(A\le1\),
\[
                  \liminf_N p_N\ge p_* . \tag{28}\label{eq:28}
\]
For the scalar model of Section~\ref{sec:7.2} disintegrate its one-site measure over \(M\) before pushing it forward.
Let \(\pi_M\) denote the product of these conditional laws of \(y_i=s_i-M_i e\).
Conditional rotation invariance gives zero mean and \(\|y_i\|\le1\).
Write \(B(u)=E_{\pi_u}y\otimes y\).
We first restrict the scalar Gibbs law so that
\[
        \left\|N^{-1}\sum B(M_i)-D_\perp\right\|\le\epsilon_0
\]
for any small fixed \(\epsilon_0>0\).
The lower bound \eqref{eq:20} is retained when intersecting with a sufficiently thin fixed scalar shell.
In fact use the scalar one-copy interpolation of Section~\ref{sec:5.2} on the complement of this new condition inside \(|N^{-1}\sum M_i^2-d|\le\epsilon\).
The diagonal charge is at most \(\kappa\epsilon^2\).
At the decoupled endpoint averaging over the fields gives \(E B(M)=D_\perp\) by \eqref{eq:1}, since conditioning on \(M\) cancels all scalar tilts.
The iid bounded-kernel mean has an exponentially small probability of missing the new condition by the Hilbert-space second moment bound followed by bounded differences.
Jensen for the log of the conditional probability gives a fixed pressure gap for small \(\epsilon\).
The whole scalar shell has liminf at least \eqref{eq:20} by \eqref{eq:19} and monotonicity in \(\epsilon\).
Gaussian Lipschitz concentration on the two parts, or the expected maximum inequality with error \(O(N^{-1/2})\), proves the assertion.
Zero-measure parts may be discarded.
The conditions are fixed subsets independent of the disorder.

Choose \(\epsilon_0\) small so that \(\|D_\perp\|_{\mathrm{op}}+2\epsilon_0<\lambda<1/b^2\).
Decrease it further as needed for any fixed small \(\tau>0\).
For every retained scalar vector, uniformly up to null sets, there is a finite Fourier projection \(P_m\) such that with probability at least \(1/2\) for large \(N\) the event \(\mathcal T_M\) holds, where
\[
\begin{gathered}
 N^{-1}\sum\|(1-P_m)y_i\|^2\le\tau,\qquad
 \|D_y\|_{\mathrm{op}}\le\lambda,\qquad
 \|N^{-1}\sum M_i y_i\|^2\le\tau,\\
 D_y=N^{-1}\sum y_i\otimes y_i .
\end{gathered}
\]
For the first condition take \(m\) so the trace tail of \(D_\perp\) is below \(\tau/16\).
The conditional mean trace is \(1-N^{-1}\sum M_i^2\), within \(\epsilon\) of \(1-d\).
The projected mean trace error is at most \(\sqrt m\,\epsilon_0\) for a rank-\(m\) projection.
Choose \(\epsilon_0,\epsilon\) that small after \(m\), then apply Markov.
The remaining conditions follow by independence with mean-square errors \(O(1/N)\).

The following elementary inequality allows us to use the operator norm in \eqref{eq:27} with coefficient one.
\[
                e^{t-t^2/6}\le 1+t+t^2/3\qquad(t\in\mathbb R).
\]
The derivative of the log of the right side minus the exponent is \(t^3/[9(1+t+t^2/3)]\).
For independent centered real \(T_i\) with \(\sum E T_i^2\le N L\), on a restriction \(\mathcal T\) satisfying \(\sum T_i^2\le NL\), this gives
\[
 E\mathbf{1}_{\mathcal T}\exp\{N^{-1/2}\sum T_i\}
 \le e^{L/6}\prod_i(1+E T_i^2/(3N))\le e^{L/2}.
\]
The restriction is dropped only after subtracting the empirical quadratic term.

For every \(u\in[-1,1]^N\) apply this with \(T_i=u_i(f,P_m y_i)\), \(L=\lambda\|f\|^2\).
Both second-moment bounds follow from the two covariance restrictions.
Integrate \(f\) against an independent centered Gaussian of covariance \(b^2 I_m\).
The omitted Fourier tail costs at most \(N^2\tau\) in the unnormalized squared norm by Cauchy--Schwarz.
Hence
\[
 E_{\pi_M}\mathbf{1}_{\mathcal T_M}\exp\!\left\{\frac{b^2}{2N}
          \left\|\sum_i u_i y_i\right\|^2\right\}
 \le C_m e^{b^2 N\tau/2},\qquad C_j=(1-b^2\lambda)^{-j/2}. \tag{29}\label{eq:29}
\]
For fixed \(y\in\mathcal T_M\) and \(y'\sim\pi_M\), test the projected tensors \(P_m y_i\otimes P_m y_i'\) against an arbitrary matrix \(F\).
The sum of squared tests is at most \(\sum_i\|F^T P_m y_i\|^2\le N\lambda\|F\|^2\) even before expectation, since \(\|y_i'\|\le1\).
The two orthogonal tails cost at most \(2N^2\tau\) on the two restrictions.
Thus
\[
 E_{\pi_M}\mathbf{1}_{\mathcal T_M}(y')\exp\!\left\{\frac{b^2}{2N}
         \left\|\sum_i y_i\otimes y'_i\right\|^2\right\}
 \le C_{m^2} e^{b^2 N\tau}. \tag{30}\label{eq:30}
\]
These bounds hold for every retained scalar configuration.
No assumption of independence between the two random interaction energies has entered.

Let \(Z_{\mathrm{sc}}(g)\) be the restricted scalar partition function, \(G_g\) its Gibbs law.
Under standard Gaussian disorder followed by \(M\sim G_g\), the disorder law conditional on \(M\), denoted \(P_M\), is proportional to
\[
 d\gamma(g)\ \frac{e^{g\cdot L(M)}}{Z_{\mathrm{sc}}(g)},\qquad
 L(M)_{ij}=bM_iM_j/\sqrt N\quad(i<j).
\]
Put \(K(y)_{ij}=b(y_i,y_j)/\sqrt N\) on the same coordinates and
\[
 T_M(g)=E_{\pi_M}\mathbf{1}_{\mathcal T_M}(y)
           \exp\{g\cdot K(y)-\|K(y)\|_2^2/2\}.
\]
For any deterministic shift \(k\), Gaussian translation gives exactly
\[
 E_{P_M}e^{g\cdot k-\|k\|^2/2}
 =e^{k\cdot L(M)}E_{P_M}\frac{Z_{\mathrm{sc}}(g)}{Z_{\mathrm{sc}}(g+k)} . \tag{31}\label{eq:31}
\]
Here \(K(y)\cdot L(u)=b^2\|\sum u_i y_i\|^2/(2N)+O(1)\), with error in \([-b^2/2,0]\) from the missing diagonal.
On \(\mathcal T_M\), \(K(y)\cdot L(M)\le b^2N\tau/2\).
The ratio in \eqref{eq:31} for \(k=K(y)\) is the reciprocal of \(G_g e^{K(y)\cdot L(u)}\).
Integrating over \(y\) restricted to \(\mathcal T_M\) and using Cauchy--Schwarz for a positive variable and its reciprocal gives
\[
 E_{P_M} T_M\ge e^{-b^2/2}(1/2)^2 C_m^{-1} e^{-b^2N\tau/2}
\]
by \eqref{eq:29}.
For \(k=K(y)+K(y')\) the ratio is at most \(e^{b^2}\) by the diagonal lower bound.
The second moment introduces \(e^{K(y)\cdot K(y')}\), bounded by the exponential in \eqref{eq:30}.
Hence \(E_{P_M}T_M^2\le e^{b^2} C_{m^2} e^{2b^2 N\tau}\).

Paley--Zygmund gives probability at least \(\exp[-O(N\tau)-O_{m,\tau}(1)]\) for \(T_M\) to exceed half its mean.
The law \(P_M\) is 1-strongly log-concave, since \(\log Z_{\mathrm{sc}}\) is convex.
Gaussian concentration for such laws (the Bakry--\'Emery log-Sobolev inequality and the Herbst bound) applies to \(\log T_M\), of Lipschitz constant at most \(b\sqrt{N/2}\) by the bound on \(K\).
Comparing this upper tail with the probability just obtained yields, uniformly over almost every admissible \(M\),
\[
 N^{-1} E_{P_M}\log T_M \ge -O(\tau+\sqrt\tau)-o_{N\to\infty}(1)
\]
with \(m,\tau\) fixed for the limit.

Finally restore the original interaction. For every such \(y\),
\[
 \|K(y)\|^2/2-\tfrac{Nb^2}{2}(D_\perp,D_y)
 \ge -N\kappa\|D_\perp\|^2-O(1)
\]
by completing a square, including the omitted diagonal error.
Restrict the full partition function to the scalar shell and \(\mathcal T_M\).
Factoring out \(Z_{\mathrm{sc}}\) and using Jensen for \(\log G_g T_M(g)\) bounds the pressure below by the restricted scalar pressure minus \(\kappa\|D_\perp\|^2\) plus \(N^{-1}E_{M}E_{P_M}\log T_M-O(1/N)\).
Let \(N\to\infty\) and then \(\tau\downarrow0\).
This proves \eqref{eq:28} under the tests \eqref{eq:23} and \eqref{eq:27}.
The comparison accounts for the correlation of the static and time-dependent interactions through \eqref{eq:31}.

\section{Upper bound and concentration at fixed parameters}\label{sec:8}

\subsection{A localized diagonal estimate}\label{sec:8.1}

Suppose \eqref{eq:28} holds.
Let \(\mathcal D\) be a closed convex set of stationary positive semidefinite kernels of trace at most one, containing \(D_*\) and supporting every subsequential limiting physical \(D\) at the triple being studied.
It suffices that, uniformly for \(E\in\mathcal D\), on the stationary subspace
\[
 \left\|\frac{b^2}2\,\mathbb E\,\operatorname{Cov}_{\nu_{E-qP,X}}(\overline Y)\right\|_{\mathrm{op}}
 \le 1-\xi,\qquad \xi>0. \tag{32}\label{eq:32}
\]
Here \(q\) is fixed at the candidate.
For \(b\le2.51\) choose the full stationary set by Lemmas~\ref{lem:4}--\ref{lem:5}.
Under \eqref{eq:4} the same choice works by \eqref{eq:16}, and \eqref{eq:27} holds since \(1-d\le\rho\).
In the additional range under \eqref{eq:18} use Section~\ref{sec:6.1} and its smaller ball.
These observations complete the hypotheses used for claims (a) and (b).

Define for \(b'\) near \(b\), with \(\kappa'=(b')^2/4\),
\[
 U_{b'}(E)=E_Z\log Z^{\,b'}_{E-qP}(h+b'\sqrt q\,Z)
                 -\kappa'(\|E\|^2-q^2)
\]
where the superscript changes the coupling in the tilt.
At \(b\) the stationary gradient at \(D_*\) vanishes by \eqref{eq:1}.
The Hessian along \(\mathcal D\) is bounded above by \(-2\kappa\xi I\) by \eqref{eq:32}.
Uniformly bounded mixed \(b',E\) derivatives on this bounded set follow by bounded spins and the finite Gaussian moments.
Consequently
\[
 U_{b'}(E)\le U_{b'}(D_*)-\kappa\xi\|E-D_*\|^2+
                    O(|b'-b|)\|E-D_*\| . \tag{33}\label{eq:33}
\]

Here is the localization argument, including the use of secants.
For a fixed \(r>0\) choose finitely many centers \(E_j\in\mathcal D\) whose radius-\(r\) balls cover the empirical \(D\) with limiting probability at least \(1-r\).
Tightness and support of all limits suffice.
Indeed the distance to \(\mathcal D\) tends to zero in probability, and one can cover the part of a tight compact set within \(r/4\) of \(\mathcal D\) by finitely many such balls.
On each ball the one-copy interpolation \eqref{eq:14}, with \(b'\), \(D_*=E_j\) and the same \(q\), gives an upper bound \(U_{b'}(E_j)+\kappa' r^2\).
The identity only needs the chosen centers, not the fixed point equation.
The decoupled restricted numerator is bounded by the unrestricted one.
A finite union costs \(o_N(1)\) in normalized expected log beyond the largest bound by concentration for the normalized log partition functions (Gaussian Lipschitz constants \(O(N^{-1/2})\)).
Discard null sets.

At \(b\) the union has expected Gibbs probability bounded below, so its pressure differs from the physical one by \(o_N(1)\).
Otherwise concentration of both logs would make the expected probability tend to zero on a subsequence.
Thus \eqref{eq:33}, followed by \(r\downarrow0\), gives equality in \eqref{eq:28}.
On the part a fixed positive distance from \(D_*\) one can choose \(r\) small enough that \eqref{eq:33} yields a uniform strict gap for every ball meeting that part.
Gaussian concentration excludes it inside the union.
The complement costs at most \(r\) in limiting probability.
Sending \(r\) to zero proves diagonal concentration.

For the derivative at \(b\), take the restricted pressure on the \emph{same} union at \(b'\).
It is convex in \(b'\) and its upper bound by \eqref{eq:33} is \(U_{b'}(D_*)+O((b'-b)^2+r^2)+o_N(1)\).
Its derivative at \(b\) differs from the physical derivative by \(O(\sqrt r)+o_N(1)\) since the absolute normalized random interaction without \(b\) is at most \(\|W\|_{\mathrm{op}}/2\), with bounded second moment.
Apply both secants, taking \(N\to\infty\), then \(r\downarrow0\), then the secant lengths to zero.
There is no support assumption at nearby physical parameters.

By Gaussian integration by parts the derivative of the log integral in \(U_{b'}(D_*)\) at \(b\) is \(b[(C,D_*)+q E\chi_C(X)]\) with \(E\chi_C=d-q\).
The limiting derivative is therefore \(b(\|D_*\|^2-q^2)/2\).
The exact physical derivative is \(b E\langle\|D\|^2-\|R_{12}\|^2\rangle/2\), since the omitted diagonal constants cancel.
Together with \eqref{eq:5} and diagonal concentration this gives
\[
                    E\langle r_{12}^2\rangle\longrightarrow q^2 . \tag{34}\label{eq:34}
\]

\subsection{Exclusion of negative and smaller overlaps}\label{sec:8.2}

For \(p\in[-q,q]\) let \(\Psi(p)\) be the expectation of \(m_C(h+bz_1)m_C(h+bz_2)\) for the two fields of \eqref{eq:15}. Then
\[
 \Psi(q)=q,\qquad \Psi'(p)=b^2\mathbb E[\chi_C(h+bz_1)\chi_C(h+bz_2)]<1
 \quad(-q<p<q).
\]
Gaussian covariance differentiation and Cauchy--Schwarz give the bound \(A\le1\).
Strictness holds because the joint density is positive and \(\chi_C\) is nonconstant, tending to zero at infinity.
By integration \(\Psi(p)>p\) also at the left endpoint, and for every \(p<q\) in this interval.

For a fixed such \(p\) restrict the pair to \(\|D^\alpha-D_*\|\le r\) for both copies and \(\|R_{12}-pP\|\le r\).
The initial pressure of this restriction is at most \(2p(0)-c_p\) for all large \(N\) and small fixed \(r\), with \(c_p>0\) independent of further shrinking \(r\).
Indeed the conditional mean of the scalar overlap at \(t=0\) converges to \(\Psi(p)\), and Hoeffding's inequality applies to the independent bounded site products.
The field law may be degenerate at \(-q\) without affecting this argument.
Inequality \eqref{eq:15} charges at most \(4\kappa r^2\) for the squares, giving a final pressure strictly below \(2p_*\).
Gaussian concentration then gives vanishing expected pair probability.
By diagonal concentration and \eqref{eq:5}, every subsequential scalar limit assigns zero probability to a neighborhood of \(p\).
Applying a countable cover (or compact subintervals) excludes \([-q,q)\).
All surviving magnitudes are at least \(q\).
Equation \eqref{eq:34} forces equality almost surely.
Only \(+q\) remains.
Together with \eqref{eq:5} this proves \eqref{eq:3}, finishing the concentration argument.

\section{Certified positive-field crossings}\label{sec:9}

\subsection{A crossing at small transverse field}\label{sec:9.1}

We locate a crossing by comparing with the two constant paths.
Uniform error bounds transfer the exterior signs to the quantum model.
Inside the remaining field interval we control the derivative along the solution, so two endpoint signs suffice to enclose the unique crossing.

Take \(B=2,\ 0<a\le10^{-5},\ b_-=1.49\le b\le b_+=1.51\).
Here \(\rho<3\cdot10^{-9}\), which suffices for \eqref{eq:4}.
For \(Y_v=h+\sqrt v Z\) write
\[
 F_0(v,h)=1-E\,\sech^2 Y_v,\quad
 U_0(v,h)=E\,\sech^4 Y_v,\quad
 U(q,h)=E\chi_{C(q,h)}(h+b\sqrt q Z)^2 .
\]
At \(v=b^2q\) the uniform errors in \(F,U\) relative to \(F_0,U_0\) are at most \(4\rho,12\rho\), by the mixture estimate in Section~\ref{sec:6}.
The reference \(F_0\) increases and \(U_0\) decreases with \(h\ge0\).
For \(h^2\le v\) the same respective monotonicities hold in \(v\) because the folded Gaussian density \(p_+(x)\) on \(x>0\) is decreasing.
Integrate \(\tfrac12 E f''(Y_v)\) by parts for either even test \(f\).

Set \(v_{\min}=.30 b_-^2\).
The comparison at \(q=.30,\ h=0,\ b=b_-\) shows \(F(.30,h)>.30\) for every \(h>0\), hence the root is larger.
For \(h\le.2\), comparison at \(q=.43,\ b=b_+,\ h=.2\) gives \(q<.43\) and \(b_-^2(U_0(.43 b_+^2,.2)-12\rho)>1\).
For \(h\ge.8\), \(b_+^2(U_0(v_{\min},.8)+12\rho)<1\).
Here first move the reference field to .8 and then vary the variance, since \(.8^2<v_{\min}\).
Thus any crossing lies in \(.2<h<.8\).

On \(.2\le h\le.8,\ .30\le q\le1\), regard \(v\) as the variable \(b^2 q\) at fixed \(b\).
The errors in each of \(F_h,U_h,U_v\) relative to the reference derivatives are at most \(4000\rho\).
Indeed differentiating the normal density in \(h,v\) gives \(L^1\) norms at most \(1/\sqrt v,1/(\sqrt2 v)\).
Multiply by the preceding uniform errors at fixed kernel and use \eqref{eq:16}--\eqref{eq:17} for the derivative through \(C\), with \(\|\partial_v C\|\le40/b_-^2\).
On \(1/2\le x\le1\), \(.666\le v\le2.29\),
\[
 p_+(x)\ge .16,\quad
 \tanh(hx/v)\ge .04,\quad x-h\tanh(hx/v)\ge .019 .
\]
Use \(p_+(x)\ge 2e^{-.82/v}/\sqrt{2\pi v}\) and the endpoint minima of this last expression.
The difference of the densities at \(x,-x\) is \(p_+(x)\tanh(hx/v)\), and \(-p_+'(x)=p_+(x)(x-h\tanh(hx/v))/v\).
Integrate only on this half-unit interval, with \(\tanh x>.45,\ \sech^2x>.4\), to bound \(F_{0,h},-U_{0,h},-U_{0,v}\) from below.
For the last use the factor \(1/2\) from Gaussian differentiation in \(v\).
The integrands have the same sign outside the interval.
Each bound exceeds \(4000\rho\).
Thus \(F_h>0\) and \(U_h,U_v<0\) on the rectangle.
Since \(1-F_q>0\) at the root, the root increases with \(h\) there and the actual \(A\) strictly decreases.
The two exterior comparisons prove global uniqueness of the crossing in this band.

For the height estimates subdivide \([1.49,1.51]\) into ten closed intervals of width \(.002\) with shared endpoints.
For a subinterval centered at \(b_c\) use the two heights \(.41728543+1.24(b_c-1.5)\pm.008\).
On that interval \([b_l,b_r]\), at each proposed height choose \(l<r\) so that
\(F_0(b_l^2l,h)-4\rho>l\) and \(F_0(b_r^2r,h)+4\rho<r\).
Then \(l<q<r\) throughout that interval.
At the lower height use \(A\ge b_l^2[U_0(b_r^2r,h)-12\rho]\), and at the upper height use \(A\le b_r^2[U_0(b_l^2l,h)+12\rho]\).
The signed margins \(A-1\) and \(1-A\) exceed \(.0007\) on the respective sides.
Repeating the comparison on \(|b-1.5|\le10^{-8}\) at the heights \(.41728443\) and \(.41728643\) gives margins exceeding \(3\cdot10^{-7}\).

\paragraph{Gaussian quadrature.}
Integrate the unnormalized Gaussian density against \(1\), \(\sech^2\), and \(\sech^4\), and divide the last two integrals by the first.
For \(.66\le v\le2.3,\ 0\le h\le1\), the functions are analytic in the closed strip \(|\operatorname{Im}x|\le1/2\).
On either boundary the Gaussian has absolute integral at most 6 and the hyperbolic factors have modulus at most 4.
Fourier contour shifting and Poisson summation bound the infinite trapezoid error at mesh \(1/16\) by \(48/(e^{16\pi}-1)\).
Omitting nodes beyond \([-20,20]\) costs at most \(2(2.3/19)e^{-19^2/4.6}\) by monotone tail integration.
The sum is below \(10^{-17}\) per integral.
All arithmetic on bounds is directed in decimal, with an extra outward step for correctly rounded exponential evaluations.
These error bounds apply directly to the limiting one-site equations.

\subsection{Resolving the change with transverse field}\label{sec:9.2}

The second calculation resolves a shift of the critical height by including the two-jump sector and bounding everything omitted.
Still use the full band \(1.49\le b\le1.51\), but now let \(0<a\le.02001\).
Set \(R=.00021\) and \(w=\cosh a-1\).
For every trial \(q\in[0,1]\),
\[
 \|D(q)-P\|\le\sqrt2 R,\qquad
 \nu_{C(q),x}\{\text{nonconstant}\}\le R. \tag{35}\label{eq:35}
\]
Indeed on this ball divide the quadratic tilt by its constant-path value. Its exponent becomes
\[
 K(M^2-1)+(b^2/2)(D(q)-P,Y-P),\qquad K=b^2(1-q)/2.
\]
The last term is bounded in absolute value by \(b_+^2 R\).
Sign pairing then bounds the ratio of nonconstant to constant mass by \(w\exp(b_+^2R)<R\).
The ball is invariant under the fixed-\(q\) iteration, which converges by Section~\ref{sec:5.1} (here \(b_+^2/4<1\)).

For the global uniqueness test of Section~\ref{sec:9.1} replace \(\rho\) by \(R\) in the value errors.
For the derivatives one can use the sharper common error \(21R\).
To see this, \eqref{eq:16} gives \(\|\partial_C G\|\le2 b^2 R<5R\).
The \(C\)-derivatives of \(m^2,\chi^2\) are at most \(13R\) using \(\|Y-P\|\le\sqrt2\) and \(|(M-m)^2-\chi|\le4\).
The normal density derivatives in \(h,v\) have \(L^1\) norms at most \(1.23,1.10\).
In differentiating the fixed-\(q\) equation for \(D\) subtract \(P\) inside the Gaussian average of \(G\).
The resulting derivative bounds for \(D\) are at most \((1.23\sqrt2+2)R/(1-5R)<4R\) in either variable, including the explicit shift \(-vP/b^2\) for the variance derivative.
Thus \(\|C_h\|\le4R,\ \|C_v\|<.46\), proving the stated error.
For \(F_{0,h},-U_{0,h},-U_{0,v}\) take lower sums on 300 intervals of width \(.01\) in \([0,3]\).
Bound the density from below using the upper \(x\) endpoint and the smaller of the two values of the lower bound at the endpoint variances.
For \(x-h\tanh(hx/v)\) use the lower \(x\) endpoint since \(x-.8\tanh(.8x/.666)\) is increasing.
Each sum exceeds \(21R\).
Together with the two exterior comparisons this proves uniqueness on the wider band.

For the narrower box about \(a=.02,\ b=1.5\) let \(\varepsilon=a^2/2,\ t=\tanh x,\ S=\sech^2 x\). With \(u\in[0,1]\) define
\[
 L=e^{K(u^2-1)}\cosh(ux)/\cosh x,\qquad
 B=e^{K(u^2-1)}u\sinh(ux)/\cosh x-tL .
\]
The two-jump sector has relative mass \(\varepsilon\) before tilting and \(M\) uniform on \([-1,1]\).
Integrating in \(u\) with uniform measure and \(x\sim N(h,v)\) gives the linear coefficients
\[
 F_1=E[2t B],\qquad U_1=E[2S((u^2-1)L-2t B)] .
\]
In particular these coefficients depend on \(v,h,K\), without the unknown kernel.
Put \(E_+=e^{b_+^2 R}\).
The absolute remainder of either the first or second raw moment at fixed \(x\) after its constant and linear terms is at most
\[
 r=2[(E_+-1)\varepsilon+E_+(w-\varepsilon)+R\varepsilon] .
\]
Indeed, subtract the constant-sector mean in the numerator of the difference of normalized expectations.
The two-jump tilt error costs the first term, all sectors with at least four jumps cost the second, and replacing the ratio denominator by one in the linear term costs the last.
Each centered observable is bounded by 2.
For a uniform upper bound take \(a=.02001\) in all three terms, since \(w-\varepsilon\) has a nonnegative power series.
Thus
\[
 |F-F_0-\varepsilon F_1|\le 2r+4R^2,\qquad
 |U-U_0-\varepsilon U_1|\le6r+8R^2+36R^2.
\]
The last square uses \(|\chi-S|\le6R\).

The coefficients are enclosed at \(h_0=.41728543,\ q_0=.41445977,\ b_0=1.5\), with \(v_0,K_0\) formed from them (here \(K_0\) denotes the scalar tilt in this subsection).
They lie in \((-.191,-.190)\) and \((-.252,-.251)\), respectively.
For every point of a test box their changes are at most 2 and 4, respectively, times
\[
 1.24|h-h_0|+1.10|v-v_0|+|K-K_0|.
\]
Indeed \(|B|\le L\le1\) and \((u^2-1)L-2tB\) lies between \(-L\) and \(2L\) on the real axis.
The \(K\) derivative adds a factor \(u^2-1\).
The Gaussian \(L^1\) estimates apply on the segment.

For the coefficient integrals the same trapezoid method applies in \(x\).
On the strip \(|\tanh x|\le1\), the hyperbolic ratios in \(L,B\) have modulus at most 2, and the factors multiplying the Gaussian are bounded by 40.
The resulting error per unnormalized integral is below \(10^{-15}\), including the omitted tails.
In \(u\) use composite Simpson on 128 subintervals.
At \(|x|\le20,\ 0\le K\le1\), the first four derivatives of the exponential factors with the hyperbolic ratios are bounded by
\(22,\ 22^2+2,\ 22^3+6\cdot22,\ 22^4+12\cdot22^2+12\).
This follows by differentiating \(e^{K(u^2-1)\pm ux}\) before combining the signs and dividing by \(\cosh x\).
The product rule bounds the fourth derivatives of the full coefficients by \(10^7\) on the retained grid.
Thus the Simpson error is below \(10^7/(180\cdot128^4)<.00021\).
After normalization an error allowance of \(.000211\) covers both quadratures.
At each proposed endpoint height we bracket \(q\) as in Section~\ref{sec:9.1} and propagate the linear coefficients and uniform remainders over the whole bracket.
Both signed AT margins exceed \(10^{-6}\).

\subsection{A crossing near coupling 2.5}\label{sec:9.3}

The next example gives a crossing at coupling above \(b=2\). For the whole box \(0<a\le .01,\ 2.4999\le b\le2.5001\), set \(R=.000051\).
As in \eqref{eq:35} the ball is invariant since \(w e^{b_+^2 R}<R\).
Its fixed point is the stationary one of Section~\ref{sec:5.1}.
Conditional on the nonconstant sector the mean has the same sign and no larger magnitude than \(\tanh x\) by sign pairing.
Thus \(|m-\tanh x|\le R\), \(|m^2-\tanh^2 x|\le2R\), and \(|\chi-S|\le2R\) since the drop in the second moment is at most \(R\) and both changes are drops.
Use errors \(2R,4R\) for \(F,U\).

With \(v_l=.74b_-^2,\ v_r=b_+^2\), the four endpoint bounds are
\[
 F_0(.8 b_+^2,1.88)+2R<.8,\quad
 b_-^2[U_0(.8 b_+^2,1.88)-4R]>1,
\]
\[
 F_0(v_l,1.88)-2R>.74,\quad b_+^2[U_0(v_l,2.10)+4R]<1 .
\]
For the first test at \(q=.8\) one has \(h^2\le v\) at \(h=1.88\).
It follows that \(q<.8\) for \(h\le1.88\).
To use the second test at the actual \(q\) one also needs a \emph{lower} bound on \(q\) for the folded-variance ordering.
The lower bound \(F_0(.60 b_-^2,0)-2R>.60\) gives \(v>.60 b_-^2>1.88^2\) at every root, so the ordering applies.
This proves glassiness at \(h\le1.88\).
The last two comparisons give \(q>.74\) for \(h\ge1.88\) and RS at \(h\ge2.10\) by first moving the field to \(2.10\) and using \(2.10^2<v_l\).

On \([1.88,2.10]\times[v_l,v_r]\) the \(L^1\) norms of the Gaussian density derivatives are at most \(.47,.154\).
The kernel slopes of \(G,m^2,\chi^2\) have bounds \(13R,36R,36R\) by the covariance estimates in Section~\ref{sec:9.2}.
Thus \(\|D_h\|,\|D_v\|\le3R\), and \(\|C_v\|\le.161\).
The resulting errors on the two \(h\) derivatives of \(F,U\) are at most \(2R\), and those on the \(v\) derivatives at most \(7R\).
Since a constant may be subtracted before differentiating the Gaussian density, \(|F_{0,h}|\le .235,\ |F_{0,v}|\le .077\).
Thus \(|F_q|<.49\), \(|q'(h)|<.47\).

As in Section~\ref{sec:9.1} integrate on \(1/2\le x\le1\), where the folded density exceeds .17, \(\tanh(hx/v)>.14,\ \tanh x>.45,\ S(x)>.40\).
With \(c=.5\cdot .45\cdot .17\cdot .14\), this gives \(F_{0,h}\ge2(.40)c>2R\) and
\[
 -U_{0,h}\ge4(.40)^2c>2R+b_+^2(7R)(.47).
\]
Since \(U_{0,v}\le0\) and \(q'>0\), \(A\) decreases strictly along the roots.
The comparison of Section~\ref{sec:9.1} places \(q\) in \([.7623,.7631]\) at \(h=1.982\) and in \([.7631,.7638]\) at \(h=1.991\).
Here the Gaussian quadrature uses \(|x|\le30,\ 3.7\le v\le6.26\).
The sum of the strip and tail bounds is at most \(56/(e^{16\pi}-1)+(12.52/27)e^{-27^2/12.52}<10^{-17}\).
The resulting uniform signed AT margins exceed .00030 and .00048 respectively.
Hence
\[
                      1.982<h_{\mathrm{AT}}(a,b)<1.991.
\]

\section{A large-coupling comparison uniform in the field}\label{sec:10}

We prove claims (d)--(e).
Throughout let \(a\) vary in a bounded interval \(0<a\le A_0<\infty\).
All \(o(1)\)'s in this section are uniform for the indicated ranges after taking the thermodynamic limit.
We separate the range
\[
                h\le 3b\sqrt{\log b} \tag{36}\label{eq:36}
\]
from larger fields, which are covered by Section~\ref{sec:11}.
Write \(w=\cosh a-1\) as in \eqref{eq:4}.
In \eqref{eq:36} we will impose the two bounds
\[
                  \Lambda\le .995,\qquad \Lambda w\le .34 . \tag{37}\label{eq:37}
\]
For \(a>.8\) replace .34 by .20 throughout this sufficient test.
The first margin is used for the scalar comparison, the second for the diagonal and time-dependent estimates.
We prove uniqueness in \(\mathcal F_+\) and the two-sided test under these restrictions for sufficiently large \(b\).

\subsection{Static field estimates and the glass test}\label{sec:10.1}

For every solution in \(\mathcal F_+\), the Griffiths inequalities on the finite time grids give the free-path comparison
\[
 m_C(x)\ge m_{\mathrm{f}}(x)=\frac{x}{\sqrt{a^2+x^2}}\tanh\sqrt{a^2+x^2}
 \quad(x\ge0),\qquad k=\chi_C(0)\ge k_a=\tanh(a)/a .
\]
The formula follows from the two-dimensional trace.
In particular \(1-m_C^2,\chi_C\) are bounded by \(K/(1+x^2)\) for a uniform finite \(K\).
Folded Gaussian ordering gives \(q\ge E m_{\mathrm{f}}(b\sqrt q Z)^2\).
For \(v=b^2 q\) in any fixed bounded interval \((0,V]\) this last expectation divided by \(v\) is bounded below by a positive constant, including the limit \(k_a^2\) at zero.
Thus \(v\to\infty\), then \(q\to1\).
Integrating the envelope against the Gaussian density gives \(1-q=O(1/b)\), uniformly even without \eqref{eq:36}.

In \eqref{eq:36} the density of \(N(h,b^2 q)\), multiplied by \(b^2\), is \(\Lambda(1+o(1))\) on \(|x|\le b/(\log b)^2\).
This follows by expanding the Gaussian exponent and using \((1-q)\log b=o(1)\).
We will also use this fact with a variance parameter \(r\) satisfying \(1-r=O(1/b)\).
If \(\Lambda\) is bounded, then \(h^2/b^2\ge2\log b-O(1)\) and any varying function \(|f(x)|\le K/(1+x^2)\) satisfies
\[
 b^2 E f(h+b\sqrt r Z)=\Lambda\int_{\mathbb R} f(x)\,dx+o(1). \tag{38}\label{eq:38}
\]
Indeed on the intervening region from \(b/(\log b)^2\) to \(h/2\) in absolute value the cost is \(O((\log b)^4 e^{-h^2/(8b^2)})=o(1)\).
Beyond \(h/2\) use \(O(b^2/h^2)\).
In particular
\[
 b^2(1-q)=O(1),\quad b^2(1-q)\ge 2\Lambda-o(1),\qquad
 b^2R=2\Lambda+o(1)
\]
because \(\int\chi_C=2\) and \(1-m_C^2\ge\chi_C\).

The tanh comparison in Section~\ref{sec:7.3} implies
\[
             \int_{\mathbb R}\chi_C^2\,dx\ge \tfrac43 k_a^{3/2}.
\]
Indeed \(g_0(x)=\sqrt{k_a}\tanh(\sqrt{k_a}x)\le m_C(x)\) on the positive half-line.
Integrate \((m_C'-g_0')g_0'\) by parts there, using \(g_0''\le0\), then expand the square.
The envelope makes the discarded tails of the squared susceptibility uniformly small.
Using only the central interval of the Gaussian estimate, even for unbounded \(\Lambda\), yields
\[
           A\ge \Lambda\big(\tfrac43 k_a^{3/2}-o(1)\big). \tag{39}\label{eq:39}
\]
The unrestricted implication in Theorem~\ref{thm:main} now gives the stated glass bound.
Also \(A\le b^2R\) gives the RS test value strictly below one if \(\Lambda\le.49\) for large \(b\).

\subsection{Localization of the original physical overlap}\label{sec:10.2}

The following estimate concerns the original system without assuming overlap concentration.
It is needed because a decoupled estimate near \(D_*\) alone would allow a competing physical shell.
For bounded \(\Lambda\) in \eqref{eq:36} let
\[
 F_i=h+b(W\mathbf{1})_i,\quad \sigma_i=\operatorname{sign} F_i,\quad
 P_b=1/(b\sqrt{\log b}),\quad T=b/\sqrt{\log b},\quad t_b=b^{3/4}.
\]
We show that in every thermodynamic subsequential limit
\[
             N^{-1}\sum_i(1-\sigma_i M_i)\le o(P_b)
             \quad\text{almost surely}, \tag{40}\label{eq:40}
\]
where the left side denotes its limiting variable.
In this section a support bound of order \(o(P_b)\) means a deterministic bound \(\delta_b P_b\) with \(\delta_b\downarrow0\), uniformly in the specified parameters.

Here are details. With probability tending to one, simultaneously for all nonempty subsets \(S\) with \(|S|/N=\gamma\),
\[
             \|W_{SS}\|_{\mathrm{op}}\le K_1\sqrt{\gamma\log(e/\gamma)}
\]
for an absolute \(K_1\).
Use a \(1/4\)-net of size at most \(9^{|S|}\), a factor two in recovering the norm, the fixed-direction tail \(2e^{-Nu^2/4}\) and \(\binom N{|S|}\le(e/\gamma)^{|S|}\).
For example \(K_1=16\) makes the sum of the failure bounds tend to zero.
The empirical distribution of \(F_i\) converges in probability at all fixed thresholds to \(N(h,b^2)\) as \(N\to\infty\).
This follows from the pairwise Gaussian covariance \(b^2/N\).
Thus on events of probability tending to one the fractions satisfying
\[
 F_i\le T,\qquad F_i\le h/2,\qquad |F_i|\le 8t_b
\]
are bounded respectively by \(K_2P_b,\ o((\log b)^{-3}),\ O(t_b/b^2)\).
The first uses the Gaussian tail prefactor \(O(1/\sqrt{\log b})\), \(hT/b^2\le3\), and bounded \(\Lambda\).
The last uses the density at zero and \(ht_b/b^2=o(1)\).
One can take twice the positive Gaussian probabilities in applying the empirical convergence.

For a sign configuration \(s\) at a single time set
\[
 L=N^{-1}\sum(1-s_i),\quad J=N^{-1}\sum(1-\sigma_i s_i),\quad
 B=N^{-1}\sum |F_i|(1-\sigma_i s_i).
\]
Expanding the random interaction about \(\mathbf{1}\), the configuration-dependent energy per site relative to the constant paths \(\sigma\) is exactly
\[
 -B+Q(s)-Q(\sigma),\qquad Q(s)=\frac b{2N}(s-\mathbf{1})^T W(s-\mathbf{1}).
\]
For \(L\le4K_2P_b\), \(|Q(s)|\le K_1 b L\sqrt{(L/2)\log(2e/L)}=o(t_bP_b)\), including \(Q(\sigma)\), with the zero value at \(L=0\).
If \(4K_2P_b<L\le(\log b)^{-3}\), then \(B\ge T(L-2K_2P_b)\ge TL/2\), while the same bound on \(|Q|\) is \(o(TL)\).
For \(L>(\log b)^{-3}\) use \(B\ge hL/4\) for large \(b\) and \(|Q|\le K_1 b L\).
Therefore
\[
 -B+Q(s)-Q(\sigma)+t_b J\le -B/2+o(t_b P_b).
\]
In fact \(Q(s)\le B/4+o(t_bP_b)\), and \(t_b J\le B/8+O(t_b^2/b^2)\) by the last exceptional fraction, with \(t_b^2/b^2=o(t_bP_b)\).

Integrate this bound over time, lower bound the partition function by the one path configuration \(\sigma\), and use the independent traces at fields \(|F_i|/2\) in the numerator.
The logarithm per site of the Gibbs moment of \(\exp\{t_b\sum(1-\sigma_i M_i)\}\) is bounded by \(o(t_bP_b)\) plus the empirical mean of
\[
       \log(2\cosh\sqrt{a^2+u^2})-u,\qquad u=|F_i|/2.
\]
On \(u\ge4t_b\) this is \(O(1/t_b+e^{-8t_b})\), and the remaining fraction is \(O(t_b/b^2)\) with bounded cost.
Both are \(o(t_bP_b)\).
Exponential Markov at fixed sufficiently large \(b\), then \(N\to\infty\), proves \eqref{eq:40}.

It follows that \(r_{12}\ge1-o(P_b)\) almost surely in any limit since \(1-M_i^1M_i^2\le(1-\sigma_i M_i^1)+(1-\sigma_i M_i^2)\).
By Lemma~\ref{lem:4} and equivalence under insertion, for almost every cavity environment
\[
 (v,w)\ge1-o(P_b)\quad\text{for }\eta^{\otimes2}\text{-almost every pair},
 \qquad 1\ge r=\|v\|^2\ge1-o(P_b). \tag{41}\label{eq:41}
\]
The norm bound follows from Cauchy--Schwarz and \(\|w\|\le1\).

\subsection{A diagonal bound after the one-site insertion}\label{sec:10.3}

For \eqref{eq:36} and bounded \(\Lambda\) we claim that the \emph{physical} limiting kernels satisfy
\[
                      b^2(1-(P,D))\le 4w\Lambda+o(1). \tag{42}\label{eq:42}
\]
The coefficient here comes from a relative integral, so a bound on the size of the Gaussian exponent by itself would not suffice.

Fix \(\eta\) and one of its typical labels \((D,v)\), and condition the insertion on \(X=h+b z(v)=x\).
For any other label \((E,w')\) the field is
\[
      \alpha x+(1-\alpha)h+b z_\perp(w'),\qquad
      \alpha=(v,w')/r=1+o(P_b)
\]
with a common centered orthogonal Gaussian family.
Write \(J_v(x)=E_\perp[1/\Delta_0\mid X=x]\).
Logarithms of all one-site integrals are 1-Lipschitz in field.
Consequently
\[
 J_v(y)\ge e^{-(1+o(P_b))|y-x|}J_v(x),
 \qquad
 J_v(-x)\le e^{o(1)}J_v(x). \tag{43}\label{eq:43}
\]
For the second bound reflect the orthogonal Gaussian family and use evenness of each integral.
The mismatch in the reflected field is at most \(2|1-\alpha|h=o(1)\) by \eqref{eq:36}, \eqref{eq:41}.
These comparisons hold by integration of positive quantities, with the same uniform error for almost every label, including when \(\eta\) has no atoms.

Write \(K_D=\exp\{b^2(D-rP,P)/2\}\) and denote the \(N(h,b^2r)\) density by \(n_r\).
The label's averaged insertion weight is \(Z_v=\int n_r(x)J_v(x)Z_{D-rP}(x)\,dx\).
For \(0\le x\le h/2\), integrate only \(y\in[h/2,2h]\) in \(Z_v\).
The constant plus path gives \(Z_{D-rP}(y)\ge K_D e^y\), the Gaussian interval has probability \(1-o(1)\), and \eqref{eq:43} implies
\[
              K_D e^{|x|} J_v(x)\le(1+o(1)) Z_v
                       \qquad (|x|\le h/2).
\]
This is the step where controlling both signs in \eqref{eq:43} matters.

By Lemma~\ref{lem:4} the kernel \(D-rP\) is pointwise nonnegative, so the quadratic tilt of any path is bounded above by its constant-path value.
If \(\zeta_a\) denotes the law of \(|M|\) in the normalized nonconstant sector of \(\mu_a\), define
\[
 B_a(x)=2w\int(1-u^2)\cosh(xu)e^{-|x|}\,\zeta_a(du).
\]
The preceding ratio bound shows that the label-normalized insertion expectation of \(1-M^2\) over \(|x|\le h/2\) is at most \((1+o(1))\int n_r B_a\).
At any fixed \(x\) the conditional expectation itself is at most \(B_a(x)\) by one constant path.
We have
\[
        \int_{\mathbb R} B_a(x)\,dx=4w,\qquad
        B_a(x)\le K_3/(1+x^2).
\]
The first follows by integrating the two exponentials for \(u<1\).
For the second, \(w\,\zeta_a\) has uniformly bounded density since the beta density in the \(2l\)-jump sector is bounded by \(2l\) and the weights are \(a^{2l}/(2l)!\).
Integrate \(2(1-u)e^{-|x|(1-u)}\) on the unit interval.
The contribution outside \(h/2\) after multiplying by \(b^2\) is thus \(o(1)\), even under the normalized insertion.
Equation \eqref{eq:38} proves the bound for the inserted root after averaging its field at the fixed old label.
Multiply by \(Z_v\), integrate against \(\eta\) and the environment, and test with any bounded nonnegative continuous function of \(D\).
Site exchangeability replaces the root statistic by \(1-(P,D)\), proving \eqref{eq:42} as a support bound.
This reasoning does not assert exchangeability conditional on the row coordinate \(v\).

\subsection{Comparing all possible physical kernels with the RS one}\label{sec:10.4}

For every member of \(\mathcal F_+\), \(b^2(1-d)\le4w\Lambda+o(1)\) by the pointwise constant-path comparison with \(B_a\) and \eqref{eq:38}, without any row reweighting.
In particular \eqref{eq:27} holds under \eqref{eq:37}, since the stationary nonzero frequencies occur in equal pairs and
\[
                 b^2\|D_\perp\|_{\mathrm{op}}\le b^2(1-d)/2\le .68+o(1).
\]
Choose \(\mathcal D\) in \eqref{eq:32} by imposing \(b^2(1-E_0)\le4w\Lambda+o(1)\) on the stationary positive trace ball.
Here \(E_0=(E,P)\) and the deterministic vanishing slack is chosen to include both \eqref{eq:42} and all the RS kernels.
Along this set use \(q\) of any nonnegative solution.
For any spin path with \(z=M^2\), the logarithm of its quadratic tilt relative to the constant sector is bounded above by
\[
 \frac{b^2}2\big(q-E_0+(1-E_0)/2\big)(1-z)
      \le (3w\Lambda-\Lambda)_++o(1).
\]
Indeed the largest nonzero Fourier coefficient of \(E\) is at most \((1-E_0)/2\), and \(b^2(1-q)\ge2\Lambda-o(1)\). From \eqref{eq:11},
\(\|\overline Y-P\|^2\le(1+S)(1-z)^2\). Thus the norm on the left of \eqref{eq:32} is bounded by
\[
    2(1+S)\Lambda w\,\exp\{(3w\Lambda-\Lambda)_+\}+o(1).
 \tag{44}\label{eq:44}
\]
This uses \(B_a\) once more, bounding the second power of \(1-z\) by the first.

For \(a\le.8\), \((3w\Lambda-\Lambda)_+\le .02\) by \eqref{eq:37} and \(3(\cosh(.8)-1)-1<.02\).
Thus \eqref{eq:44} is at most \(2(1+S)\cdot .34e^{.02}+o(1)<1\).
For \(a>.8\) we used \(\Lambda w\le .20\), giving \(2(1+S)\cdot .20 e^{.60}+o(1)<1\).
Both bounds have strict slack.

\paragraph{Uniqueness on this range.}
If \((D_1,q_1),(D_2,q_2)\) are nonnegative solutions, join them by a line segment in \((D,q)\).
All bounds for \eqref{eq:44} hold on this segment, including the lower estimate for \(b^2(1-q)\) and \(1-q=O(1/b^2)\) by convexity.
The kernels \(D-qP\) on the segment remain pointwise nonnegative.
At fixed \(D\), the derivative \(\partial_q Q\) is bounded above by the derivative with kernel \(C\) held fixed by the sign-pairing calculation of Section~\ref{sec:5.1}.
This last derivative is \(o(1)\) in absolute value.
Indeed it is \(E[(Z^2-1)(m_C(X)^2-1)]/(2q)\).
Use the envelope from Section~\ref{sec:10.1} and Cauchy--Schwarz.
The mixed derivatives \(\partial_q\mathcal G=-\nabla_D Q\) cancel in the quadratic form of the derivative of
\((D-\mathcal G,q-Q)\).
Integrating along the segment and pairing with its displacement therefore gives a positive lower bound times \(\|D_1-D_2\|^2+(q_1-q_2)^2\), whereas the endpoint difference vanishes.
This proves uniqueness in \(\mathcal F_+\).

Finally \(b^2R=2\Lambda+o(1)<2\) gives \eqref{eq:23}.
Thus if \(A\le1\), Sections~\ref{sec:7}--\ref{sec:8} apply.
The glass implication handles \(A>1\).
For \(0<a\le.8\), \eqref{eq:39} implies that existence of any solution passing the test forces
\(\Lambda\le 3/(4k_{.8}^{3/2})+o(1)<.995\) and \(\Lambda w<.34\), by the verified strict margins.
This proves claim (d) in \eqref{eq:36}, including all critical points.
Claim (e) follows there from \eqref{eq:39} and the bounds just proved.

\subsection{The scalar estimate for bounded transverse fields}\label{sec:10.5}

Even when \eqref{eq:37} fails, an AT-passing solution at bounded \(a\) satisfies \(b^2 J(s)\le1\) on \(0\le s\le b^2 R\) for all sufficiently large \(b\).
This supplementary conclusion only concerns \eqref{eq:21}.
It helps locate the remaining difficulty.

In \eqref{eq:36} it suffices to consider \(\Lambda\ge.49\) by \eqref{eq:38} and \eqref{eq:23}, and \(\Lambda\) is bounded above by \eqref{eq:39}.
Thus \(b^2R\) has a uniform upper bound \(S_0\), and \(h/v=o(1)\).
In the notation of Section~\ref{sec:7.3}, \(|g'|\le2\) in the interior, since \(g'=\chi_C'/\chi_C\) is a third central moment divided by the variance of a variable in \([-1,1]\).
The Jensen estimate for \(H\) at \(x>0\) holds for the transition at any \(h\), and its difference is at most \(\operatorname{Var}(W\mid X=x)\) by Taylor's inequality.
Use oddness for \(x<0\).
The outward part of the score \(p'/p\) on the positive axis is at most \(h/v\).
Keeping the covariance term in the integration by parts gives
\[
 J(s)\le J(0)+(h/v)E\operatorname{Var}(W\mid X)
                  - E\operatorname{Cov}(W,H(W)\mid X).
\]
The variance term without its coefficient is \(\int_0^s J(t)\,dt\le sR\), by the posterior martingale and \(c_t\le1\).

For \(|X|\le1\), the conditional covariance is at least \(c s\) for a uniform \(c>0\).
To verify this take two independent posterior experiments at the same starting field.
Require the two independent Gaussian increments in standard units to fall in \([\sqrt{S_0}+1,\sqrt{S_0}+2]\) and its negative.
The probability is bounded below and the final coordinates are separated by at least \(2\sqrt s\), since \(|U|\le1\).
Both lie in a fixed compact interval.
On this interval and \(0\le s\le S_0\), \(c_s\) has a uniform positive lower bound by comparison of densities with the time-zero, zero-field law, of variance \(k\ge k_{A_0}>0\).
The slope in field of \(W\) is \(c_s\), and that of \(H(W)\) is \(g(W)c_s\ge c_s^2\).
Apply the two-copy identity for covariance, noting the product of differences is nonnegative on every outcome.
Since \(\Pr(|X|\le1)\ge c'/b^2\) by the density estimate, the negative term dominates \((h/v)sR\) for all sufficiently large \(b\), uniformly down to \(s=0\).
Outside \eqref{eq:36}, \(b^2R\le2b^2\ell_0<2\) in Section~\ref{sec:11}.
This proves the supplementary assertion.

\section{A restricted two-replica interpolation at large field}\label{sec:11}

Choose \(0<c<1/2\) and put
\[
 u=ch/2,\quad
 T=E(2ch-h-bZ)_+,\qquad
 \ell_0=u^{-1}\log(2e^{-u}\cosh\sqrt{a^2+u^2})+\frac{4T}{ch},
 \qquad \delta_0=3\ell_0 .
\]
A sufficient condition for \eqref{eq:3} at any pointwise nonnegative solution is
\[
 h\ge12b/c,\qquad b^2\delta_0<1/1000 . \tag{45}\label{eq:45}
\]

We first localize the \emph{original} Gibbs measure.
Write \(\ell_i=1-M_i,\ \bar\ell=N^{-1}\sum\ell_i\).
Given the other paths the local field is \(F_i(t)=h+b(Ws(t))_i\).
The all-plus path bounds the conditional denominator below.
Comparing the numerator for \(e^{u\ell_i}\) with the constant field \(u\) gives
\[
 E[\ell_i\mid s_{-i},W]\le u^{-1}\log(2e^{-u}\cosh\sqrt{a^2+u^2})
       +\frac4{ch}\int(ch-F_i(t))_+\,dt .
\]
Indeed relative to the all-plus weight the exponent after tilting is \(-\int(F_i-u)(1-s_i)\), bounded by \(-u\ell_i+2\int(ch-F_i)_+\).
This calculation also holds with any nonnegative pointwise quadratic kernel in the one-site tilt, since its value is maximal on the constant path.
In particular \(E\nu_{C,X}(1-M)\le\ell_0\) for the initial interpolation law, by convex ordering of Gaussian variances \(b^2 q\le b^2\).

With \(\mathbf{1}\) the spatial vector of ones, set \(T_N=N^{-1}\sum_i(2ch-h-b(W\mathbf{1})_i)_+\).
It tends in probability to \(T\) by Gaussian concentration (the Lipschitz constant in the independent \(g\)'s is \(O(b/\sqrt N)\)) and the row variances.
Deterministically
\[
 N^{-1}\sum_i\int(ch-F_i)_+\le
 T_N+\frac{b^2\|W\|_{\mathrm{op}}^2}{2ch}\bar\ell .
\]
Use \((z-ch)_+\le z^2/(4ch)\) on the deviation involving \(W(s-\mathbf{1})\) and \(\int\|s-\mathbf{1}\|_2^2=2N\bar\ell\).
On \(\|W\|_{\mathrm{op}}\le6\) the feedback coefficient after multiplication by \(4/(ch)\) is at most \(1/2\) by \eqref{eq:45}.
The same estimate holds against any bounded nonnegative Lipschitz test of \(\bar\ell\), up to \(o(1)\) in annealed expectation.
In fact replace the argument by \(\bar\ell-\ell_i/N\) to apply the conditional bound and then restore it, with errors \(O(1/N)\) times bounded averaged first moments on this matrix event.
Thus every subsequential limit \(L\) of \(\bar\ell\) satisfies \(E[f(L)(L/2-\ell_0)]\le0\) for all such \(f\), so \(L\le2\ell_0\) almost surely.
Consequently the restriction \(\bar\ell\le\delta_0\) has probability tending to one in annealed expectation at \(t=1\), and the same is true at \(t=0\) by the law of large numbers.
At each endpoint the normalized log pressure of the restriction differs from the full pressure by \(o(1)\).
This follows by Gaussian concentration of both log pressures and convergence in probability of the ratio of partition functions to one.

Apply the Section~\ref{sec:5.2} identities with \emph{each} replica restricted to \(\bar\ell\le\delta_0\) throughout, a fixed restriction at all interpolation times.
We justify a quadratic exponential estimate at \(\lambda=b^2/2>\kappa\).
At the initial endpoint, first use the unrestricted two-replica law with its common random fields.
After field averaging the site variables \(Y_i^{(2)}=(s_i^1,s_i^2)\otimes(s_i^1,s_i^2)\) are iid with mean \(Y_*\) equal to the block target with diagonal blocks \(D_*\) and off-diagonal blocks \(qP\).
Let \(Y_+\) be the all-ones block kernel, using the sum of the four \(L^1\) norms for the block \(L^1\) norm.
Then
\[
 \|Y_i^{(2)}-Y_+\|_1=4-(M_i^1+M_i^2)^2
 \le4(\ell_i^1+\ell_i^2),\qquad E\|Y_i^{(2)}-Y_+\|^2\le16\delta_0.
\]
On the restricted event the centered empirical kernel \(A_N=N^{-1}\sum Y_i^{(2)}-Y_*\) has \(L^1\) norm at most \(16\delta_0\).
For any fixed kernel \(A_0\) satisfying this bound, let \(B_i=(A_0,Y_i^{(2)}-Y_+)\).
Then \(|B_i|\le32\delta_0\) and \(E B_i^2\le16\delta_0\|A_0\|^2\).
Taylor expansion gives
\[
 \log E e^{2\lambda(B_i-E B_i)}
 \le32\lambda^2\delta_0 e^{64\lambda\delta_0}\|A_0\|^2
 \le\lambda\|A_0\|^2 .
\]
For \(\|A_N-A_0\|\le r\), use \(\|A_N\|^2\le 2(A_0,A_N)-\|A_0\|^2+r^2\).
The restricted annealed exponential moment of \(N\lambda S_q\) therefore has upper exponential rate at most \(\lambda r^2\) on this ball.

For the finite covering step, choose a compact set of one-site kernels of probability \(1-p\) with \(p\) arbitrarily small.
By the binomial bound, the probability that more than a fixed small fraction of the iid sites are outside this compact set has arbitrarily negative exponential rate as \(p\downarrow0\).
Since \(\|A_N\|\le4\), it can be discarded even after the exponential tilt.
All other empirical means are within an arbitrarily small fixed distance of a compact convex hull, by replacing the exceptional sites by zero.
Cover by finitely many balls, choosing centers in the allowed \(L^1\) set for the centered kernels and adjusting the radii.
Let the radii tend to zero.
This proves the needed upper rate zero.
Jensen passes to the quenched log of the restricted numerator, and normalizing by the two initial restriction probabilities costs \(o(1)\) in normalized expected log as shown above.
To spell out the last step, let \(p^{\mathrm{res}}\) denote the restricted one-copy pressure, \(d_N(t)=p^{\mathrm{res}}(0)-tK_0-p^{\mathrm{res}}(t)\), and \(U(t)\) the corresponding expected two-copy \(S_q\).
Apply \eqref{eq:15} to the pair tilt \(N(\lambda-\kappa t)S_q\).
The initial moment estimate and Jensen give \((\lambda-\kappa t)U(t)\le2d_N(t)+o(1)\) uniformly.
By \eqref{eq:14}, \(|d_N'|\le\kappa U\).
Since \(\lambda>\kappa\), Gronwall yields uniform convergence of both to zero.
Remove the final restriction by its high probability.
The conclusion holds for every pointwise nonnegative solution, giving uniqueness in this class.
Moreover \(A\le b^2E\chi_C\le2b^2\ell_0<1\).

For fixed \(a,b,c\), \eqref{eq:45} holds for sufficiently large \(h\).
For \(h\ge3b\sqrt{\log b}\) and bounded \(a\) take \(c=1/10\).
Then \(T\le b\exp(-(1-2c)^2h^2/(2b^2))/\sqrt{2\pi}\), while the first term in \(\ell_0\) is at most \(a^2/(2u^2)+e^{-2u}/u\).
Thus \(b^2\delta_0\to0\) uniformly.
This proves the remaining large-field assertions.
The scale claims follow by substituting \((1\pm\epsilon)b\sqrt{2\log b}\) in \(\Lambda\), which is monotone in \(h\).

Choose a single finite \(B_0\ge2\) large enough for the uniform result of claim (d).
At \(B=B_0\) the strict smallness conditions \eqref{eq:4} hold for every sufficiently small positive \(a\) by continuity at zero.
Taking any such cutoff \(a_0\le.8\) proves the uniform-in-\(b\) assertion.
This compact-range argument alone gives neither threshold numerically.
Section~\ref{sec:12} gives an independent quantitative choice of \(a_0\).

\section{An explicit transverse interval for all couplings}\label{sec:12}

Here we quantify the small-\(a\) conclusion separately from the larger asymptotic strip. We prove the two-sided test for
\[
                 0<a\le10^{-10},\qquad 0<b,h<\infty . \tag{46}\label{eq:46}
\]
The small cutoff allows coarse Gaussian and submatrix estimates.
For \(b\le e^{22}\) use \eqref{eq:18}, since \(e^{44}(\cosh(10^{-10})-1)<.20\).
Suppose \(L=\log b\ge22\), and put \(H=h/b\).
The direct large-field bound in Section~\ref{sec:12.4} treats \(H\ge3\sqrt L\) without requiring the field cutoff in \eqref{eq:45}.

\subsection{Uniform field bounds}\label{sec:12.1}

We give the estimates first for \(H\le3\sqrt L\). For all nonnegative solutions \(q>1/2\). Test the fixed-kernel equation at \(1/2\), using
\[
        1-m_C(x)^2\le \sech^2 x + a^2/(a^2+x^2).
\]
This follows from the free-path comparison.
The right side has integral \(2+\pi a\), so the Gaussian density bound gives \(1-q\le2/b\) at each solution.
If no solution has \(A\le1\) we are done by Theorem~\ref{thm:main}.
Otherwise \(\Lambda\le .8\).
In fact \(b^2 n_q(x)\ge .99\Lambda\) on \([-3,3]\), where \(n_q\) is the \(N(h,b^2q)\) density.
To see this use
\[
 \frac{b^2 n_q(x)}{\Lambda}
   =q^{-1/2}\exp\left(-\frac{(1-q)H^2}{2q}+
                  \frac{Hx}{bq}-\frac{x^2}{2b^2q}\right).
\]
By sign pairing \(\chi_C(x)\ge\sech^2 x/(1+w)\).
The integral of \(\sech^4\) on this interval exceeds 1.33.
These estimates give the assertion, in particular \(H^2\ge2L-2\).

For every \(r\in[1-2/b,1]\), \(b^2 n_r\le1.02\Lambda\) on \(|x|\le b/(100H)\). On the outer region use
\[
 b^2 E\left[\mathbf{1}_{\{|X|> b/(100H)\}}/X^2\right]
 \le 10^4 H^2 e^{-H^2/8}+4/H^2<2300,\qquad X\sim n_r ,
\]
by splitting at \(h/2\), and use \(\sech^2x\le4e^{-2|x|}\) there.
Also \(w\zeta_a\) has density at most \(a\sinh a\le2a^2\), whence \(B_a(x)\le8a^2/x^2\) off zero.
We obtain
\[
\begin{split}
 b^2 E[1-m_C(X)^2]&<1.70\quad\text{for every pointwise nonnegative }C,\\
 b^2 E B_a(X)&\le 30000 a^2 .
\end{split} \tag{47}\label{eq:47}
\]
These estimates use respectively the integrals \(2+\pi a\) and \(4w\) on the central region as upper bounds.
The bound \(4 b^2\exp(-2b/(100H))<.001\) is more than sufficient.
Thus the scalar and time-dependent tests \eqref{eq:23}, \eqref{eq:27} hold at any solution passing AT, using \(1-d\le E B_a\).

\subsection{A quantitative localization bound}\label{sec:12.2}

Use the notation of Section~\ref{sec:10.2}, with \(T=b/H,\ t_b=T/50\) and \(\gamma=L_s/2\), where \(L_s=N^{-1}\sum(1-s_i)\) is called \(L\) in that section.
We will prove
\[
                     J_{\mathrm{av}}:=N^{-1}\sum(1-\sigma_i M_i)
                           \le 1.8/h \tag{48}\label{eq:48}
\]
in every subsequential limit. At fixed parameters, with probability tending to one,
\[
 \|W_{SS}\|_{\mathrm{op}}\le \min\{2.04,\ 4.1\sqrt{\gamma\log(25/\gamma)}\}
 \qquad(\gamma=|S|/N).
\]
The first bound follows from the Gaussian comparison in Section~\ref{sec:4.2} with zero diagonal potential, giving expected top eigenvalue at most 2, and concentration for both signs.
The second follows from the net proof of Section~\ref{sec:10.2} since \(9e<25\), \(4.1^2/16>1\).
The sum tends to zero by splitting the subset sizes at \(\sqrt N\).

With probability tending to one the following bounds on empirical fractions hold simultaneously.
Each is strictly above the corresponding Gaussian probability.
\[
\begin{array}{lrrrrr}\toprule
 \text{event}& F_i\le0 &F_i\le T& |F_i|\le8t_b&
           F_i\le b&F_i\le3.1b\\ \midrule
 \text{bound}& .9/h& 2.5/h& .31/h& .06\, b^{-2/3}& .00041\\ \bottomrule
\end{array}
\]
Use the normal tail inequality \(\Pr(Z\ge z)\le e^{-z^2/2}/(\sqrt{2\pi}z)\).
The first two coefficients follow from \(\Lambda\le.8\) and \(.8e/(1-1/42)<2.5\).
The short interval costs at most \(.32\cdot.8e^{.16}/h\).
For the last two use \(H\ge\sqrt{2L-2}\), bounding at \(L=22\).
In the fourth bound the ratio to \(b^{-2/3}\) decreases since \(-L/3+\sqrt{2L-2}\) decreases.

For \(\gamma\ge .0035\), the last column gives \(B\ge3.1b(1-.00041/.0035)L_s\), hence \(Q(s)\le .79 B\).
For \(b^{-2/3}\le\gamma<.0035\), use \(B\ge .94 b L_s\) and the submatrix bound at .0035, again giving \(Q(s)\le .79B\).
For \(6/h\le\gamma<b^{-2/3}\), use \(B\ge(1-2.5/6)T L_s\) and
\[
 4.1H\sqrt{b^{-2/3}\log(25 b^{2/3})}<.22
\]
to reach the same conclusion. For \(\gamma<6/h\), the submatrix estimate gives
\[
 |Q(s)|\le .175\,t_b L_s,\qquad
 4.1\sqrt{(6H/b)\log(25h/6)}<.0035 .
\]
These two numerical estimates use \(H\le3\sqrt L\), \(\log(25h/6)\le1.2 L\), and the decreasing exponential times polynomial upper bounds at \(L=22\).
In particular the last case applies to \(\sigma\), since \(L_\sigma\le1.8/h\).
Since \(L_s\le J+1.8/h\),
\[
 -B+Q(s)-Q(\sigma)+.825 t_b J
 \le -.085 B+(.63+.62)t_b/h .
\]
Indeed one may use \(Q(s)\le.79B+.175 t_b(J+1.8/h)\) throughout, and \(t_b J\le B/8+.62t_b/h\).

In the trace estimate of Section~\ref{sec:10.2} take \(u=.085|F_i|\).
On \(|F_i|>8t_b\) we have \(u>.68t_b\), and the thermal log cost is at most \(a^2/(1.36t_b)+e^{-1.36t_b}\).
On the exceptional fraction use 1.
The total per-site cost is below \(.01 t_b/h\), since \(h/t_b^2=2500 H^3/b\) and \(t_b>10^6\).
Therefore the log moment at coefficient \(.825 t_b\) is at most \(1.26t_b/h\) per site.
This proves \eqref{eq:48} by Markov's inequality.

\subsection{Using the quantitative localization}\label{sec:12.3}

In \eqref{eq:41} the pair inner product is now at least \(1-3.6/h\).
Taking nearby labels in the conditional support gives the same bound for \(r=\|v\|^2\).
Thus \(|1-\alpha|\le4/h\) in \eqref{eq:43}, and \(r\ge1-2/b\) since \(H\ge\sqrt{42}\).
In the proof of \eqref{eq:42} the interval \([h/2,2h]\) has \(n_r\)-mass at least \(1/2\).
The two comparisons in \eqref{eq:43} therefore give \(K_D e^{|x|}J_v(x)\le 2e^{16} Z_v\) on \(|x|\le h/2\).
By \eqref{eq:47} and \(B_a(x)\le8a^2/x^2\) on the rest,
\[
 b^2(1-D_0)\le (60000 e^{16}+32)a^2<.001 .
\]
Use the stationary trace ball restricted by \(b^2(1-E_0)\le .001\).
This includes all nonnegative solutions by \eqref{eq:47}.
The quadratic log tilt relative to constants is at most .00075 for every trial \(q\), by the inequality in Section~\ref{sec:10.4}.
Thus the left side of \eqref{eq:32} is at most
\[
                (1+S)e^{.00075}\,15000 a^2<1 .
\]
The uniqueness argument of Section~\ref{sec:10.4} applies verbatim with the scalar derivative bounded above by \(\sqrt{1.70/2}/(bq)<1\) from \eqref{eq:47}.
The preceding arguments prove the two-sided test in this field range.

\subsection{Fields above the localization range}\label{sec:12.4}

It remains to treat \(H\ge3\sqrt L\).
For \(X\sim N(h,b^2q)\) with \(0\le q\le1\), the probability \(X<2b\) is at most \(\exp(-(3\sqrt L-2)^2/2)\).
On \(X\ge2b\) use the envelope in Section~\ref{sec:12.1}.
This gives \(b^2E(1-m_C^2)<.001\) for every nonnegative solution, so \(A<1\) and \eqref{eq:23}, \eqref{eq:27} hold.

For the physical diagonal, use the all-plus configuration as reference.
By \(\|W\|_{\mathrm{op}}\le2.04\) the relative exponent per site, with tilt \(.4 b\bar\ell\) as in Section~\ref{sec:11}, is at most
\[
          -.5b\bar\ell+2N^{-1}\sum_i(3b-F_i)_+ .
\]
Indeed the linear term is \(-N^{-1}\sum F_i(1-M_i)\) and the quadratic one is at most \(2.04 b\bar\ell\).
The empirical cost without the factor 2 converges in probability to at most \(b e^{-(3\sqrt L-3)^2/2}\) by Gaussian concentration.
Integrating over paths as before proves a support bound
\[
 b^2\bar\ell\le
 \frac{a^2+b e^{-b}+2b^2e^{-(3\sqrt L-3)^2/2}}{.4}<.0005.
\]
The last inequality holds at \(L=22\) with slack and the bounds decrease thereafter.
Thus \(b^2(1-D_0)\le.001\) since \(1-M^2\le2(1-M)\).
On \(X\ge2b\) the bound \(B_a(X)\le8a^2/X^2\) applies.
On the remainder \(B_a\le2w\), giving \(b^2 E B_a<30000a^2\) also here.
The covariance test of Section~\ref{sec:12.3} therefore holds on the same ball.
This proves RS at every nonnegative solution and hence uniqueness in that class.
This completes \eqref{eq:46}.

\section{Concentration in a strong transverse field}\label{sec:13}

There is a range at arbitrary \(b\) in which a direct argument bypasses the scalar and diagonal tests. We prove
\[
                    4b\,k_a\le1\quad\Longrightarrow\quad
          \mathrm{RS}(D_*,q)\ \text{at a unique passing member of }\mathcal F_+,
          \qquad A\le 1/9 . \tag{49}\label{eq:49}
\]
For \(a>4b\tanh a\), Manai and Warzel~\cite[Theorems~2.1--2.2]{MWfield} bound the overlap of centered replicas and prove concentration of the self-overlap about its sample-dependent Gibbs mean.
In \eqref{eq:49} the targets \(D_*\) and \(qP\) are deterministic, and the conclusion includes \(a=4b\tanh a\).
At that endpoint the uniform curvature bound degenerates.
A strict midpoint estimate at each fixed positive separation gives \(V_N\to0\).
The instability implication then supplies a passing solution.
We bound its susceptibility and use interpolation to identify the pressure and both deterministic centers.

\subsection{\texorpdfstring{F\kern0.04em ree}{Free} paths in arbitrary time fields}\label{sec:13.1}

Under \(\mu_a\) tilted by an arbitrary real linear field \(f\in H\), the covariance of \(s\) as an operator on \(H\) is bounded above by \(k_a I\).
To see this on a time grid, eliminate all spins except two.
On either arc the effective ferromagnetic pair coupling is no larger than the zero-field one.
Indeed eliminating a spin with incident couplings \(J,K\ge0\) and field \(x\) gives the coupling
\[
 \tfrac14\log\frac{\cosh(2x)+\cosh(2J+2K)}
                       {\cosh(2x)+\cosh(2J-2K)},
\]
maximal at zero, where its hyperbolic tangent is \(\tanh J\tanh K\).
The two arcs add.
For a pair with coupling \(U\ge0\) and arbitrary endpoint fields the covariance lies between 0 and \(\tanh U\), by the two-by-two determinant and the lower bound on the partition function at zero fields.
Thus the covariance entries are bounded by those at zero field.
Pass to the circle by dominated convergence with cell-integrated \(f\).
The zero-field row integral is \(\tanh(a)/a\) by the free trace, proving the norm bound by the Schur test.
This controls the Hessian of the one-site log integral even when the linear field changes sign.

\subsection{Conditional Gaussian representation and concentration}\label{sec:13.2}

Work at fixed spatial disorder and any fixed added linear fields.
Suppose the quadratic part on \(H^N\) has the form \((s,J s)/2\) with \(J\ge0\).
A scalar shift of \(J\) by \(I\) times any number changes the exponent by a constant, since \(\|s\|^2=N\).
First compress the shifted \(J\) to a finite Fourier space, writing \(J_m\) for the compression extended by zero.
Introduce standard Gaussian coordinates \(g\) on its finite space.
Their posterior density is proportional to
\[
 e^{-V(g)}=e^{-|g|^2/2}\prod_i Z^{\mathrm{free}}(f_i+(J_m^{1/2}g)_i).
\]
Given \(g\), sites are independent free paths at these fields.
If \(k_a\|J\|_{\mathrm{op}}\le1-\delta\), the Hessian of \(V\) is at least \(\delta I\).
The Brascamp--Lieb variance inequality for the conditional mean of a linear statistic plus its conditional variance gives for the spin covariance the upper bound
\[
                 k_a+k_a^2\|J\|_{\mathrm{op}}/\delta
                 \le k_a/\delta . \tag{50}\label{eq:50}
\]
The gradient estimate here uses the block-diagonal one-site covariance. The same reasoning applies to independent replica products.

Consider the empirical block kernel \(B_N=N^{-1}\sum_i(s_i^1,s_i^2)\otimes(s_i^1,s_i^2)\) for two independent copies.
In the strictly positive gap case there are \(c,K>0\), depending only on the gap and an upper bound for \(\|J\|_{\mathrm{op}}\), such that
\[
 \Pr(\|B_N-E B_N\|\ge r)\le K e^{-cNr^2}\quad(r>0). \tag{51}\label{eq:51}
\]
Expectations in this display are thermal at the fixed fields and disorder.
In detail, given the two Gaussian vectors the conditional mean \(F\) of \(B_N\) has derivative of Hilbert--Schmidt norm bounded by \(K_1/\sqrt N\).
Each individual site derivative in the fields is a covariance of the block kernel with the spin pair, of Hilbert--Schmidt norm at most \(4\sqrt2\).
Sum the squared bounds over the disjoint input blocks after dividing by \(N\), then compose with the two square roots.
Summed scalar Brascamp--Lieb bounds give \(E\|F-EF\|^2\le K_1^2/(N\delta)\), and strong log concavity gives Gaussian concentration of its norm about the mean by Bakry--\'Emery and Herbst.
The conditional product has mean-square deviation \(O(1/N)\) and Gaussian tails about that scale by bounded differences.
This proves \eqref{eq:51} with dimension-independent constants.
All compressed-law assertions pass at fixed \(N\) to the full interaction by dominated convergence, since the norms are uniformly bounded and the quadratic forms converge pointwise.
One can equivalently use the resulting squared-norm exponential moment and Fatou.

\subsection{Concentration at the endpoint with vanishing curvature}\label{sec:13.3}

We need only fixed-deviation exponential concentration of \emph{scalar} tests \((F_0,B_N)\) with \(\|F_0\|\le1\) if \(k_a\|J\|_{\mathrm{op}}\le 1+o(1)\) and \(\|J\|_{\mathrm{op}}\) is bounded.
We give the details because \eqref{eq:51} with constants deteriorating to zero does not imply it.

For two one-site linear fields with midpoint \(f\) and difference \(u\), put \(r=\|u\|\).
Their average log integral minus the midpoint log integral is at most \(k_a r^2/8\).
For every \(r_0>0\) it is at most \((k_a-\epsilon)r^2/8\) whenever \(r\ge r_0\), with \(\epsilon>0\) independent of the midpoint and direction.
Indeed the one-dimensional projection \((s,u/r)\) has law on \([-1,1]\) whose variance under \emph{every} exponential tilt is at most \(k_a\).
This family of laws is weakly compact, since the inequalities at all fixed tilts are closed.
Equality in the integrated Hessian bound with \(r>0\) requires variance \(k_a\) throughout a nonempty interval of tilts, hence everywhere by real analyticity.
This is impossible by boundedness of the mean.
Compactness handles \(r\) in a bounded closed interval away from zero, and the elementary bound \(r/2\) handles large \(r\).

For a pair of Gaussian inputs \(g_1,g_2\) to the two-copy posterior write \(d_g=\|g_1-g_2\|\) and let \(u_i\), \(1\le i\le2N\), be the field differences after the square roots.
The midpoint deficit
\[
 \tfrac12(V(g_1)+V(g_2))-V((g_1+g_2)/2)
 \ \ge\
 \tfrac18\left[d_g^2-k_a\sum\|u_i\|^2+
                  \epsilon\sum_{\|u_i\|\ge r_0}\|u_i\|^2\right]
\]
uses the product potential here.
For each fixed \(\tau>0\) it exceeds \(c_\tau N\) whenever \(d_g\ge\tau\sqrt N\) for all sufficiently large \(N\).
If \(k_a\sum\|u_i\|^2\le d_g^2/2\) this is immediate.
Otherwise choose \(2Nr_0^2\le\tau^2 N/(4k_a)\), leaving at least \(d_g^2/(4k_a)\) in the last sum.
The first two terms together are at least \(-o(1)d_g^2\).
The constants are uniform in the compression.

For two sets at that separation, apply the midpoint Pr\'ekopa--Leindler inequality to the density restricted to them.
The product of their posterior probabilities is at most \(e^{-2c_\tau N}\), using the whole posterior for the midpoint integral.
A scalar projection of the conditional mean in Section~\ref{sec:13.2} is \(K_1/\sqrt N\)-Lipschitz.
Its upper and lower tails at a fixed positive distance from a median are thus exponentially small, by taking the other set to have probability at least half.
The projection is bounded, so one may center at its expectation, reducing the deviation by a fixed factor.
Conditional bounded differences then give the same fixed-deviation assertion for the empirical scalar test.
This also passes to the infinite-dimensional interaction at fixed \(N\), reducing the deviation again if needed.

\subsection{Propagating the candidate through the interpolation}\label{sec:13.4}

For the physical law add \(b(2+o(1))I\) to \(bW\otimes I_H\) on deterministic norm events \(\|W\|_{\mathrm{op}}\le2+o(1)\) of probability tending to one.
Such events follow as in Section~\ref{sec:12.2} with a slowly decreasing error.
The shifted norm is at most \((4+o(1))b\).
Under \eqref{eq:49}'s hypothesis Section~\ref{sec:13.3} applied to the scalar overlap implies \(V_N\to0\), since the tested overlap is bounded.
The glass implication gives a passing member of \(\mathcal F_+\).

Take any such member.
Nonnegativity and stationarity give \(\|C\|_{\mathrm{op}}=E\chi_C(X)\le1/b\) by the row sum and the test.
Apply \eqref{eq:50} at a single site with \(J=b^2 C\).
This gives \(\chi_C(x)\le k_a/(1-b k_a)\), hence \(A\le1/9\).
In the interpolation \eqref{eq:14}, the shifted quadratic form is positive semidefinite and has norm bounded above by
\[
                  (4+o(1))b\sqrt t+(1-t)b .
\]
Here we shift only the spatial matrix by \((2+o(1))b\sqrt t\,I\).
On every fixed interval \(0\le t\le T<1\) the bound gives a uniform strict gap because \(4\sqrt t+1-t<4\) there.
Thus \eqref{eq:51} holds there on the same good disorder event.

At \(t=0\) the empirical block kernel concentrates at the target \(B_*\) of \(S_q=\|B_N-B_*\|^2\) by \eqref{eq:1}.
Whenever this concentration in averaged mean square holds at \(t_0\in[0,T]\), \eqref{eq:51} implies for a fixed \(\lambda>0\) uniform on this interval
\[
             N^{-1} E\log\langle e^{N\lambda S_q}\rangle_{t_0}^{\otimes2}
                  \to0 .
\]
Use the squared triangle inequality around the conditional thermal mean, take \(2\lambda<c\), and bound the normalized log by a constant on discarded disorder.
Apply \eqref{eq:15} starting at \(t_0\) with tilt \(N[\lambda-\kappa(t-t_0)]S_q\).
Exactly the inequalities at the end of Section~\ref{sec:11} hold with \(d_N(t)=p(t_0)-(t-t_0)K_0-p(t)\).
Gronwall gives concentration and the pressure identity throughout \(t-t_0\le\lambda/(2\kappa)\) up to \(T\).
Finitely many steps suffice.
The uniform pressure derivative bound in \eqref{eq:14} gives \(p_N\to p_*\) by \(T\uparrow1\).

It remains to pass concentration to \(t=1\).
Fix any scalar projection of \(B_N\) and a deviation \(r>0\).
At \(1\) Section~\ref{sec:13.3} bounds its deviation from its conditional mean by \(K_r e^{-c_r N}\) on the good event.
On that event and on \(N^{-1}\sum_i|z_i|\le2\) the absolute difference between the pair exponents at \(1\) and \(T\) is at most \(K N\sqrt{1-T}\) uniformly in the paths, by the spatial norm bound.
Here the fields \(z_i\) are as in \eqref{eq:14}.
Thus the same deviation from the \emph{time-one} conditional mean is exponentially unlikely at \(T\) once \(2K\sqrt{1-T}<c_r\).
Concentration at this fixed \(T\) forces that conditional mean to be within \(2r\) of the target with probability tending to one.
This proves convergence of every scalar projection at time one.
Tightness of the diagonal blocks by Lemma~\ref{lem:3} and the off-diagonal blocks by \eqref{eq:5} now gives mean-square convergence of the bounded kernels.
This proves \eqref{eq:49}, with uniqueness among passing members because the physical limits are the same.

\section{\texorpdfstring{T\kern0.04em wo}{Two} obstructions to uniform stability estimates}\label{sec:14}

The lower comparison in Section~\ref{sec:7} tests the nonconstant modes at a solution.
The upper comparison in Section~\ref{sec:8} tests curvature along segments to possible physical diagonals.
These requirements have different limitations.
Even in the replica-symmetric phase, \eqref{eq:27} can fail at the passing solution, and \eqref{eq:32} can fail at a trial diagonal far from the physical support.
The examples motivate a comparison restricted to diagonals of zero pressure cost in Sections~\ref{sec:16}--\ref{sec:19}.

\subsection{The nonconstant-mode cutoff}
The cutoff can fail by an arbitrarily large factor in the RS phase.
Fix \(c>1,\ h=1\), take \(a=b^2/c\), and let \(b\to\infty\).
By \eqref{eq:49} these parameters are in RS for large \(b\).
For their passing solution we have
\[
              A=O(b^{-2}),\qquad b^2(D_*)_1\longrightarrow c \tag{52}\label{eq:52}
\]
where the subscript is frequency one.
In particular \eqref{eq:27} cannot be deduced from AT by a universal implication, even for self-consistent nonnegative kernels.

Here are details.
From \eqref{eq:50} and \(\|C\|_{\mathrm{op}}\le1/b\) we have \(\sup_x\chi_C(x)\le k_a/(1-b k_a)=O(1/a)\), hence \(q\le O(a^{-2})(1+b^2 q)\) by oddness.
Thus \(q=O(a^{-2})\), \(X=1+O_{L^2}(a^{-1/2})\) with Gaussian tails, and \(\|C\|_{\mathrm{op}}=O(1/a)\).
Under the zero-field free path, for real symmetric \(F\) the zero-field Lebowitz four-spin inequality and the Griffiths inequalities give
\[
       \operatorname{Var}_0\!\big((F,Y)\big)\le 2 k_a^2\|F\|^2 .
\]
Indeed the covariance of two spin products is nonnegative and at most the two cross pairings.
Apply the finite ferromagnetic bounds on the time grid and pass by domination.
Integrating the cross pairings against the pointwise absolute values of \(F\) uses the free covariance operator twice, of norm \(k_a\).
In particular the variance of the first Fourier mass is \(O(a^{-2})\), using the real cosine difference kernel.
Also \(\|C\|^2\le\|C\|_{\mathrm{op}}\operatorname{Tr}C=O(1/a)\), so the variance of \(b^2(C,Y)/2\) is \(O(a^{-1})\).
The linear field \(xM\) has variance \(O(a^{-1})\) for \(|x|\le2\).
These tilts are uniformly bounded there by the operator norm bound on \(C\).
Exponentiation preserves the variance order on a bounded interval, so Cauchy--Schwarz shows that the normalized tilt changes the expected Fourier mass by \(O(a^{-3/2})\).
The probability of fields outside this interval is exponentially small in \(a\).
The free frequency-one mass is \(a\tanh(a)/(a^2+\pi^2)\) by the two-state trace.
This proves \eqref{eq:52}.

For a finite instance take \(b=10^6,\ a=b^2/2,\ h=1\).
The strong transverse field bound of Section~\ref{sec:13} applies since \(4b\tanh(a)/a\le 8/b<1\).
Condition \eqref{eq:27} requires \(b^2\|(D_*)_\perp\|_{\mathrm{op}}<1\).
At the passing solution we obtain
\[
                    A<5\cdot10^{-12},\qquad b^2(D_*)_1>1.99 .
\]

In detail, \eqref{eq:50} and \(\|C\|_{\mathrm{op}}\le1/b\) first give \(\sup_x\chi_C(x)\le R_0=1/(a-b)\).
Oddness gives \(q\le Q_0=1/((a-b)^2-b^2)\), and the row sum now gives \(\|C\|_{\mathrm{op}}\le R_0\).
Thus \(A\le b^2 R_0^2\) and \(\Pr(|X|>2)\le b^2 Q_0\).

Under the normalized zero-field free law write \(p_1=|\widehat s(1)|^2\) and \(V=xM+b^2(C,Y)/2\).
The four-spin bound above, \(\|C\|^2\le R_0\) and sign symmetry give
\[
       \operatorname{Var}(p_1)\le 2/a^2,\qquad
       \operatorname{Var}(V)\le V_0=4/a+b^4 R_0/(2a^2)
\]
when \(|x|\le2\).
In this case \(-2\le V\le3.1\), so the change in the mean of \(p_1\) on tilting has magnitude at most \(e^{5.1}\sqrt{2 V_0}/a\), by Cauchy--Schwarz and the Lipschitz bound on the exponential.
The free mean is \(a\tanh(a)/(a^2+\pi^2)\).
Consequently a certified lower bound on \(b^2(D_*)_1\) is
\[
 (1-b^2 Q_0)b^2\left(\frac{a\tanh(20)}{a^2+\pi^2}
                  -\frac{e^{5.1}\sqrt{2V_0}}a\right)>1.998 .
\]
This gives a finite violation of the cutoff in \eqref{eq:27}, with the limiting factors described by \eqref{eq:52}.
Proposition~\ref{prop:19} has no smallness hypothesis on this mode.
Its proof substitutes a pressure increment at a selected diagonal for the conditional second moment.
The remaining hypotheses must be checked separately in each application.

\subsection{The Hessian on the full trace ball}
Take \(a=1,\ h=3b\sqrt{\log b}\) and large \(b\).
Section~\ref{sec:11} gives RS, and \(q\to1\) by Section~\ref{sec:10.1}.
At \(E=0\) in the full stationary trace ball the exponent in the one-site integral is \(XM-b^2 q M^2/2\).
Conditional on \(X\), its law concentrates at \(M=0\) in probability over \(X\), since \(X/b^2\to0\) in probability.
For any fixed positive distance from zero, compare with a smaller interval about zero of positive free measure and use the quadratic gap.

Given \(M\), this tilt does not change the conditional distribution of \(Y\).
The conditional variance of \(|\widehat s(1)|^2\) is bounded away from zero on some neighborhood of \(M=0\).
Indeed the two-jump sector gives the single-arc value, continuous and equal to \(4/\pi^2\) at zero.
In the four-jump sector two nearly equal positive arcs approximately half a circle apart give values near zero.
The conditional uniform spacings, obtained by fixing the sum of the positive lengths, give an open set of such shapes of uniformly positive conditional probability for fractions near \(1/2\).
Both sectors have continuous strictly positive densities there and the total density is bounded by the factorial series.
Thus the projected variance at \(E=0\) stays positive.
The norm on the left of \eqref{eq:32} on the full ball grows at least as a positive constant times \(b^2\).
The kernel at which we evaluated the covariance is a trial point of the full trace ball.
It explains why the restriction to the actual limiting support in Section~\ref{sec:8} matters.

To see the size of the violation at finite coupling, set \(a=1,\ L=\log b=100000,\ H=3\sqrt L,\ h=bH\).
We keep the estimates on a logarithmic scale.
For \eqref{eq:45} take \(c=.1\) and \(u=h/20\).
Then \(H>120\), \(u>2b\), and
\[
 b^2\ell_0\le \frac{200}{9L}
        +\frac{b^2}{u}e^{-2u}+\frac{40}{H}e^{(2-2.88)L}.
\]
This uses \(\sqrt{1+u^2}-u\le1/(2u)\) and the stated Gaussian tail bound of Section~\ref{sec:11}.
Both latter terms are less than \(10^{-8}\), using \(b>10^{10}\) and \(e^{2u}\ge2u^2\).
Thus \(3b^2\ell_0<.001\) and the original trace is RS.

At the stationary trial kernel \(E=0\) of the full trace ball, the one-site exponent is \(XM-b^2qM^2/2\).
Every nonnegative solution has \(q\ge1/2\) by testing the fixed-kernel equation at \(1/2\) with the free bound \(1-4.31/(b\sqrt\pi)>1/2\) from Section~\ref{sec:21}.
On \(|Z|\le2\), of probability at least \(3/4\), we have \(|X|\le b^2/128\).
For \(|M|\ge .1\) the exponent is at most \(b^2(.1/128-.1^2/4)\), by monotonicity of this quadratic upper bound beyond .1.
On \(|M|\le.01\) it is at least \(-b^2(.01/128+.01^2/2)\).
The gap exceeds \(.001 b^2\).
The two-jump free mass of the inner interval is .01 and total free mass is below 4.
Hence the conditional probability of \(|M|\le.1\) exceeds .9 by \(400 e^{-.001 b^2}<.1\).

The tilt leaves the path shape unchanged conditional on \(M\).
For \(|M|\le.1\) the conditional probabilities of two and four jumps exceed .8 and .08, respectively, using the density series bounded by \(e^{1/8}\), with first two terms \(1,(1-M^2)/8\).
With two jumps \(p_1=4\cos^2(\pi M/2)/\pi^2>.38\).
For four jumps start the cyclic description at a uniformly chosen positive arc.
Conditional on the total positive and negative lengths, the split proportions of the two positive and two negative arcs are independent uniforms.
This follows by integrating the common rotation in the ordered spacings law.
Require each proportion within .01 of half, an event of probability \(.02^2\).
At exact halves the first mode vanishes by half-periodicity.
The sum of the absolute deviations of the three internal endpoints from their exact positions is at most .02, so the Fourier amplitude is at most .04 and \(p_1<.01\).

By the two-copy variance identity and conditional variance, the field-averaged variance of \(p_1\) at this trial kernel exceeds
\[
             .75\cdot .9\cdot .8\cdot .08\cdot .02^2\cdot .35^2
                  > 2\cdot10^{-6}.
\]
The real cosine difference test for \(p_1\) has squared Hilbert--Schmidt norm \(1/2\).
Hence the operator norm in \eqref{eq:32} on the full trial ball exceeds \(2\cdot10^{-6} b^2\).
Equation \eqref{eq:57} excludes \(E=0\) from the attainable set.
Thus this large curvature occurs at a trial point that the physical comparison can discard.

\section{The classical consistency limit}\label{sec:15}

The classical AT line here refers to the pressure threshold.
In the notation of the corollary, Lopatto~\cite[Theorem~1.1]{Lopatto} proved equality of the physical and replica-symmetric pressures for \(A_c\le1\).
His Proposition~1.2 describes the curve.
Toninelli~\cite{Toninelli} proved strict inequality for \(A_c>1\).
The thermal variance in \eqref{eq:3} involves four replicas and calls for a separate argument.

For comparison, let \(\mu_j\) denote the \(j\)-th moment of the classical Parisi overlap distribution.
For \(h>0\) the array law of Aronow and Lopatto~\cite[Theorems~1.1--1.2]{AL} identifies the signed overlap marginal with this distribution.
Under that law the overlap identities with two and three conditioning replicas give
\(\mathbb E r_{12}r_{13}=(\mu_2+\mu_1^2)/2\) and
\(\mathbb E r_{12}r_{34}=(\mu_1^2+2\mathbb E r_{12}r_{13})/3\).
The four-replica identity in Section~\ref{sec:1} therefore gives
\(\lim_N V_N=2(\mu_2-\mu_1^2)/3\) in the classical model.
Kusuoka and Nakajima~\cite[Theorems~1.1--1.2]{KN} obtain an \(O(N^{-1})\) mean-square overlap bound on compact subsets of the strict region \(A_c<1\) and a central limit theorem.
The proof below derives the qualitative conclusions directly from the two-atom law.

\begin{consistency}[Classical specialization as \(a\downarrow0^+\)]
For fixed \(b,h>0\), the one-site equations and test converge to
\[
 q_0=\mathbb E\tanh^2 X_c,\qquad X_c=h+b\sqrt{q_0}\,Z,\qquad
 A_c=b^2\mathbb E\sech^4 X_c.
\]
In the classical Ising model \(A_c\le1\) gives overlap concentration at \(q_0\) and pressure
\[
 \mathbb E\log(2\cosh X_c)+\frac{b^2}{4}(1-q_0)^2 .
\]
For \(A_c>1\) the thermal variance has strictly positive lower limit.
This is an independent recovery of the classical AT line of Lopatto~\cite[Theorem~1.1]{Lopatto}.
\end{consistency}

\begin{proof}
The nonconstant mass relative to the two constant paths is bounded uniformly in the field by \(e^{b^2}(\cosh a-1)\) as in Section~\ref{sec:6}.
Thus \(D_*\to P\) and the conditional first two moments of \(M\) converge uniformly to \(\tanh x\) and \(1\).
Every subsequential limit of \(q\) solves the displayed scalar equation, whose unique root follows from the fixed-kernel argument in Section~\ref{sec:5.1} with \(m=\tanh\).
Consequently \(C\to(1-q_0)P\), \(A\to A_c\), and
\(\log Z_C(x)-\log(2\cosh x)\to b^2(1-q_0)/2\) uniformly in \(x\).
Substitution into \eqref{eq:2} gives the stated candidate pressure.

To verify the phase conclusions at the endpoint, we work directly with the two atoms. This avoids any exchange of the limits in \(N\) and \(a\).
All labels have \(D=P\) and every path is constant, so the row and resolvent arguments of Sections~\ref{sec:2}--\ref{sec:4} apply with zero nonconstant residual and give the glass implication.
For \(A_c\le1\), use the published Ising Parisi formula~\cite{Tal} at fixed endpoint \(d=1\).
The terminal multiplier cancels identically because \(M^2=1\), and the control tangent \eqref{eq:21} applies with terminal log integral \(\log(2\cosh x)\) after including \(h\) in the initial field.
Below \(q_0\) the martingale bound is \(A_c\).
Above \(q_0\) the posterior variance is \(\sech^2 x\). The first two cases of Section~\ref{sec:7.3} apply with \(k=1\).
In the remaining case the decreasing weight \(r_s\) there gives
\(\mathbb E c_s^3\ge(3/4)\mathbb E c_s^2\) by the same integral comparison with \(\eta=0\).
Thus \eqref{eq:25} gives \(J'\le-J/2\) using its first inequality.
The tangent therefore has the required sign including at equality.
Evaluation of the minimizing step gives the stated pressure.
The diagonal is deterministic, so the secant argument of Section~\ref{sec:8.1} at \(D_*=P\) and the sign exclusion of Section~\ref{sec:8.2} prove overlap concentration.
\end{proof}

\subsection*{\texorpdfstring{F\kern0.04em rom}{From} the scalar argument to the quantum comparison}

For the two-atom law the self-overlap is fixed.
At \(a>0\), even after \eqref{eq:19} fixes \(d\), we must still restore the other modes with the same Gaussian matrix in \eqref{eq:31}.
Section~\ref{sec:14} shows why the second moment required for this step can be too costly.
We now replace it by a cavity increment along the interpolation.
Comparing only diagonals whose neighborhoods carry full pressure also avoids imposing a curvature bound on the entire trace ball.

\section{Diagonal kernels of zero pressure cost}\label{sec:16}

Fix a passing solution \((D_*,q)\) for now, with \(C=D_*-qP\) reflection positive as in Section~\ref{sec:7.4}.
We will justify that choice in the applications.
Use exactly \eqref{eq:14} at time \(t\).
Write
\[
 B=b\sqrt t,\quad L=(1-t)C,\quad X_0=h+b\sqrt{(1-t)q}\,Z_0.
\]
Thus the independent site weight at the decoupled sites, before the spatial interaction, is \(\exp\{X_0 M+b^2(L,Y)/2\}\mu_a\), and the spatial coupling is \(B W\).
Throughout Sections~\ref{sec:16}--\ref{sec:22} the subscript of a one-site integral always uses the original \(b^2/2\).
Independent copies share all quenched fields.
The comparison line for the pressure is
\[
             p^{\mathrm{lin}}(t)=E\log Z_C(h+b\sqrt q Z)-t K_0 .
\]

We use \(E\) for a specified kernel.
In formulas such as \eqref{eq:57} and \eqref{eq:59}, \(E\) acting on a random variable stands for expectation \(\mathbb E\).
Call a diagonal \(E\) attainable at this time if, along some sequence of sizes, the expected log of the Gibbs probability of shrinking balls about \(E\), divided by \(N\), tends to zero.
Use the same definition for several replicas and specified kernels.
All restrictions in this definition are deterministic.
Equivalently, for every fixed neighborhood along this sequence the cost tends to zero.
We only use neighborhoods with positive base measure.
A normalized restricted log partition function is Gaussian Lipschitz with constant \(O(N^{-1/2})\), uniformly in the set, also for a fixed number of replicas.
Consequently even a probability \(\exp(-o(N))\) \emph{after} disorder averaging suffices.
If the mean log ratio had a strictly negative rate, Gaussian concentration would give a strictly negative rate for the mean ratio too.

Here are useful details of compactness.
With probability \(1-e^{-cN}\) the spatial norm and the average absolute site field are bounded by fixed constants.
The exponent on the paths then has absolute value at most a constant times \(N\).
Under the normalized free product measure the total jump count has exponential moments of every fixed order with log of order \(N\).
Thus exceeding a sufficiently large fixed number of jumps per site on average costs a strictly positive exponential rate, as large as desired on the indicated disorder event.
For that count bound, empirical kernels have compact closure by truncating individual counts as in Lemma~\ref{lem:3}.
This includes cross kernels, using the counts in both replicas.
These facts allow extraction of attainable points from events of zero cost by finite covers and a diagonal subsequence.
In particular every limiting support point is attainable.
They also apply with the cavity normalization \(1/\sqrt{N+1}\) on \(N\) sites, since the change in the exponent is \(O(\|W\|_{\mathrm{op}})\).

At \(t=1\) the existence of the pressure limit is already part of the result of Manai and Warzel~\cite{MWformula} discussed after Theorem~\ref{thm:main}.
We give a block argument that works along the whole interpolation and defines \(p(t)\) independently of the quantum formula.
Restrict a block of size \(n\) to a fixed ball of radius \(\epsilon\) about a diagonal.
Compare many independent blocks with the joint system by Gaussian interpolation of the spatial interaction, keeping the restrictions and site weights.
The difference of self covariances in the derivative is proportional to the negative weighted variance of the block diagonals.
Its cost per site is at most \(B^2\epsilon^2/4\) for equal blocks.
The independent-replica term is nonnegative by convexity of the squared norm.
Missing diagonal constants cancel.
An unrestricted remainder block of size less than \(n\) adds \(O(n/N)\) to the error for fixed \(n\), using bounded kernels and bounded expected pressure per site.
Thus the liminf dominates the restricted block pressure per site minus \(B^2\epsilon^2/4\).
On a subsequence realizing the limsup, a finite cover of the compact set just described contains a ball with pressure within \(o(1)\) of the full pressure by concentration.
Send \(n\) to infinity on that subsequence and then \(\epsilon\) to zero.
Continuity in \(t\) follows directly from \eqref{eq:14}.

\subsection{Exponential control of the cross kernel}\label{sec:16.1}

For deterministic real integrable site fields \(f_i(u)\) of zero time average put \(d_i=\int|f_i|\).
At fixed disorder the interpolated law satisfies
\[
 \log\left\langle \exp\left\{\sum_i(f_i,s_i)\right\}\right\rangle_t
              \le a\sum_i(\cosh(2d_i)-1). \tag{53}\label{eq:53}
\]
For the original trace this follows by conjugating the flips by the exponentials of primitives of the fields.
We give details also covering the one-site tilt, since that tilt is present before the endpoint.

By Section~\ref{sec:7.4} and Bernstein--Widder, \(L\) is a positive mixture of finite mass of the hyperbolic cosine kernels there, with total mass \(L(0)\) in difference coordinates.
It is enough to use finite mixtures by approximation in Hilbert--Schmidt norm at fixed \(N\).
Introduce independent real Gaussian fields per site of covariance \(b^2 L\), integrating their linear couplings to the path.
The constant component can be held fixed for the trace inequality and integrated afterwards.
For frequency parameter \(\omega>0\) the kernel on an \(n\)-grid is proportional to
\((\rho^j+\rho^{n-j})/(1+\rho^n)\), \(\rho=\exp(-\omega/n)\).
This Gaussian law on the grid is the cyclic product of identical kernels proportional to
\[
 \exp\{-c[(1+\rho^2)(x^2+y^2)/2-2\rho xy]\},\qquad c>0 .
\]
Indeed the cyclic precision is a multiple of \((1+\rho^2)I-\rho(S+S^{-1})\) for the cyclic shift \(S\).
Applying it to the displayed covariance verifies the assertion with the scale set by \(c\).
The transfer kernel is positive as an operator by expansion of the cross exponential.
The tensor product over sites and components has the same property.
One can truncate the Gaussian coordinates to finite boxes before taking traces, then increase the boxes by dominated convergence at fixed grid.

Write \(A_0=a\sum_i X_i\) for the flip matrix in this paragraph.
One step is the product of \(e^{A_0/n}\) and an identical positive operator \(T\) diagonal in the spin coordinates, formed by putting half the static and Gaussian diagonal weights on each side of the auxiliary transfer.
Without auxiliary coordinates this is simply the spin diagonal weight.
On boxes the continuous positive Gaussian kernels are trace class, also after these bounded multiplications.
With the symmetric placement of the weights a spin sees the average of the two adjacent Gaussian coordinates.
This averages the continuous covariance over adjacent grid points, with uniformly vanishing error for each finite mixture.
The grid trace converges to the path expression by the ordered flip expansion, or by sampling the free loops, integrating the Gaussian covariance and using dominated convergence.

Insert the cell integrals of the \(f_i\).
Their accumulated diagonal exponents \(H_j\) start and end at zero, commute with \(T\), and have individual coefficients of size at most \(d_i\).
Cycling the product replaces each flip factor by \(F_j=e^{H_j}e^{A_0/n}e^{-H_j}\) with a possible reversal of the signs of the primitives.
The symmetric part of \(e^{H_j}A_0e^{-H_j}\) is \(a\sum_i\cosh(2H_{j,i})X_i\), bounded above by \(A_0+c_0 I\), \(c_0=a\sum_i(\cosh(2d_i)-1)\).
At fixed \(N\),
\[
 \|e^{-A_0/(2n)}F_je^{-A_0/(2n)}\|_{\mathrm{op}}
               \le 1+c_0/n+O(n^{-2}).
\]
Square the norm using the first-order matrix expansion to see this uniformly in \(j\).
The factors between these normalized flips are all \(e^{A_0/(2n)}T e^{A_0/(2n)}\).
Schatten H\"older with exponent \(n\) on each of the latter and infinity on the normalized flips bounds the ratio of traces by \((1+c_0/n+O(n^{-2}))^n\).
The error does not depend on the auxiliary variables.
This proves \eqref{eq:53}.
The unperturbed law at this time is also reflection positive on any half-circle.
This follows from the bridge proof and the positive half-pairing expansion for \(L\) in Section~\ref{sec:7.4}.

For a fixed nonzero Fourier test of one replica against any bounded Fourier coordinate of another, condition on the latter.
Apply \eqref{eq:53} with the former test times those bounded site coefficients and a small constant of either sign.
Chernoff gives exponential decay for any fixed deviation from zero.
Product bases, the compactness above and a finite cover show that \emph{every attainable cross kernel is constant}.
This is stronger than the second moment bound \eqref{eq:5} for purposes of large deviations.

\subsection{Reflection at zero exponential cost}\label{sec:16.2}

We need the following assertions even when a vanishing source changes the relative weights of different diagonal limits.
\[
\begin{gathered}
 E\text{ attainable}\quad\Longrightarrow\quad E\text{ continuous, stationary and reflection positive},\\
 (E,E,pP)\text{ attainable}\quad\Longrightarrow\quad E(u,v)\ge p
                                      \quad\text{for all }u,v. \tag{54}\label{eq:54}
\end{gathered}
\]
First every attainable \(E\) satisfies a mixture identity
\[
                  E=\int G_{L+t(E-rP)}(x)\,\beta(dr,dx),\qquad 0\le r\le1. \tag{55}\label{eq:55}
\]
Indeed, on its attaining subsequence penalize the exponent by \(-N\epsilon_N\|D-E\|^2\), where \(\epsilon_N\downarrow0\) sufficiently slowly.
For each fixed exterior distance the loss beats the cost of the shrinking inner balls, by concentration and the choice of \(\epsilon_N\), so \(D\to E\).
For example take \(\epsilon_N\) much larger than the normalized expected log cost and \(N^{-1/4}\).
A root changes the penalty by \(O(\epsilon_N)\).
The same concentration at \(E\) holds with one site removed by the insertion moment bounds.
These bounds allow Gaussian \(X_0\) since all its fixed exponential moments exist and the site quadratic tilt is bounded.
The two constant paths give a uniform positive lower bound.
All events of strictly positive exponential cost still vanish.
In particular cross kernels are static in the limit.

Now apply the projection proof in Lemma~\ref{lem:4}.
In place of the frequency bound there for the projected nonstatic part, use the following observation.
With \(Y^{\mathrm{col}}\) the matrix of rows \(y_i/\sqrt N\), put \(H_N=\langle Y^{\mathrm{col}}(Y^{\mathrm{col}})^*\rangle_-\).
Then \(\mathbb E\operatorname{Tr}H_N^2=o(1)\) by two independent replicas and static cross kernels.
Thus \(k_N\mathbb E\|H_N\|_{\mathrm{op}}=o(1)\) for a sufficiently slowly growing projection rank.
This bounds the projected squared Hilbert--Schmidt norm in expectation.
All the other projection and denominator calculations of Lemma~\ref{lem:4} are unchanged, with field \(X_0+Bz(v)\), row variance \(B^2\) and additional kernel \(L\).
Site exchangeability gives \eqref{eq:55}.
No assumption of replica symmetry has entered this step.

The analyticity argument in Section~\ref{sec:3.3} applies to \eqref{eq:55}.
For clarity about the extra term, the pulled-back \(L\circ(\phi,\phi)\) is analytic as an \(L^2\)-valued function of the small complex parameters.
For positive oriented distance \(s\in(0,1)\), its deformed real part lies between \(s/2\) and \(1-(1-s)/2\) on a fixed small polydisc, by the derivative bound on the deformation of the circle.
Each of the two exponentials in the normalized hyperbolic kernel is bounded there, uniformly in \(\omega\).
Integration and Cauchy estimates prove the assertion.
The implicit equation still has a compact kernel derivative, the mixing measure is fixed during pullback, and the same argument gives continuity and real analyticity off the diagonal.
Hence an open half-square determines \(E\).

Fix a reflection and take shrinking neighborhoods of the designated restrictions on a half-square, with the prescribed cross restriction as well in the pair case.
For their indicator \(F\), reflection positivity gives \(\langle F\theta F\rangle\ge\langle F\rangle^2\), also for independent replica products.
The events on both halves therefore have zero cost along the sequence.
Any attainable full completion agrees with the specified diagonals on the first half and hence everywhere, by analyticity.
The cross is determined by constancy.
This first proves invariance of the specified diagonals under that reflection.
All reflections give stationarity.
Moreover the law conditioned on both half events concentrates at those kernels, with the neighborhoods shrinking sufficiently slowly.
Otherwise the finite-cover extraction would give a different attainable completion.
In this statement one may average the restricted numerators and normalize by the averaged probability of the two half events, which suffices for positivity.

Apply reflection positivity to \(F\) times a half-linear test of a root spin and average over sites.
Divide by the two-half probability and pass to this limit to get reflection positivity of \(E\).
Using the difference of two replicas gives the positive half pairing for \(E-pP\).
Bumps and continuity now give \eqref{eq:54}, as in Section~\ref{sec:3.3}.
In particular attainable diagonals have trace one and their nonzero Fourier coefficients are at most \(1/(2\pi)\), by Section~\ref{sec:7.4}.
Trace one also follows directly from \eqref{eq:55}.
This argument does not assume reflection positivity of a law after arbitrary restrictions.

\section{\texorpdfstring{T\kern0.04em wo}{Two} uses of the scalar overlap array}\label{sec:17}

We shall need two different choices of diagonal at a fixed time.
To prove \eqref{eq:57}, prescribe \emph{any} attainable \(E\) and select it by a small penalty.
For \eqref{eq:58}, select a small pressure increment first.
The resulting lower bound holds at \emph{some} attainable diagonal, which the increment itself selects.
The same scalar overlap identities apply to both choices.

\subsection{Selection and overlap identities}\label{sec:17.1}

For a cavity of size \(n\), spatial denominator \(\sqrt{n+1}\), use the following vanishing pressure perturbation, independently of the original randomness,
\[
 n^{3/8}\sum_{j\ge1} 2^{-j}x_j g_j(M),\qquad
 E g_j(M)g_j(M')=(M\cdot M'/n)^j ,
 \quad x_j\in[1,2].
\]
Use independent Gaussian tensors, including repeats of indices.
For the first use, take the deterministic penalty of Section~\ref{sec:16.2} selecting \(E\).
For the second use, in place of that penalty take
\[
 n^{3/4}\sum_{j\ge1}2^{-j} y_j (H_j,D),\qquad y_j\in[1,2],
\]
where the \(H_j\) form a countable dense family in the unit ball of real Hilbert--Schmidt kernels.
These sources are only used inside limiting comparisons.
A fixed-size replica law with the sources concentrates on attainable kernel tuples.
Indeed the Gaussian perturbation has expected supremum of absolute value \(O(n^{7/8})\).
Its canonical metric is bounded by a constant times \(n^{3/8}\|M-M'\|_2/\sqrt n\), by telescoping tensor products, and one can use Gaussian comparison with a linear process on the cube, plus the value at zero.
All deterministic terms added are uniformly \(o(n)\).
Thus a positive exponential cost persists in probability, and the compactness from Section~\ref{sec:16} applies.
The same estimates work for perturbed restricted logs.
In particular \eqref{eq:54} is available whenever a deterministic diagonal limit has been selected.

Average the source coefficients independently uniformly over their intervals, with disorder averages always taken \emph{at fixed coefficients}.
We recall why one can select good deterministic coefficient sequences.
If \(F\) is the random log integral as a function of a single coefficient \(u\) and its linear term is \(u s V\), then \(F'=s\langle V\rangle,\ F''=s^2\operatorname{Var}V\).
For a Gaussian tensor, \(s=2^{-j}n^{3/8}\) and \(|\mathbb E F'|\le 6s^2\) on \([0,3]\) by Gaussian integration by parts.
For a kernel test, \(s=2^{-j}n^{3/4}\) and \(|\mathbb E F'|\le s\).
Integrating the variance and taking a square root controls thermal deviations in mean absolute value.
Convex secants of length \(\delta<1\) bound the average of \(|F'-\mathbb E F'|\) in expectation by
\[
              O(\sqrt n/\delta)+O(\delta\sup_{[0,3]}|EF'|).
\]
Use Gaussian concentration of the log at the three arguments and integrate the variation of its expected derivative.
Divide the derivative estimate by \(s^2\) for a tensor and by \(s\) for a kernel, then let \(n\to\infty\) and \(\delta\downarrow0\).
The corresponding thermal bounds tend to zero at those scales too.
Thus, for each fixed tensor, \(\mathbb E\langle |g_j-\mathbb E\langle g_j\rangle|\rangle/s\to0\) in coefficient mean.
For each fixed kernel test there is concentration at its quenched average.
A slowly increasing finite list gives good sets of coefficients of measure tending to one.
In the kernel-source case, compactness and a subsequence then give a deterministic diagonal \(E\) at any such selection.
In the penalty case choose the decay of \(\epsilon_n\) slowly enough to dominate also \(n^{-1/8}\).
The same deterministic limit as before is selected.

Write \(d_E=(P,E)\).
In a converging subsequence the scalar overlap array has diagonal \(d_E\).
Integration by parts in the \(j\)-th tensor against a bounded continuous test \(f\) of \(k\) replicas, using the preceding centered bound and cancelling the diagonal term tending to \(d_E^j\), gives
\[
 E f r_{1,k+1}^j=\tfrac1k E f\, E r_{12}^j+
                  \tfrac1k\sum_{l=2}^k E f r_{1l}^j.
\]
Here expectations include the replicas, and the first product on the right is a product of expectations.
Polynomial approximation gives the full Ghirlanda--Guerra identities.
We use the published scalar Gram-array theorems of Panchenko~\cite{PU,PB} (see Section~\ref{sec:23}).
The array is weakly exchangeable, positive semidefinite, bounded, and \(d_E>0\) by \eqref{eq:55} and the two constant paths.
After division by \(d_E\) those theorems give nonnegative overlaps, ultrametricity, and the cascade law determined by the distribution \(\alpha\) of \(r_{12}\), written as a cdf.
For top of support \(r\le d_E\) the directing vectors have squared norm \(r\).
Finite-step versions, with fixed diagonal \(d_E\), approximate the whole array in law by rounding overlaps to a refining grid.
In particular \((E,E,rP)\) is attainable, by support and extraction.
By \eqref{eq:54}, \(E-rP\) is pointwise nonnegative.

\subsection{The inserted root and a diagonal envelope}\label{sec:17.2}

For the penalty selection, reinsert one site with its original row, independent site field and tilt.
Keep the perturbations on the bulk only.
This gives the same averaged root tests up to \(o(1)\) as including the root symmetrically.
To see this, for the deterministic penalty with the same coefficient \(n\epsilon_n\) update the empirical average at a uniform cost \(O(\epsilon_n)\).
For the Gaussian tensors replace the covariance by that of tensors on all \(n+1\) sites with the same coefficients and scale.
The uniform covariance difference is \(O(n^{3/4}/n)\) by \(|x^j-y^j|\le j|x-y|\) on the unit interval and its negative.
Gaussian interpolation of a bounded replica test costs at most a constant times that difference, by two differentiations of a normalized Gibbs average, with no volume factor.
This suffices for site symmetry.
The diagonal still converges to \(E\) by insertion.
Thus the annealed root second moment of \(M\) tends to \(d_E\).

We describe in detail how to evaluate root expressions. Put
\[
 U_E=L+t(E-rP),\qquad X=X_0+B z(v)
\]
with a centered isonormal Gaussian on the directing vectors, independent of the directing measure.
The inserted site has law \(\nu_{U_E,X}\) with label weights multiplied by \(Z_{U_E}(X)\) and normalized, as in Lemma~\ref{lem:4}.
There is also a way to see convergence here without choosing coordinates of the directing vectors.
Approximate the unnormalized insertion integral by a sample mean over \(k\) independent bulk replicas with common row, integrating each new path separately.
The mean-square error averaged over the row and other randomness is \(O(1/k)\), by the uniform insertion moment bounds.
This approximation works for the numerator of any bounded root test, the ratio, and the expected log of the denominator, using the uniform positive lower bound.
For fixed \(k\), Gaussian row covariances against test paths are \(B^2\) times the contractions of the bulk overlaps with the two test paths up to the normalization factor \(n/(n+1)\).
Convergence to the limiting arrays suffices for the sample integrals.
For instance approximate each path integral by an independent finite sample from the normalized free measure, using the uniform second moment again before taking continuous functions of the sums, with denominators clipped below.
In the limit the replica rows consist of their common-vector Gaussian parts plus independent residuals of covariance \(B^2(E-rP)\).
The latter is positive semidefinite by stationarity, positivity of \(E\) and \(d_E\ge r\).
Integrating the residuals and sending \(k\) to infinity gives exactly the rule stated.
This proof gives continuity under finite-step approximation of the array as well, taking the step tops to converge to \(r\).

The cascade evaluation of the log is the usual successive operation
\[
             F\longmapsto m^{-1}\log E_Z e^{m F(x+B\sqrt{\Delta u} Z)}
 \tag{56}\label{eq:56}
\]
at levels of mass parameter \(m=\alpha(u)\), with the expectation of \(F\) at \(m=0\).
A mass of shared covariance before branching is included by such an expectation.
One may obtain \eqref{eq:56} directly from independent Poisson weights of intensity proportional to \(s^{-1-m}ds\).
Multiplying by an independent positive mark changes the intensity by the mark's \(m\)-th moment.
Iterate from the leaves and subtract the unmarked expected log total.
This gives \eqref{eq:56} for finite strictly intermediate levels, with common Gaussian coordinates integrated last.
Degenerate cases follow by merging levels or limits.
For a root test differentiate this formula after adding the bounded test times a scalar to the single-site exponent.
The normalized derivative is exactly the marked-root average, and along the tree each Gaussian increment is tilted by \(e^{m F}\) using the descendant value.
This can also be justified by bounded differentiation at the root.
These procedures agree with the sample-mean limit above.

At the top the log site integral is even and convex in the field.
Every operation \eqref{eq:56} preserves these properties.
Thus the folded transition of the field at each step stochastically dominates the folded unweighted Gaussian transition at that starting point, since the weight is increasing in the absolute endpoint.
The unweighted folded transition itself is increasing in absolute starting point.
Induction, starting at \(X_0\), proves domination of \(|h+b\sqrt{(1-t)q+tr}\,Z|\) at the leaf.
At the leaf \(U_E\ge0\) pointwise.
Griffiths inequalities give \(\nu_{U_E,x} M^2\ge\nu_{0,x}M^2\) by comparing pair correlations at the nonnegative field \(|x|\).
The latter is increasing in \(|x|\) by sign pairing.
Its complement follows by differentiating the two-state trace.
Passing from steps to the limit gives, for \emph{every} attainable \(E\),
\[
 1-d_E\le \sup_{0\le u\le1} E\ell_a(h+b\sqrt u Z),\qquad
 \ell_a(x)=\frac{a^2}{a^2+x^2}\left(1-\frac{\tanh\sqrt{a^2+x^2}}{\sqrt{a^2+x^2}}\right). \tag{57}\label{eq:57}
\]
In step approximation the tops can be fixed at \(r\), or approached from below.
In particular \(d_E\ge k_a\).
The same bound holds for any member of \(\mathcal F_+\) by direct Griffiths comparison.
The folded field at the leaf stochastically dominates the comparison field after reweighting in \eqref{eq:56}.
Since \(\ell_a\) decreases in \(|x|\), this gives precisely the upper bound needed in \eqref{eq:57} without identifying the leaf law with a Gaussian.

\section{A pressure lower bound at an attainable point}\label{sec:18}

Use now the second selection in Section~\ref{sec:17.1}.
Define \(F_{E,\alpha}\) by the scalar backward equation of \eqref{eq:19} with coupling \(B\), endpoint \(d_E\) and terminal function
\[
             F_{E,\alpha}(d_E,x)=\log Z_{L+t(E-d_EP)}(x).
\]
Write
\[
 \mathcal P_t(E,\alpha)=E_{X_0} F_{E,\alpha}(0,X_0)
       -\tfrac{B^2}{2}\int_0^{d_E} u\alpha(u)\,du
       -\tfrac{B^2}{4}(\|E\|^2-d_E^2).
\]
Then for some attainable \(E\) and cdf \(\alpha\) at that point,
\[
                         p(t)\ge\mathcal P_t(E,\alpha). \tag{58}\label{eq:58}
\]
The selection of \(E\) in this inequality will be made through a difference of total log partition functions.

Here is the telescoping argument.
Form expected total log partition functions at the usual size normalization with both sources, averaged also over their coefficients.
Divided by size they converge to \(p(t)\), by the perturbation bounds.
There are arbitrarily large \(n\) with averaged first difference (size \(n+1\) minus size \(n\)) at most \(p(t)+o(1)\).
For this difference one may use the size-\(n\) sources on the old sites only in the larger system.
The deterministic error is \(O(n^{-1/4})\), including the change in amplitude.
Gaussian covariance interpolation gives \(O(n^{-1/4})\) for the tensor change as in Section~\ref{sec:17.2}, including the change in powers of \(n\).
These errors are in the \emph{total} log.
Now both systems have the same cavity with denominator \(\sqrt{n+1}\).
The first difference at fixed coefficients becomes
\[
 E\log\int e^{X_0 M_\sigma+b^2(L,Y_\sigma)/2}
       \left\langle e^{B\sum_i g_i(\sigma,s_i)/\sqrt{n+1}}\right\rangle_-\mu_a(d\sigma)
                  - E\log\langle e^{Y_n}\rangle_- + o(1), \tag{59}\label{eq:59}
\]
where \(Y_n=B\sum_{i<j}g'_{ij}(s_i,s_j)/\sqrt{n(n+1)}\) restores the smaller system's variance.
Both Gaussians are fresh.
Both log expectations are bounded uniformly above and below by the moment bound and Jensen.
Thus we may select good coefficient sequences with the difference at most \(p(t)+o(1)\), since their measure tends to one.
Take a subsequential array limit as in Section~\ref{sec:17.1}.

\paragraph{The site term in \eqref{eq:59}.}
In the first term of \eqref{eq:59}, Section~\ref{sec:17.2} gives a cascade with top overlap \(r=\sup\operatorname{supp}(d\alpha)\) and terminal log integral \(\log Z_{U_E}(x)\) at \(r\).
The scalar problem in \eqref{eq:58} has terminal time \(d_E\), which can exceed \(r\).
To match the two, extend the cdf by \(\alpha(v)=1\) on \(r<v\le d_E\).
Abbreviate \(F=F_{E,\alpha}\) and \(K_d=L+t(E-d_EP)\).
On this interval,
\[
 F_v=-\frac{B^2}{2}(F_{xx}+F_x^2),\qquad
 W=e^F,\qquad W_v=-\frac{B^2}{2}W_{xx},\qquad W(d_E,x)=Z_{K_d}(x).
\]
Indeed \(W_{xx}=W(F_{xx}+F_x^2)\). The backward heat solution, evaluated at \(r\), is a Gaussian convolution of variance \(B^2(d_E-r)\).
With an independent standard normal \(Z\), Tonelli's theorem gives
\[
\begin{aligned}
 W(r,x)
 &=\mathbb E_Z Z_{K_d}\bigl(x+B\sqrt{d_E-r}\,Z\bigr)\\
 &=\int e^{xM+(b^2/2)(K_d,Y)}
          \mathbb E_Z e^{B\sqrt{d_E-r}\,ZM}\,\mu_a(ds)\\
 &=\int \exp\!\left\{xM+\frac{b^2}{2}(K_d,Y)
                    +\frac{B^2}{2}(d_E-r)M^2\right\}\mu_a(ds).
\end{aligned}
\]
The last integral is finite since \(|M|\le1\) and \(\|Y\|=1\).
Since \(M^2=(P,Y)\) and \(B^2=b^2t\), the Gaussian expectation adds \(t(d_E-r)P\) to the kernel. Explicitly,
\[
 K_d+t(d_E-r)P
 =L+t(E-d_EP)+t(d_E-r)P
 =L+t(E-rP)=U_E .
\]
Consequently \(F(r,x)=\log Z_{U_E}(x)\), also when \(r=d_E\) by the zero-variance convention.
On \([0,r]\) the backward recursion is precisely \eqref{eq:56}, including the Gaussian average at mass zero.
Averaging its initial value over \(X_0\) identifies the limit of the first term of \eqref{eq:59} with \(\mathbb E_{X_0}F_{E,\alpha}(0,X_0)\), the first term of \(\mathcal P_t\).

\paragraph{The covariance correction in \eqref{eq:59}.}
The second log in \eqref{eq:59} has limiting Gaussian covariance \(B^2r_{12}^2/2\) off the diagonal and \(B^2\|E\|^2/2\) on it.
The sample-mean argument of Section~\ref{sec:17.2} applies to this log as well.
Jensen's inequality bounds inverse moments of sample means of positive exponentials by the individual inverse moments, uniformly in the sample size.
The independent residual contributes \(B^2(\|E\|^2-r^2)/4\).
For a linear Gaussian terminal value the recursion \eqref{eq:56} contributes \(\frac{B^2}{2}\int_0^r u\alpha(u)\,du\).
Since \(\alpha=1\) above \(r\), their sum is
\[
 \frac{B^2}{4}(\|E\|^2-r^2)+\frac{B^2}{2}\int_0^r u\alpha(u)\,du
 =\frac{B^2}{4}(\|E\|^2-d_E^2)+\frac{B^2}{2}\int_0^{d_E}u\alpha(u)\,du .
\]
Subtracting this sum gives both charges in \(\mathcal P_t\), as required for the lower bound on \(p(t)\).
Approximation by steps follows from the array argument and the bounded-control formula of Section~\ref{sec:7.2}, which is Lipschitz in the cdf in \(L^1\).
This proves \eqref{eq:58}.

The same calculation recovers the trial value discussed after Theorem~\ref{thm:main}.
At \(t=1\), evaluate \(\mathcal P_1\) at \(E=D_*\) and \(\alpha=\mathbf1_{[q,d]}\).
The mass-one convolution adds \((d-q)P\) to \(D_*-dP\).
The remaining Gaussian field is \(h+b\sqrt q\,Z\), and the subtracted terms are \(b^2(d^2-q^2)/4\) and \(b^2(\|D_*\|^2-d^2)/4\).
Thus this step gives \(p_*\) in \eqref{eq:2}.
To deduce a pressure bound from the evaluation we still have to identify the diagonal selected in \eqref{eq:58}.

\section{Continuation of pressure equality}\label{sec:19}

For \(0\le u\le1\) put
\[
 U_t(E,u)=E\log Z_{L+t(E-uP)}(X_0+B\sqrt u\,Z)
                    -\tfrac{B^2}{4}(\|E\|^2-u^2),
\]
with independent normals.
At \((D_*,q)\) this equals \(p^{\mathrm{lin}}(t)\) and both first derivatives vanish.
For every attainable \(E\) we have \(p(t)\le U_t(E,u)\) for \emph{each} \(u\).
Use \eqref{eq:14} on a ball about \(E\), interpolating only the remaining spatial interaction at coupling \(B\) and keeping the base site weights.
The diagonal cost tends to zero with the squared radius.
This argument uses no endpoint equation.

In the next proposition \(\beta\) denotes the slope of the scalar trial overlap as a function of \(d_E\).
The inverse temperature has already been absorbed into \(a,b,h\).
The slope is used to compare different diagonals.
At the diagonal selected by the pressure increment we will optimize the scalar step separately.

\begin{proposition}[Continuation]\label{prop:19}
Suppose \(A\le1\), \(C\) is reflection positive, and the posterior estimate \(b^2J(s)\le1\) holds on \([0,b^2(d-q)]\) at the candidate.
Suppose there is a bounded scalar slope \(\beta\) (which may depend on the triple) such that \(u_E=q+\beta(d_E-d)\) is admissible for every attainable diagonal at each time.
Require
\[
 U_t(E,u_E)\le p^{\mathrm{lin}}(t)-c t\|E-D_*\|^2 \tag{60}\label{eq:60}
\]
for all such diagonals, with \(c>0\).
Require also that the Hessian at \(D_*\) of the left side on the stationary space be bounded above by \(-2ct I\).
Then the RS assertion of \eqref{eq:3} holds at the original endpoint.
One may decrease \(c\) in either hypothesis.
No restriction \eqref{eq:27} occurs.
\end{proposition}

\begin{proof}
At small positive times there is equality of pressures.
Indeed at zero the two-copy block empirical kernel in Section~\ref{sec:13.2}, after field averaging, is an iid bounded mean with target given by \eqref{eq:1}.
Its squared deviation \(S_q\) has \(\mathbb E\langle e^{N\lambda S_q}\rangle=O(1)\) for some \(\lambda>0\), by the second moment bound and bounded differences for its norm.
The argument at the end of Section~\ref{sec:11} with no restrictions gives concentration and the pressure line on a fixed short interval.

Fix a time \(0<t_0<1\) of equality.
For nearby times every attainable \(E\) is uniformly close to \(D_*\) by \eqref{eq:60} and continuity of the pressure.
We show that the attainable point provided by \eqref{eq:58} must give equality.
For fixed \(E\) solve
\[
 u=Q_t(E,u)=E m_{L+t(E-uP)}(X_0+B\sqrt u Z)^2
\]
near \(q\). At the candidate the derivative with respect to \(u\) on the right is
\(t b^2\mathbb E[\chi^2-2m^2\chi]\le tA<1\) by Section~\ref{sec:5.1}.

\paragraph{Analyticity in Hilbert--Schmidt norm.}
We justify the implicit step and the operator-norm control of the Hessian together.
Work on the real Hilbert space \(\mathcal S\) of stationary symmetric Hilbert--Schmidt kernels, with norm \(\|\cdot\|_{\mathrm{HS}}\).
We allow an open ball in \(\mathcal S\) about \(D_*\) without imposing the trace or positivity constraints.
For real \(K,x\), and a complexified direction \(H\) with the pairing extended bilinearly, put \(\gamma=b^2/2\). Then
\[
 \frac{Z_{K+H}(x)}{Z_K(x)}
 =\nu_{K,x} e^{\gamma(H,Y)}
 =1+\sum_{j\ge1}\frac{\gamma^j}{j!}\nu_{K,x}\!\left[(H,Y)^j\right],\qquad
 |(H,Y)|\le\|H\|_{\mathrm{HS}}.
\]
The \(j\)-linear coefficients before division by \(j!\) have norm at most \(\gamma^j\), uniformly in the real field, since \(\|s\otimes s\|_{\mathrm{HS}}=1\).
The series differs from one by at most \(e^{\gamma\|H\|_{\mathrm{HS}}}-1\).
On a ball where this is less than \(1/2\), the logarithm and reciprocal have absolutely convergent power series on every smaller ball.
The same exponential expansion with an extra factor \(M\) or \(Y\) applies to normalized numerators, using the Hilbert--Schmidt norm also for the vector integral.
Thus \(\log Z_K(x)\), \(m_K(x)\) and \(G_K(x)\) are real analytic in the Fr\'echet sense.
For example, for real directions \(H_1,H_2\),
\[
\begin{aligned}
 D_K\log Z_K(x)[H_1]&=\gamma\,\nu_{K,x}(H_1,Y),\\
 D_K^2\log Z_K(x)[H_1,H_2]
 &=\gamma^2\operatorname{Cov}_{\nu_{K,x}}\bigl((H_1,Y),(H_2,Y)\bigr).
\end{aligned}
\]
The series give uniform remainders in the norm of multilinear maps, including a cubic remainder after the quadratic term on a smaller ball.

For the field average use the density of \(N(h,\sigma^2)\) with
\(\sigma^2=b^2((1-t)q+tu)\), bounded away from zero near \((q,t_0)\).
It extends analytically in \(\sigma^2\) on a small complex disk there, with modulus bounded by \(C_1 e^{-c_1(x-h)^2}\) for some \(C_1,c_1>0\).
The real base value of \(\log Z_K(x)\) grows at most as \(C_2+|x|\) locally in \(K\).
These bounds permit integration of the local power series, including the density expansion on a smaller disk by Cauchy's estimates.
Composition with \(K=L+t(E-uP)\) proves joint real analytic Fr\'echet differentiability of \(Q_t(E,u)\) and \(U_t(E,u)\) in the Hilbert--Schmidt and scalar variables.
In particular their Hessians vary continuously in operator norm.
The analytic implicit function theorem applied to \(u-Q_t(E,u)\) now gives a local analytic solution \(u(E,t)\).
It lies strictly between zero and \(d_E\) by continuity and \(0<q<d\), with \(u(D_*,t)=q\) by \eqref{eq:1}.

\paragraph{The minimizing step.}
For all parameters in this neighborhood, the step cdf at \(u(E,t)\) globally minimizes \(\mathcal P_t(E,\cdot)\) over cdfs.
To see this, repeat \eqref{eq:21} with the terminal multiplier held fixed at zero and with the initial random field \(X_0\).
At the step, \(\varphi(u)=u\).
Up to the step its derivative is bounded by the derivative at the step by the martingale argument.
Above it the derivative at the candidate parameters is \(t_0 b^2 J(s)\le t_0<1\), with \(s=B^2(v-u)\) for level \(v\).
This uniform strict bound persists in a neighborhood.
Indeed the one-site variances, posterior expectations and step field laws depend continuously on the parameters by the bounded-spin integral formulas in Section~\ref{sec:7.2}.
One can parametrize the upper interval by its fraction of \(d_E-u\) and use compactness.
Thus the control tangent has the desired sign for every cdf.
Its step value is \(U_t(E,u(E,t))\).

Now take the particular pair \(E,\alpha\) supplied by \eqref{eq:58}.
The bound \eqref{eq:57} and the upper comparison apply to every attainable diagonal, hence to this same \(E\).
Minimizing over cdfs at fixed \(E\) gives
\[
 p(t)\ \ge\ \mathcal P_t(E,\alpha)\ \ge\ U_t(E,u(E,t))\ \ge\ p(t)
\]
so all inequalities are equalities.
Fix \(u=u(E,t)\) and keep the restriction centered at \(E\).
In the upper comparison one may move the trial center to \(E+H\) for any stationary \(H\), paying \(B^2\|H\|^2/4\) in the zero-radius limit.
Thus \(0\le U_t(E+H,u)-U_t(E,u)+B^2\|H\|^2/4\).
Testing both signs of a small multiple of each \(H\) gives \(\nabla_E U_t(E,u(E,t))=0\).
Also \(\partial_u U_t=B^2(u-Q_t)/2=0\).

Write \(\widehat U_t(E)=U_t(E,u(E,t))\).
The scalar block \(U_{uu}\) equals \(B^2(1-\partial_u Q_t)/2\), strictly positive locally. Implicit differentiation gives the Schur complement
\[
\begin{aligned}
 D^2\widehat U_t(E)[H,H]
 &=U_{EE}[H,H]-\frac{(U_{Eu}[H])^2}{U_{uu}}\\
 &=\inf_{\xi\in\mathbb R} D^2 U_t(E,u)[(H,\xi),(H,\xi)] .
\end{aligned}
\]
At \(D_*\), using the displacement \(\beta(P,H)\) for \(\xi\) bounds this by \(-2ct\|H\|^2\) by hypothesis.
Operator-norm continuity preserves a strict negative bound on a ball about \(D_*\) for times near \(t_0>0\).
The reduced function is strictly concave there, and \(D_*\) is already stationary.
Hence the selected stationary point equals \(D_*\).
This proves equality of the pressures in a neighborhood of \(t_0\).

Equality is closed by pressure continuity and open on \((0,1)\) by this argument.
It holds through time one.
This proves the lower comparison without assuming any continuity of Gibbs states or of the RS phase.

At time one \eqref{eq:60} forces diagonal concentration.
For the secants in Section~\ref{sec:8.1} one can now use just a ball of radius \(\epsilon\) at \(D_*\) with fixed trial \(q\).
Its pressure at \(b\) differs by \(o_N(1)\) from the full one, as does its derivative by the spatial norm bound.
At \(b'\) its pressure is bounded above by \(U_{b'}(D_*)+ (b')^2\epsilon^2/4\) in that section's notation.
Take \(N\to\infty\), then \(\epsilon\downarrow0\), then both secant lengths to zero.
This gives \eqref{eq:34}.
Section~\ref{sec:8.2} gives the full overlap conclusion, also at criticality.
\end{proof}

\subsection{The weaker integrated scalar hypothesis}\label{sec:19.1}

In Proposition~\ref{prop:19} the pointwise posterior hypothesis can in fact be replaced by
\[
        \int_0^s(s-y)J(y)\,dy\le \frac{s^2}{2b^2}
                 \qquad(0\le s\le b^2(d-q)). \tag{60a}\label{eq:60a}
\]
This also suffices in place of the pointwise test for \eqref{eq:21} at time one.
To verify the continuation step, at a candidate time \(0<t<1\) move the unit mass from \(q\) to \(q+w\), \(0<w\le d-q\).
The integral of \(\varphi(v)-v\) from \(q\) to \(q+w\) is
\[
       B^{-2}\int_0^{B^2w}(B^2w-y)J(y)\,dy-w^2/2
                    \le -(1-t)w^2/2 .
\]
The tangent \eqref{eq:21} uses the negative of this integral above the step.
After division by \(w^2\) the same expression before the inequality extends continuously to \(w=0\), by rescaling the integral to the unit interval.
Thus strictness persists for the nearby parameters with the locally solved step, parametrizing \(w\) as a fraction of the available upper length.
Below the step the original martingale argument applies.
Every competing cdf is a mixture of steps, so the full tangent has the required sign.
At time one use weak inequalities directly.
The implication from the pointwise hypothesis to \eqref{eq:60a} is immediate.
No converse is needed.

\section{The two-sided criterion up to coupling 2.72}\label{sec:20}

Here \(b\le2.72\).
We improve the projected covariance estimate in Section~\ref{sec:5.1} for two classes of one-site tilts \(D-uP\), with stationary positive semidefinite \(D\) of trace at most one.
The restrictions on \(D\) differ between the two applications.

\begin{enumerate}
\item At a nonnegative solution take \(D=D_*, u=q\).
\item For the upper bound use \(0\le u\le1\), \(D_0\ge k_a\), and every nonzero Fourier coefficient of \(D\) at most \(.16\).
\end{enumerate}

We claim the norm of the covariance of \(\overline Y\) is at most \(v_0=.2702\) in both cases, uniformly in the real field.
In the density notation \(B(z),H\) of Section~\ref{sec:5.1} (with \(u\) in place of \(q\)), one has
\[
     1\le H\le \exp\{2.72^2 H_0(1-z)/2\}.
\]
In class 2 use \(H_0=.16\).
In class 1 nonnegative \(C\) has every Fourier coefficient at most \(D_0-u\le D_0\), and the nonzero part of the pairing is also at most \(.4053(1-D_0)(1-z)\) by \eqref{eq:11}.
Hence \(H_0=.289\) suffices by maximizing the minimum.

Replace \(B(z)\) by \(e^{s z}\) matching the mean of \(z\), retaining \(H\) and the atom coefficient \(2/a^2\).
By the two-cut argument of Section~\ref{sec:5.1} this increases the expectation of any convex function of \(z\).
If \(a\le a_0\), then \(s\ge s_0\) for the following choices.
\[
\begin{array}{cccc}\toprule
   &H_0&a_0&s_0\\ \midrule
 1&.289&1.5&-.29\\
 2&.16&1.1&-1.17\\ \bottomrule
\end{array}
\]
Indeed \((\log B)'\ge -a_0^2/8\) in the first case, and in the second one must subtract at most \(2.72^2(1-k_{a_0})/2\) from that lower bound.
Compare means by monotone likelihood ratio.
Thus for \(s<s_0\) the atom coefficient is at most \(2/a_0^2\).

Take the projection \(T\) of Section~\ref{sec:5.1}, using its letters \(\alpha,u,v\) locally for the projection coefficients.
If \(\alpha\le v\), the variance is at most \(S/2\), \(S=.347\).
Otherwise set \(l=\alpha+u\), \(r=(\alpha-v)/l\in[0,1]\).
Then
\[
 z\le (T+u)/l\le 1-r(1-z),\qquad
 l^2\le L(r)=\frac{(1+S)^2-1}{(1+S)(1+r^2)-2r}.
\]
The latter follows by inverting the Gram matrix of the two linear functions \(l,rl\) on the unit ball as in Section~\ref{sec:5.1}.
Whenever \(L(r)\le4v_0\) the range bound suffices.

For the numerical verification partition the ratio interval into 500 equal pieces.
On a piece with left endpoint \(r_0\) take \(L_{\max}\) at the closest point to \(1/(1+S)\).
Skip the piece if \(L_{\max}\le4v_0\).
Otherwise let \(c\) be \(\sqrt{v_0/L_{\max}}\) rounded \emph{down} to a multiple of \(10^{-12}\).
Define
\[
 G_\theta(z)=\max\{(z-\theta)^2,(1-r_0(1-z)-\theta)^2\}-c^2 .
\]
This convex function bounds the centered squared projection in the normalized coordinates minus \(c^2\).
It remains to prove the two inequalities
\[
 \int_0^1 G_\theta(x^2)e^{s_0 x^2}H(x)\,dx
      + (2/a_0^2)e^{s_0} [G_\theta(1)]_+ <0,\qquad
                    \theta=1-c,\ c. \tag{61}\label{eq:61}
\]
On each of 1000 intervals the largest squared distance is bounded using the left lower endpoint and the right upper endpoint.
The upper multiplier for \(H\) is used for positive errors and 1 for negative ones.
Rounding the exponential weights outwards on the scale \(Q=10^{12}\) reduces each upper sum to an integer divided by \(1000Q^3\).
In both classes the largest upper bound is below \(-.006\).

For \(s\ge s_0\) use \(\theta=1-c\).
The error changes sign from positive to nonpositive and is zero at the atom.
The increasing extra exponential preserves the sign of the integral.
For \(s<s_0\) use \(\theta=c\).
The error is nonpositive and then nonnegative, since both endpoints start at or above zero and increase, and the lower endpoint cannot go below zero.
The decreasing factor preserves the integral sign, including the bounded atom.
This proves the covariance claim.
The strict contraction margin is \(1-2.72^2v_0/2=.00047616\).
We use the first class to continue solutions and the second to compare their pressures with those at attainable diagonals.

\paragraph{Reflection positivity of the solution.}
At every nonnegative root the diagonal derivative has norm strictly less than one by class 1.
Eliminate the diagonal locally by the implicit function theorem.
The strictly downward scalar derivative at the root follows exactly as in Section~\ref{sec:5.1}, which only used the derivative bound there and GHS at that root.
Thus each such root is locally isolated and continues uniquely in \(b\).
It stays in \(\mathcal F_+\) locally.
To see the pointwise interior assertion, on the finite grids take independent spin copies and condition on their disagreement set.
On the disagreement set the difference signs have a zero-field ferromagnetic Ising law with doubled couplings, independently of the agreement signs.
The covariance is twice the expected product of the difference signs with both locations in the set, hence nonnegative even conditionally in this expansion.
The event of all sites disagreeing has probability bounded below uniformly in mesh at bounded fields by the two opposite constant paths.
On this event the conditional correlation is bounded below by that along a nearest-neighbor arc with doubled couplings, whose lower bound \(\tanh(2J_n)^n\) tends to one for \(J_n=\tfrac12\log\coth(a/n)\).
Integrating over a bounded field interval proves a uniform strictly positive lower bound on the covariance kernel at a root.
Nearby roots are uniformly close as continuous kernels by their output equations, since \(Y(u,v)\) is bounded and changes in the input kernel control the densities uniformly in the path at fixed field.
Operator positivity follows at a root from \eqref{eq:1}.
Compactness of the full root set over a compact \(b\)-interval follows by the same bounds as in Section~\ref{sec:1}.
A compact set of roots, each locally a single continuing graph, has locally constant finite cardinality of the fibers, by a finite covering and exclusion of any accumulating additional roots.
Starting at \(b=2.51\) proves uniqueness up to \(2.72\).
Section~\ref{sec:7.4} now gives reflection positivity.

If the unique solution passes, Section~\ref{sec:7.3} applies because \(2.72<2\sqrt2\).
For \eqref{eq:60} use \(\beta=0\).
Along the segment from \(D_*\) to any attainable \(E\), the effective diagonal in the site integral is a convex combination of these two kernels, with subtraction of \(qP\).
Class 2 applies by \eqref{eq:54}, \eqref{eq:57} and Section~\ref{sec:7.4}.
The Hessian in stationary directions divided by \(B^2/2\) is minus the identity plus \(B^2/2\) times the averaged projected covariance.
Thus \eqref{eq:60} and its Hessian condition follow with strict slack.
Proposition~\ref{prop:19} gives RS. The unrestricted glass implication completes the proof of Theorem~\ref{thm:main}(i).

\section{\texorpdfstring{T\kern0.04em r}{Tr}ansverse fields up to 0.32 at every coupling}\label{sec:21}

Take \(a\le.32\) and any passing member of \(\mathcal F_+\).
We will use only the original endpoint for the upper bound in this section.
In applying \eqref{eq:54} and \eqref{eq:57} at \(t=1\), \(L=0\), so reflection positivity of the candidate is unnecessary.
Set \(v=b^2q,\ k=\chi_C(0),\ R=d-q\).
We prove
\[
 b^2(1-E_0)\le.67,\qquad b^2R\le4.4, \tag{62}\label{eq:62}
\]
where \(E\) can be any attainable diagonal at time one or the candidate.

\subsection{A finite Gaussian estimate}\label{sec:21.1}

One has \(\ell_a(x)\le a^2\min(1/3,x^{-2})\) since \(\tanh y\ge y-y^3/3\) for \(y\ge0\).
Also \(\int\ell_a\le 2.31 a^2\) by integrating the minimum.
The free deficit \(1-m_{\mathrm{f}}^2=\ell_a+\chi_{\mathrm{f}}\) integrates to at most \(2+2.31a^2\).
For \(b\le4.4\), \eqref{eq:57} and \(b^2R\le b\) by AT already prove \eqref{eq:62}.

Suppose \(b\ge4.4\).
The fixed-kernel comparison in Section~\ref{sec:1} yields \(q\ge .74\) since at trial overlap \(.74\) the right side is at least \(1-.9/(b\sqrt{.74})>.74\), by the free deficit and the maximum of the Gaussian density.
Hence \(1-q\le.9/(b\sqrt{.74})\).
We have \(k\ge k_a\ge.967\).
Write \(n_u\) for the density of \(N(h,b^2u)\) with \(u>0\).
Then
\[
 b^2 n_q(0)\le
   \frac{3}{4 k^{3/2}(1-3/(4kv))}\le.84 . \tag{63}\label{eq:63}
\]
Indeed the even part of the density is at least \(n_q(0)e^{-x^2/(2v)}\).
With this decreasing weight integrate the square as in \eqref{eq:39}, comparing with \(\sqrt k\tanh(\sqrt k x)\) by parts.
The product of its derivative and the weight is decreasing on the positive half-line.
Use \(e^{-y}\ge1-y\) and \(\int x^2\operatorname{sech}^4x\,dx\le2\), the latter from \(\operatorname{sech}^2x\le4e^{-2|x|}\).
Now apply AT.

Let \(H=h/b\) and \(K=.84\sqrt{2\pi}\). By \eqref{eq:63}, \(H^2\ge 2q\log(b/K)>1\). For \(0<u\le1\),
\[
 b^2 n_u(0)\le b^2n_1(0)\le .84\exp\{(1-q)\log(b/K)\}\le1.04
\]
using \(\sup_{x>0}\log(x/K)/x=1/(eK)\).
For \(|x|<h\), \(n_u''(x)\le1.5/(h-x)^3\), by maximizing \(y^3(y^2-1)e^{-y^2/2}/\sqrt{2\pi}\) for \(y\ge1\).
The maximum is at \(y^2=3+\sqrt6\).
Integrate this second derivative bound twice symmetrically to get
\[
 b^2\frac{n_u(x)+n_u(-x)}2
       \le 1.04+\frac{1.5 b^2}{2h}\frac{x^2}{h^2-x^2}. \tag{64}\label{eq:64}
\]
For \(f(x)=\min(c,x^{-2})\), \(c=1/3\) or 1, integrate on \(|x|\le .8h\) and use the supremum of \(f\) outside. This gives
\[
 b^2 E f(h+b\sqrt u Z)\le1.04\int f+
           \{1.5\operatorname{atanh}(.8)+1/.64\}/H^2.
\]
The bound also covers \(u=0\). For \(c=1/3\) the result is below \(5.62\), proving the diagonal estimate with \eqref{eq:57}.

By the free magnetization comparison,
\[
 \chi_C(x)\le1-m_{\mathrm{f}}(x)^2\le
                 S(x)+a^2\min(1,x^{-2}),\qquad S(x)=\operatorname{sech}^2 x .
\]
For \(S\), \eqref{eq:64} gives an upper bound on the scaled expectation of
\(2(1.04)+3/(.72 b H^3)+4b^2e^{-1.6h}\), using \(\int x^2 S(x)\,dx\le2\).
The final term is bounded using \(h\ge b\) and \(b\ge4.4\).
Including the \(c=1\) term gives \(b^2R<3.86\).
This proves \eqref{eq:62}.

\subsection{Posterior variance throughout the intermediate band}\label{sec:21.2}

We only need the case \(h<\sqrt{k}\,v\) of Section~\ref{sec:7.3}, where \eqref{eq:25} holds.
In the posterior at \(0\le s\le b^2 R\) the constant Fourier coefficient of the tilt is nonnegative.
Every nonzero coefficient of \(D_*\) is at most \((1-d)/2\).
Divide the measure by the two-atom partition contribution.
The remaining unnormalized measure on \(-1<u<1\) is bounded by
\[
          \eta\, e^{xu}\frac{du}{2\cosh x},\qquad
 \eta=.063>\frac{.32^2}{2}\exp\{.32^2/8+.67/4\}. \tag{65}\label{eq:65}
\]
Use the density series of Section~\ref{sec:5.1}, bounded by \(e^{a^2/8}\), and \eqref{eq:62}.
Write \(w_x\le\eta\) for this remaining mass, using the actual measure.
For \(T=\tanh x\) one has
\[
 \int_{-1}^1(u-T)^2\frac{e^{xu}}{2\cosh x}\,du\le .4. \tag{66}\label{eq:66}
\]
Here is a direct check. Denote the integral by \(I(x)\).
It is even, with \(I(0)=1/3\).
For \(x>0\), differentiating the integral of \(e^{xu}\) twice gives
\(x^3 I(x)=2T-2xS-x^2TS\), where \(S=\sech^2 x\).
Expand \(4x^3\cosh^3 x\,(2/5-I(x))\) using the triple-angle identities for \(\cosh\) and \(\sinh\).
The terms through degree seven sum to \(x^3(4/15-2x^2/3+121x^4/210)\), positive since the quadratic in \(x^2\) has negative discriminant.
For odd \(j\ge9\) the coefficient multiplied by \(j!\) is
\((2/5)j(j-1)(j-2)(3^{j-3}+3)\allowbreak-2(3^j+1)+8j+4j(j-1)\).
It is positive since \((2/5)j(j-1)(j-2)>54\).
All even coefficients vanish, proving \eqref{eq:66}.

With \(c=c_s(x)\), the two-atom conditional variance and the mean squared error of the estimator \(T\) imply
\[
       S/(1+w_x)\le c\le S/(1+w_x)+.4\eta .
\]
Consequently \(c^2\le S^2/(1+w_x)^2+.8\eta c\).
Write \(d\rho=K_s\cosh(x)r_s(x)\,dx\) so the actual field law is \((1+w_x)d\rho\), using Section~\ref{sec:7.3}.
Then
\[
 J\le\int S^2d\rho+.8\eta R,\qquad
 E c^3\ge (1+\eta)^{-2}\int S^3d\rho
       \ge \tfrac34(1+\eta)^{-2}\int S^2d\rho .
\]
The last step uses the decreasing even factor \(r_s\). At \(J=1/b^2\) we have
\[
                  2 E c^3/J\ge\frac{1.5(1-.8\eta\,4.4)}{(1+\eta)^2}>1.03 .
\]
By \eqref{eq:25} the derivative is strictly negative at that level.
This proves the posterior test even when it starts at equality.
The proof uses the first moment \(R\) of the variance to control the continuous sector, avoiding any error that grows as \(b^2\eta^2\).

\subsection{Completion at all couplings in this strip}\label{sec:21.3}

By \eqref{eq:62}, \(b^2\|(D_*)_\perp\|_{\mathrm{op}}\le .335\).
Thus the lower-bound argument of Sections~\ref{sec:7.2} and \ref{sec:7.5} works with the posterior test just proved.
For Section~\ref{sec:8} use the stationary positive trace ball restricted by \(b^2(1-E_0)\le.67\).
The candidate and all physical limits are included.
The log tilt relative to constant paths at \(E-qP\) is bounded above by \(3(.67)/4\) as in Section~\ref{sec:6.1}.
The constant paths have free conditional mass at least \(1/\cosh a\) by sign pairing.
Hence \eqref{eq:11} bounds the left side of \eqref{eq:32} by
\[
         \tfrac{1.347}2 e^{3(.67)/4}\cosh(.32)\ b^2 E\ell_a(h+b\sqrt q Z)
                                  <.8 ,
\]
using the same scaled free bound as in \eqref{eq:62}.
Here we used \((1-M^2)^2\le1-M^2\).
Section~\ref{sec:8} applies.
This works for every passing member, which therefore must be unique among passing members.
The glass conclusion when none passes is unrestricted.
This proves Theorem~\ref{thm:main}(ii).

\section{The two large-coupling regimes}\label{sec:22}

In Sections~\ref{sec:22.1}--\ref{sec:22.3} we assume \(a\le 1.65\) and take \(b\) sufficiently large, uniformly in this interval and in \(h>0\). Suppose some nonnegative solution passes.
Outside \eqref{eq:36} use Section~\ref{sec:11}.
In \eqref{eq:36} the estimates \eqref{eq:38}--\eqref{eq:39} apply.
In particular, for sufficiently large \(b\),
\[
       \Lambda\le1.78,\quad w=\cosh a-1<1.70,\quad
       b^2 R=2\Lambda+o(1),\quad 1-q=O(b^{-2}). \tag{67}\label{eq:67}
\]
The first bound follows from \(3/(4k_{1.65}^{3/2})<1.78\).
All nonnegative solutions enjoy the last two estimates at these parameters, whether passing or not.
All errors in this section are uniform in the stated ranges.

For a reflection-positive candidate, at every time \(t\), all attainable \(E\) and all nonnegative solution diagonals satisfy
\[
 b^2(1-E_0)\le\Lambda I(a)+o(1),\qquad
 I(a)=\int_{\mathbb R}\ell_a(x)\,dx\le\pi a-2\tanh a<3.33. \tag{68}\label{eq:68}
\]
For solutions this needs no reflection positivity.
For the physical comparison use \eqref{eq:57}.
On \(|x|\le h/2\) the Gaussian density in \eqref{eq:57} is maximal at variance \(b^2\), since \(h/(2b)\to\infty\).
Outside, the scaled supremum of \(\ell_a\) tends to zero, also covering zero Gaussian variance by evaluation at \(h\).
Now apply \eqref{eq:38}.
The integral estimate uses \(\tanh\sqrt{a^2+x^2}\ge\tanh a\) and \(\int(a^2+x^2)^{-3/2}dx=2/a^2\) over the line.
Also,
\[
                    E_n\le .4053(1-E_0)\qquad(n\ne0) \tag{69}\label{eq:69}
\]
by the pathwise bound of Section~\ref{sec:5.1}. These inequalities persist on the convex hull.

\subsection{Curvature in the nonconstant directions}\label{sec:22.1}

Let \(\epsilon=.001\) and \(\beta=1-\epsilon\).
For an attainable \(E\) use \(u_E=q+\beta(E_0-d)\).
It is positive for large \(b\) and at most \(q+1-d<1\).
At any point on the segment from \(D_*\) to \(E\), now denoted by \(F\), write
\[
 J_F=(1-t)C+t(F-u_FP),\qquad Q_F=(1-t)q+t u_F .
\]
For \(z=M^2\) the quadratic log tilt relative to the constant sector obeys
\[
 \tfrac{b^2}2(J_F,Y-P)\le
                 (-.32\Lambda+o(1))(1-z). \tag{70}\label{eq:70}
\]
In fact \((J_F)_0=R+t\epsilon(F_0-d)\), while \eqref{eq:68}--\eqref{eq:69} bound each nonzero coefficient by \((.4053)(3.33)\Lambda/b^2+o(b^{-2})\).
The margin follows from
\(1-(.4053+.001)3.33/2>.32\).
Also \(1-Q_F=O(b^{-2})\).
Exactly the same estimates hold for the \emph{straight joint segment between any two solutions}, using their interpolated \(D-qP\) and interpolated \(q\), by \eqref{eq:67}--\eqref{eq:69}.
This observation will justify using a reflection-positive candidate.

For a stationary test \(H=H_\perp+H_0P\), \eqref{eq:11} bounds the variance of \((H,Y)\) at field \(x\) by
\[
      (\sqrt S\|H_\perp\|+|H_0|)^2\,\nu_{J_F,x}(1-M^2)^2.
\]
Use the two constant paths in the denominator and \eqref{eq:70} in the numerator.
With \(\zeta_a\) from Section~\ref{sec:10.3} the last factor is bounded by
\[
 w\int_0^1 \frac{\cosh(xu)}{\cosh x}
           (1-u^2)^2 e^{(-.32\Lambda+o(1))(1-u^2)}\,\zeta_a(du).
\]
This is bounded by a constant times \((1+x^2)^{-1}\) uniformly, by using \(2e^{-|x|(1-u)}\) and the two powers of \(1-u\).
Thus \eqref{eq:38} applies.
Integration of the ratio over the line gives \(\pi/\cos(\pi u/2)\) for \(0\le u<1\), by the beta integral after exponentiating the variable.
For \(0\le z<1\), Euler's cosine product gives
\[
 \cos(\pi\sqrt z/2)\ge(1-z)(1-.24z)
\]
because the sum of inverse odd squares past the first is \(\pi^2/8-1<.24\).
Since \((1-z)/(1-.24z)\le e^{-.76z}\) and \(.32\Lambda<.76\), the result is
\[
       \frac{S b^2}{2} E\nu_{J_F,h+b\sqrt{Q_F}Z}(1-M^2)^2
          \le \frac{S\pi}2 w\Lambda e^{-.32\Lambda}+o(1)<.94 . \tag{71}\label{eq:71}
\]
The leading term is below \(.934\), since \(\Lambda e^{-.32\Lambda}\) increases through \(1.78\).
The difference between \(.934\) and \(.94\) absorbs the uniform \(o(1)\) once \(b\) is sufficiently large.
In particular \eqref{eq:71} is a bound for the nonconstant block at the AT scale, without smallness of \(b^2\|(D_*)_\perp\|_{\mathrm{op}}\).

\subsection{Justifying the choice of solution}\label{sec:22.2}

First compare two arbitrary nonnegative solutions along their joint segment.
This comparison precedes the choice of a reflection-positive candidate and is independent of the affine trial overlap in \eqref{eq:60}.
Regard the variables as \(R, D_\perp, q\), with \(C=RP+D_\perp\).
Denote the outputs of the single-site averages by
\[
   R'=E\chi_C(X),\qquad D'=E G_C(X),\qquad d'=(P,D'),\quad X=h+b\sqrt q Z .
\]
At the endpoints \(R'=R, D'=D, q=d'-R'\).

The derivative in the kernel variables of \(R'\) has norm \(o(1)\).
Indeed the field integrand for its directional derivative, apart from \(b^2/2\), is the covariance of \((M-m)^2\) with a bounded unit test \((H,Y)\).
It is bounded by \(2\chi_C(x)\le K/(1+x^2)\) by Griffiths comparison on this nonnegative segment.
Its full line integral is zero, since it is the field derivative of \(\operatorname{Cov}(M,(H,Y))\), which vanishes at both ends.
Now use \eqref{eq:38}, uniformly in the direction.
The derivative of \(D'\) in these same variables is bounded by \eqref{eq:71} and the displayed variance bound preceding it.
The block \(D_\perp\mapsto D'_\perp\) has derivative norm at most .94.
All fixed-kernel derivatives in \(q\) are \(o(1)\).
To see this, differentiate the Gaussian density, inserting \((Z^2-1)/(2q)\).
For \(D'\) subtract the constant kernel \(P\) and use \eqref{eq:11} with stationarity to bound the difference by a constant times \(\nu(1-M^2)\).
This is bounded by \(1-m_{\mathrm{f}}^2\), as is \(\chi\), and tends to zero in mean square.
Cauchy--Schwarz finishes the estimate.

If \(x,y,z\) denote the absolute differences in \(R\), the norm difference in \(D_\perp\), and the absolute difference in \(q\), these estimates give
\[
 x\le o(1)(x+y+z),\quad
 y\le .94y+O(1)x+o(1)z,\quad z\le O(1)(x+y)+o(1)z .
\]
First absorb the last term of the third inequality, then the first gives \(x=o(1)y\) in inequality form.
The second forces all differences to vanish.
This proves uniqueness at these parameters and hence reflection positivity by Section~\ref{sec:7.4}.
No estimate for interpolated physical diagonals was used in this uniqueness argument.

\subsection{Moving the scalar trial overlap}\label{sec:22.3}

For completeness compute the curvature in \eqref{eq:60} along the indicated segment.
For a direction \(H=H_\perp+z_0P\) the displacement of the overlap is \(l=\beta z_0\), and the test in the tilt is \(T=(H_\perp+\epsilon z_0P,Y)\).
Divide the second derivative by \(B^2/2\), for \(t>0\).
The result is
\[
 -\|H_\perp\|^2-(2\epsilon-\epsilon^2)z_0^2
     +\frac{B^2}{2}E\operatorname{Var}(T)
     +o(1)\|H\|^2. \tag{72}\label{eq:72}
\]
Indeed the two additional terms from changing the Gaussian variance are
\(2tl\,\partial_Q E\nu T+tl^2\partial_Q E\chi\), with the kernel held fixed at \(J_F\) and \(Q=Q_F\).
They are uniformly negligible by Gaussian density differentiation.
In this calculation the trial kernel need not be pointwise nonnegative.
The relative tilt is bounded above by \eqref{eq:70}, so \(\nu(1-M^2)\) is bounded by the free deficit times a fixed constant using the constant-path denominator.
The variance \(\chi\) is bounded by the mean squared error of the sign of the field, at most a fixed constant times the corresponding free error by the same comparison.
Both go to zero for large absolute field uniformly at bounded \(a\).
For the first derivative subtract the value of the test at a constant path and use \eqref{eq:11}.
This proves the stated small errors by Cauchy--Schwarz.

By \eqref{eq:71} the positive term in \eqref{eq:72} is at most
\[
 .94\left(1.03\|H_\perp\|^2+
                (1+1/.03)\epsilon^2 z_0^2/S\right).
\]
Both coefficients are strictly smaller than their negative counterparts in magnitude.
The small errors can be absorbed for sufficiently large \(b\), uniformly even as \(t\downarrow0\).
Integrating along the segment proves \eqref{eq:60} and gives its stationary Hessian hypothesis.
The scalar test holds by Section~\ref{sec:10.5}, which only requires bounded \(a\), large \(b\) and a passing solution.
Proposition~\ref{prop:19} proves RS. If no solution passes, the unconditional glass implication applies.
This proves Theorem~\ref{thm:main}(iii).

\subsection{Bounded transverse fields in regime (iv)}\label{sec:22.4}

There is a further extension which does not use the small numbers in \eqref{eq:68}--\eqref{eq:71}.
For every finite \(A_0>0\), for sufficiently large \(b\) uniformly in \(0<a\le A_0\), the full two-sided test holds for \(\Lambda\le1\), with uniqueness in \(\mathcal F_+\).
In this range \(\Lambda\le3/4-\delta\) gives RS outright for any fixed \(\delta>0\) and sufficiently large \(b\).

Again work in \eqref{eq:36}, since Section~\ref{sec:11} handles the rest.
The bounds \(b^2R=2\Lambda+o(1)\), \(1-q=O(b^{-2})\), \(b^2(1-E_0)\le K\) hold with a finite \(K\ge1\) depending on \(A_0\), by \eqref{eq:38}, \eqref{eq:57} and the proof of \eqref{eq:68}.
We also have the following stronger \emph{pointwise} information for attainable diagonals at each time of a reflection-positive interpolation,
\[
                   b^2(E_0-\min E)\le 2\Lambda+o(1). \tag{73}\label{eq:73}
\]
Indeed the root calculation in Section~\ref{sec:17.2} works for any bounded linear test of the path outer product.
It represents \(E\) by the average of \(G_{U_E,X}\) under the reweighted field law there, with \(U_E\) nonnegative.
Each such kernel is pointwise at least \(m_{U_E}(X)^2\) by association.
Thus the deficit on the left before scaling is at most the reweighted average of \(\chi_{U_E}(X)\).
This is an even decreasing function of absolute field by GHS. Folded domination bounds the average above by its Gaussian average at some variance at most \(b^2\).
Use exactly the central-density maximum argument of \eqref{eq:68}, now with \(\int\chi_{U_E}=2\) and the uniform free deficit envelope.
This gives \eqref{eq:73}.
The same estimate for solutions follows from \(D_*\ge qP\).
We need no identification of a top overlap with a Gaussian-field second moment.

Here is the nonconstant block estimate on any nonnegative stationary kernel \(J\) with \(b^2\|J\|_{\mathrm{op}}\) bounded by a fixed constant, and variance parameter \(Q=1-O(b^{-2})\).
For stationary \(H\) with \(H_0=0\), Parseval and Cauchy--Schwarz give
\[
    \nu_{J,x}(H,Y)^2\le\sum_{n\ne0}|H_n|^2\nu_{J,x}p_n
                                  \le \|H\|^2\chi_J(x). \tag{74}\label{eq:74}
\]
Here the left side denotes the expectation of the square.
The last inequality holds because the stationary covariance is pointwise nonnegative, with row sum \(\chi_J(x)\), and its nonzero coefficients are \(\nu p_n\).
There is a uniform strict improvement for \(|x|\le1\).
The two-copy disagreement argument of Section~\ref{sec:20} bounds the covariance kernel below by a constant \(c_0>0\), since both opposite constant paths have uniformly positive probability at bounded \(a\) and bounded scaled operator norm.
Subtracting \(c_0P\) preserves pointwise nonnegativity and leaves all the nonzero coefficients unchanged.
Take \(c_0<1\).
Hence \eqref{eq:38} yields
\[
 \frac{b^2}2 E\nu_{J,h+b\sqrt Q Z}(H,Y)^2
            \le [\Lambda(1-c_0)+o(1)]\|H\|^2. \tag{75}\label{eq:75}
\]
This uses the improvement by \(c_0\) on an interval of length two. The density estimate also applies to the bounded indicator there.

Apply this first to the joint segment between any two nonnegative solutions, with no interpolation in the spatial coupling.
The segment stays nonnegative, and \(b^2\|J\|_{\mathrm{op}}\le 2\Lambda+o(1)\) by the row sums.
The full derivative of \(D'\) is bounded as in Section~\ref{sec:22.2} using \(\|\overline Y-P\|^2\le1.347(1-M^2)^2\) and the free deficit envelope.
Thus \eqref{eq:75} replaces the .94 bound by a number strictly less than one, and all remaining estimates of Section~\ref{sec:22.2} are unchanged.
This proves uniqueness and supplies reflection positivity.

If this solution passes, consider the interpolation.
For the moment take \(\beta=1\) in Section~\ref{sec:22.1}.
Then \((J_F)_0=R\).
By \eqref{eq:73} the pointwise minimum of \(b^2J_F\) is at least \(-o(1)\).
The kernel is stationary and positive semidefinite, with nonzero coefficients bounded after scaling by \(K\).
On changing to \(\beta=1-\epsilon\) for a small fixed positive \(\epsilon\), the minimum is at least \(-K\epsilon-o(1)\).
Add a constant \((K\epsilon+o(1))/b^2\) times \(P\), with nonnegative error chosen uniformly, to obtain a nonnegative comparison kernel.
For \(0<\epsilon\le1/K\) all scaled operator norms are bounded by \(K+6\).
Consequently \(c_0\) in \eqref{eq:75} can be fixed independently of \(\epsilon\).
The two one-site probability densities have ratio at most \(e^{K\epsilon+o(1)}\) in either direction by \(0\le M^2\le1\).
Taking \(\epsilon\) sufficiently small makes the bound for the original nonconstant block in \eqref{eq:75} at most \(1-c_0/2\) for all sufficiently large \(b\).

At the same time \(b^2 E\operatorname{Var}(M^2)\) is uniformly bounded by the density comparison, the free deficit and \eqref{eq:38}.
Therefore in \eqref{eq:72} the positive variance term is bounded by
\[
 \left(\sqrt{1-c_0/2}\,\|H_\perp\|+C_0\epsilon |z_0|\right)^2
\]
with finite \(C_0\) independent of \(\epsilon\).
Using Young's inequality with a fixed small parameter on the first term leaves a strict gap there and costs \(O(\epsilon^2)z_0^2\) in the other direction.
Take \(\epsilon\) smaller if necessary, then \(b\) sufficiently large.
The negative coefficient \(-(2\epsilon-\epsilon^2)\) absorbs this cost.
The density-derivative errors in \eqref{eq:72} are still uniform by the bounded relative tilt.
This proves \eqref{eq:60}.
Section~\ref{sec:10.5} and Proposition~\ref{prop:19} give the desired result.

Finally \(\int\chi_C^2 dx=\int_{-1}^1 g(m)dm\le\int_{-1}^1(1-m^2)dm=4/3\) by the change of variables in Section~\ref{sec:7.3}.
Thus \eqref{eq:38} gives \(A\le4\Lambda/3+o(1)\), proving the outright RS assertion.
The bounds of this subsection are uniform on each bounded transverse-field range, with no quantitative claim on their deterioration as \(A_0\) increases.
This completes the proof of Theorem~\ref{thm:main}(iv).

\section{Scope of the criterion and open questions}\label{sec:23}

\subsection*{Dependence on the scalar results}

The array inputs in Section~\ref{sec:17} are the established scalar results on Gram representations, positivity under the Ghirlanda--Guerra identities, ultrametricity and the cascade characterization.
See Panchenko~\cite{PU,PB}.
For the array characterization, first round nonnegative overlaps by an increasing finite step function.
Ultrametricity makes the rounded array positive semidefinite by the nested equivalence classes, and the identities are inherited by measurable composition.
The finite-level identities determine the nested sampling probabilities, which are those of the Ruelle probability cascades.
The diagonal can always be completed by an independent residual.
This is why no finite-support assumption on the physical overlap distribution is required in \eqref{eq:58}.
The arguments use the published scalar theorems and the ordinary Poisson marking rule.
They do not invoke a quantum Parisi formula or a conjectural description of pure states.

Regimes (i), (iii) and (iv) use \eqref{eq:53}--\eqref{eq:60}, the last two with the moving-overlap Hessian \eqref{eq:72}.
Regime (ii) uses \eqref{eq:53}--\eqref{eq:57} at the physical endpoint and the published scalar input of Section~\ref{sec:7.2} with the restoration of the time modes using the same disorder.
Vanishing sources are used only for a pressure comparison.
Concentration is proved anew for the unperturbed endpoint.
The strict margins are in the diagonal or in comparisons at an interior time, so none requires strict AT at time one.

The analytic inputs include the classical ferromagnetic Ising inequalities of Griffiths, Griffiths--Hurst--Sherman and Lebowitz, the Bernstein--Widder representation on an interval, the analytic implicit function theorem for Banach spaces, Lusin--Suslin, Gaussian comparison and concentration, Brascamp--Lieb, Bakry--\'Emery, Pr\'ekopa--Leindler, and the centered convex domination theorem of Harg\'e~\cite{Harge}.
Section~\ref{sec:7.2} specifies the scalar spin input.

\subsection*{What remains outside the proved regimes}

\paragraph{Scalar variation.}
For a passing root put \(v=b^2q,\ k=\chi_C(0),\ R=E\chi_C(X)\).
Given \(X\), draw \(U=M\) from its one-site law, and observe \(X_s=X+sU+\sqrt s Z'\) with fresh standard normal noise.
Write \(c_s\) for the posterior variance at the observed coordinate and \(J(s)=E c_s^2\).
The condition \(b^2J(s)\le1\) for \(0\le s\le b^2R\) is still only sufficient.
The unresolved range of this particular estimate lies within
\[
     b>2\sqrt2,\quad a>.32,\quad
     \sqrt v<h<\sqrt k\,v,\quad b^2R>2,
\]
excluding also the sufficiently-large-\(b\) result for each bounded range of \(a\).
The comparison \(J'\le J-2J^2/R\) allows upward movement at the threshold here.
The continuous-sector error bound \eqref{eq:65} is not uniform in larger transverse fields.
The sufficient integrated condition \eqref{eq:60a} is
\[
 \int_0^s (s-y) J(y)\,dy\le s^2/(2b^2)\quad(0\le s\le b^2R).
\]
Section~\ref{sec:19.1} proves its sufficiency even for continuation. Failure of a pointwise variance bound would leave this condition undecided.

\paragraph{Diagonal competition.}
For a reflection-positive passing root, let \(p^{\mathrm{lin}}(t)\) be the RS pressure line \eqref{eq:14}.
At each interpolation time a diagonal is attainable if its shrinking neighborhoods have zero limiting pressure cost along a subsequence.
Equations \eqref{eq:53}--\eqref{eq:57} give static cross kernels, reflection constraints and a folded Gaussian upper bound on the diagonal deficit even at those points.
This avoids assuming that the original thermal law varies continuously in the parameters.
Proposition~\ref{prop:19} still needs the strict pressure gap \eqref{eq:60} against all other attainable diagonals, and a local Hessian bound at the root.
Neither follows here from AT alone.
There is also no general proof that every passing member of \(\mathcal F_+\) is reflection positive.
The applications needing this property first prove uniqueness in the nonnegative class.

For example, with bounded \(a>1.65\) at large \(b\), the bound \eqref{eq:75} gives a nonconstant Hessian coefficient at most \(\Lambda(1-c_0)+o(1)\) with \(c_0>0\) depending on the transverse range.
When \(\Lambda>1\), this estimate need not give a gap all the way up to the glass test.
The sharper integral estimate \eqref{eq:71} also loses its margin as \(a\) increases.
The regime where \(a\) grows with \(b\) is not covered by bounded-\(a\) limits.

Accordingly, after removing the proved ranges there is still an unresolved locus with \(b>2.72,\ a>.32\).
The intermediate longitudinal band is the remaining difficulty for the scalar estimate.
The global diagonal comparison can also be needed outside that band.
No assumption that all obstructions lie in the scalar band is warranted.
A discontinuous transition would require demonstrating a competing physical pressure or overlap law, and no such demonstration is supplied by either finite failure above.

\subsection*{Numerical verification}

The accompanying \texttt{verify.py} uses only the Python standard library.
With \texttt{main.tex} in the same directory, run
\texttt{python3 -I -B -W error verify.py}.
The program checks the source files and the ordered statements, labels and tagged displays before evaluating the inequalities.
It uses outward rounding for decimal intervals, including an extra step at each endpoint for exponentials and square roots.

The finite checks cover the instances of \eqref{eq:4}, the signs in \eqref{eq:13}, the covariance and frequency constants through \(b=2.51\), the posterior margin in \eqref{eq:26}, the height enclosures in Section~\ref{sec:9}, the margins in \eqref{eq:37} and \eqref{eq:44}, and the endpoint estimates in Section~\ref{sec:12}.
For \eqref{eq:61}, \texttt{projected\_covariance} uses scaled integer sums.
For Section~\ref{sec:21}, \texttt{all\_b\_checks} bounds the constants in the diagonal and posterior estimates and checks \eqref{eq:66} independently by interval subdivision on \([.2,3]\).
For \eqref{eq:71}--\eqref{eq:72}, \texttt{large\_coupling\_curvature} bounds the leading coefficient and the two quadratic coefficients.
The function \texttt{failure\_checks} evaluates the two examples in Section~\ref{sec:14}.

The reductions to endpoints, Gaussian tails, quadrature errors and uniform asymptotic estimates are justified analytically.
The thermodynamic limits require the compactness, cavity and comparison arguments above.
The finite calculations give no numerical onset for the large-coupling regimes.

\section*{Author contributions and AI disclosure}
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}